\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Higher-Codimension Chow Obstructions Settle Arbitrary-Block Cases of Carlsson's (1986) Rank Conjecture},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Higher-codimension Chow obstructions for Carlsson's conjecture]{Higher-Codimension Chow Obstructions Settle Arbitrary-Block Cases of Carlsson's (1986) Rank Conjecture}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25821280}{December 31, 2026, 04:30 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DRHRS.PKWZH}{mathpreprints.org/DRHRS.PKWZH}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $p$ be an odd prime, let $h\ge 4$, and let $E=(\mathbb Z/p)^h$ with basis $g_1,\ldots,g_h$ act freely on a connected nonempty finite $E$-CW complex $X$ with ordinary cohomology $M=H^*(X;k)$ over $k=\overline{\mathbb F}_p$. Carlsson's (1986) rank conjecture predicts that the total ordinary mod-$p$ Betti number $\dim_k M$ is at least $2^h$. Under ordinary cohomological Borel vanishing $d_2=\cdots=d_n=0$ for an odd integer $n>0$, let $U=(M^n)^E$ be the invariant cohomology in degree $n$, let $P_y(u)$ be the projected transgression polynomial of degree $D_n=p(n+1)/2$, let $r$ be the height of the ideal generated by $\{P_y:y\in U\}$, and let $b_j$ be the maximum over $u\in k^h$ of the rank of $(\sum_{i=1}^h u_i(g_i-1))^{p-1}$ on $M^j$. Without assuming Poincar\'e duality, triviality of the group action, or any dimension bound, we prove that the universal multiplication complex over $U$ becomes globally perfect on every cyclic subalgebra where $P_y(u)$ is invertible, removing the coefficient-identity survival hypothesis of prior work, and we determine the exact maximum length $\sigma$ of a mixed-degree regular transgressive exterior system (yielding $\dim_k M\ge 2^h$ for $\sigma\ge h-3$). For any irreducible subvariety $Z\subseteq U$ of codimension $c$ with function field $K=k(Z)$ and any $K$-subspace $V\subseteq K^h$ of codimension $s$, writing $\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}$, we establish universal Schmidt-rank, irreducibility, Grothendieck parafactoriality, and higher-codimension smoothness theorems for the $p$-th root hypersurfaces $\{Q_y=0\}$ ($Q_y=P_y^{1/p}$), yielding universal mod-$D_n$ Chow-ring isomorphisms $\mathrm{CH}^k(\mathbb P(V)_K)/D_n\xrightarrow{\sim}\mathrm{CH}^k(\Omega_0)/D_n$ unconditionally in codimension $k=2$ ($r-c-s\ge 5$) via Frobenius-transported derivations and in every codimension $k\ge 1$ ($r-c-2s\ge 2k+1$) when $p\nmid (n+1)/2$ via smooth linear sections and $\ell$-adic Weak Lefschetz, together with universal higher Chern class bounds via flat determinantal perturbation. Combining these obstructions settles Carlsson's rank bound $\dim_k M\ge 2^h$ for every fixed cyclic norm bound $b_j\le B$: for $B=1$ at every odd $n\ge 1$ with $r\ge\max(3,h-3)$; for $B=2$ at every odd $n\ge 2p+1$ with $r\ge\max(7,h-3)$; and for every $B\ge 3$ at every odd $n>2\max_{1\le k\le B}\binom{B}{k}p^{k-1}$ with $p\nmid (n+1)/2$ and $r\ge\max(B+7+2\lfloor(B-2)^2/4\rfloor,h-3)$. We also obtain unbounded logarithmic norm-rank growth, linear-in-$B$ elimination of top-codimension components for $n\ge 2B-1$, uniform width-$3n$ and $4n$ bounds, two-block width-$5n$ bounds, sharp depth-$k$ exactness obstructions and single-block segment annihilation up to length $2r-1$ (matching the spliced Koszul boundary of length $2r+1$ to the exact depth), arbitrary-$B$ segment annihilation up to length $2(r-B)+1$, and unconditional Steenrod--Kudo transgression persistence with a short elementary proof of Serre's height formula. The unrestricted odd-prime topological Carlsson conjecture remains open.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/DRHRS.PKWZH}{mathpreprints.org/DRHRS.PKWZH} and \href{https://github.com/david44hello/paper_carlsson_rank_bound_bounded_cyclic_norms/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-31, 04:30 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25821280}{doi:10.5281/zenodo.25821280} (latest \href{https://doi.org/10.5281/zenodo.25821279}{25821279}) \textperiodcentered{} \href{https://github.com/david44hello/paper_carlsson_rank_bound_bounded_cyclic_norms/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_carlsson_rank_bound_bounded_cyclic_norms/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Let $p$ be an odd prime, let $h\ge 4$, and let $E=(\mathbb Z/p)^h$ act freely on a connected nonempty finite $E$-CW complex $X$. Carlsson's (1986) rank conjecture \cite[Conjecture~I.3]{Car} (compare Halperin's toral rank conjecture \cite{Hal}) asks whether the total ordinary mod-$p$ Betti number
\[
  b(X)=\sum_{i\ge 0}\dim_{\mathbb F_p} H^i(X;\mathbb F_p)
\]
satisfies $b(X)\ge 2^h$, without assumptions on dimension, Poincar\'e duality, or triviality of the $E$-action on cohomology. At $p=2$, the bound was proved by VandeBogert \cite{VB}. At every odd prime $p$, the purely algebraic analogue for bounded complexes of finite free $\mathbb F_p E$-modules fails in every rank $h\ge 8$ by the counterexamples of Iyengar and Walker \cite{IW}, which R\"uping and Stephan \cite{RS} showed cannot be realized as ordinary cellular cochain complexes of free $E$-spaces. Any proof at odd primes must therefore exploit genuine topological structure on the equivariant cochain complex---in particular the cohomological Borel spectral sequence, cup products, transgressions, and Steenrod operations (compare Peng and Wu \cite{PW4,PW5} in ranks four and five).

In \cite{Goel26OddP}, cyclic norm-rank obstructions and uniform-in-$p$ height thresholds were developed on page $n+1$ of the Borel spectral sequence for an odd integer $n>0$, unconditionally at $n=1$ and for odd $n\ge 3$ under a coefficient-identity survival hypothesis in the group hypercohomology spectral sequence for endomorphisms of cohomology into the equivariant cochain complex, with Chow-ring divisibility limited to modulo~$p$ and explicit Carlsson rank bounds for bounded cyclic norms limited to at most one full Jordan block per degree (under coefficient-identity survival) or to heights exceeding a quadratic threshold in the maximum block count. The present paper removes that coefficient-identity survival hypothesis completely under ordinary cohomological Borel vanishing $d_2=\cdots=d_n=0$ alone, lifts Chow-ring obstructions from modulo~$p$ to modulo the transgression degree in codimension two unconditionally and in arbitrary codimension $k\ge 1$ when $p\nmid (n+1)/2$, and settles Carlsson's rank conjecture for every fixed cyclic norm bound $b_j\le B$ together with sharp depth-$k$ segment annihilation, width bounds, and unconditional Steenrod--Kudo transgression persistence.

\paragraph{Standing notation.}
Throughout, $p$ is an odd prime, $h\ge 4$ (Section~\ref{steenrod:sec} requires only $h\ge 1$), $E=(\mathbb Z/p)^h$, and $k=\overline{\mathbb F}_p$. Write $X$ for a connected nonempty finite free $E$-CW complex with ordinary cohomology $M=H^*(X;k)$ and bounded finite free equivariant cochain model $C$. Fix a basis $g_1,\ldots,g_h$ of $E$, write $I\subset kE$ for the augmentation ideal, and set $X(u)=\sum_{i=1}^h u_i(g_i-1)\in I$ for $u=(u_1,\ldots,u_h)\in k^h$. For each integer $j$, the \emph{cyclic norm rank} in degree $j$ is
\[
  b_j=\max_{u\in k^h}\operatorname{rank}_k\bigl(X(u)^{p-1}\big|_{M^j}\bigr),
  \qquad
  b=\max_{j} b_j,
\]
counting the generic number of size-$p$ Jordan blocks of $X(u)$ on $M^j$. Let $R=H^*(BE;k)$, let $\pi$ be the projection of $R$ onto its polynomial quotient on the Bocksteins dual to $g_1,\ldots,g_h$, and let $J=\ker(R\to H^*(X/E;k))$ be the index ideal. A class in $M^a$ ($a>0$) is \emph{transgressive} if it is $E$-invariant and survives in column zero to page $a+1$ of the ordinary cohomological Borel spectral sequence.

In Sections~\ref{der:sec}--\ref{depthk:sec} and~\ref{smooth:sec}--\ref{topcodim:sec}, fix an odd integer $n>0$ such that the ordinary cohomological Borel differentials $d_2,\ldots,d_n$ vanish (Sections~\ref{choice:sec} and~\ref{steenrod:sec} make no Borel vanishing assumption). Put $U=(M^n)^E$. For $y\in U$, let $m_y:M^*\to M^{*+n}$ denote left cup multiplication by $y$, let $F_y=d_{n+1}y\in R^{n+1}$, and let
\[
  P_y(u)=\pi(F_y)(u_1^p,\ldots,u_h^p)
\]
be the homogeneous polynomial of degree $D_n=p(n+1)/2$, with $d_0=(n+1)/2$. Write $r=\operatorname{ht}(P_y:y\in U)$ for the height of the ideal generated by $\{P_y:y\in U\}$ in $k[u_1,\ldots,u_h]$, and set $\mathcal Z=\{y\in U:H(M,m_y)\ne 0\}\subseteq U$. For any reduced irreducible subvariety $Z\subseteq U$ of codimension $c$ with function field $K=k(Z)$, generic point $y\in Z(K)$, and any $K$-subspace $V\subseteq K^h$ of codimension $s$, write $M_K=M\otimes_k K$, $Q_y=P_y^{1/p}$ (a homogeneous polynomial of degree $d_0$ over $K^{1/p}$), $\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}$, and, for any degree $d$, $t_V=\max_{u\in V}\operatorname{rank}_K(X(u)^{p-1}|_{M_K^{d+n}})$. Writing $m_z$ for universal cup multiplication by a variable $z\in U$, a \emph{$U$-connected segment} in a residue class modulo $n$ is a minimal nonempty graded $kE$-equivariant direct summand $D_\alpha$ of $(M,m_z)$ supported in consecutive degrees $d_{\min},d_{\min}+n,\ldots,d_{\min}+(\ell-1)n$ (its \emph{length} is $\ell$; Sections~\ref{width4:sec}, \ref{depthk:sec}, and~\ref{depthB:sec} denote the starting degree $d_{\min}$ by $d_0$ locally). For $B\ge 3$, define the degree and height thresholds
\[
  M(B,p):=2\max_{1\le k\le B}\binom{B}{k}p^{k-1},
  \qquad
  R(B):=B+7+2\lfloor(B-2)^2/4\rfloor.
\]

\paragraph{Main results.}
We organize the results of Sections~\ref{choice:sec}--\ref{topcodim:sec} into four parts.

\begin{enumerate}[leftmargin=1.8em]
\item \textbf{Mixed-degree transgressions, derived cyclic perfectness, single-block bounds, and uniform endpoint bounds (Sections~\ref{choice:sec}--\ref{sharp:sec}).}
\begin{itemize}[leftmargin=1.2em]
\item \emph{Exact mixed-degree selection.} Without Borel vanishing, Theorem~\ref{choice:main} determines the exact maximum length $\sigma=\min_{i\ge 0}(r_i+\sum_{j>i} c_j)$ of a regular mixed-degree transgressive exterior system in terms of index heights $r_i$ and exactness codimensions $c_j$, giving $2^\sigma\mid\dim_k M$ and $\dim_k M\ge 2^h$ whenever $\sigma\ge h-3$.
\item \emph{Derived perfectness in families.} Under ordinary Borel vanishing $d_2=\cdots=d_n=0$ alone, Theorem~\ref{der:family} proves derived nilpotence of the universal transgression operator on the universal multiplication complex over $U$ and global perfection after restriction to the cyclic group algebra $R'[t]/(t^p)$ over any commutative algebra $R'$ on which the projected transgression is invertible, with arbitrary non-flat base change and bi-graded perfection (removing coefficient-identity survival from \cite[Corollary~6.6]{Goel26OddP} in Corollary~\ref{der:height}).
\item \emph{Local splitting, global norm-shift maps, single-block theorem, and width-$3n$ bounds.} Lemma~\ref{rel:split} and Theorems~\ref{rel:main}--\ref{der:upper} recover the consecutive-degree norm estimates, nonlinear increments, and derived homology upper bound $\dim_K H^d(M_K,m_y)\le\min\{b_d,b_{d-n}+b_{d+n}\}$ under $d_2=\cdots=d_n=0$ alone. Proposition~\ref{glob:shift} constructs a canonical global bundle map from a bi-graded locally free cyclic resolution on the nonvanishing locus of the projected transgression, yielding mod-$p$ Chern divisibility and the complete single-block Carlsson rank theorem ($b_j\le 1$, $r\ge\max(3,h-3)\Rightarrow\dim_k M\ge 2^h$) for every odd $n\ge 1$ (Theorem~\ref{det:obst}), classification of one- and two-degree homology configurations (Proposition~\ref{two:adj}), and the uniform-in-$p$ endpoint and width-$3n$ threshold $r\le b^2+b+1$ (Theorem~\ref{first:unif}, Corollary~\ref{width:3n}). Section~\ref{sharp:sec} gives three explicit sharpness examples, including the spliced Koszul boundary $D_{\mathrm{Kos}}$ of length $2r+1$.
\end{itemize}

\item \textbf{Universal factoriality, mod-$D_n$ codimension-two Chow obstructions, two-block bounds, sharp depth-$k$ jumps, and Steenrod--Kudo persistence (Sections~\ref{fact:sec}--\ref{steenrod:sec}).}
\begin{itemize}[leftmargin=1.2em]
\item \emph{Frobenius-transported derivations and codimension-two Chow ring.} Theorem~\ref{univ:fact} proves that $Q_y|_V=(P_y|_V)^{1/p}$ has Schmidt rank exceeding $k_0$ whenever $r-c-s>2k_0$ ($k_0\ge 0$), that $Q_y|_V$ is irreducible over $K^{1/p}$ and $P_y|_V$ is irreducible over $K$ for $r-c-s\ge 3$ (unconditionally removing linearity of $Z$ and trivial $E$-action from Proposition~\ref{two:adj}(c) and Theorem~\ref{det:obst}(a)), and that the homogeneous coordinate ring of $\{Q_y|_V=0\}$ over $K^{1/p}$ is regular in codimension $\le r-c-s-2$ for $r-c-s\ge 5$ (even when $p\mid (n+1)/2$), hence factorial by Grothendieck's parafactoriality theorem \cite{SGA2}; Mac Lane's criterion \cite{Stacks} then yields $\mathrm{CH}^2(\mathbb P(V)_K)/D_n\xrightarrow{\sim}\mathrm{CH}^2(\Omega_0)/D_n$ (codimension $2$ is sharp by Remark~\ref{ch3:sharp}).
\item \emph{Two-block Carlsson rank bound, width-$4n$/$5n$ bounds, and length-$(2r-1)$ annihilation.} Lemma~\ref{chern:bound} and Theorem~\ref{two:block:high} prove $t_V(t_V-1)p\ge n+1$ whenever $\dim_K H^d(M_K,m_y)=t_V-1$ and $r-c-s\ge 5$, yielding the unconditional two-block Carlsson rank bound $\dim_k M\ge 2^h$ whenever $n\ge 2p+1$, $b_j\le 2$, and $r\ge\max(7,h-3)$. Lemma~\ref{trans:slice} and Theorem~\ref{two:block:low} prove $b_{d+n}\ge\dim_K H^d(M_K,m_y)+c-1$, eliminate all components of codimension $2\le c<r$ for $b_j\le 2$, $n\ge 3$ ($n\ne 2p-1$), $r\ge 8$, and force $r\le 7$ for $b_j\le 2$ and $n\ge 5$ ($n\ne 2p-1$) when $\dim X<5n$. Lemma~\ref{zero:inter} and Theorem~\ref{width:4n} establish interior rank monotonicity, $I^{p-1}D_\alpha=0$ on length-$\le 3$ segments for $r>b^2+b+1$, and the width-$4n$ bound $r\le b^2+b+1$ ($b\ge 1$) for $n\ge 2b+1$. Proposition~\ref{kstep:obst} and Theorem~\ref{depth:k} establish $k$-step exactness obstructions and prove $I^{p-1}D_\alpha=0$ on every length-$\le 2r-1$ segment with $b_j\le 1$ ($n\ge 3$, $r\ge 3$), matching $D_{\mathrm{Kos}}$ to the exact depth.
\item \emph{Unconditional Steenrod--Kudo persistence and Serre's height formula.} Without Borel vanishing or $h\ge 4$, Theorem~\ref{steenrod:serre} proves that every Steenrod reduced power $\mathcal P^k$ preserves transgressions modulo the lower-degree transgression ideal and gives a short elementary additive-polynomial-factorization proof of Serre's height formula for every proper homogeneous $\mathcal A_p$-invariant ideal of $\mathbb F_p[t_1,\ldots,t_h]$.
\end{itemize}

\item \textbf{High-codimension smoothness, universal mod-$D_n$ higher-codimension Chow rings, and higher Chern bounds (Sections~\ref{smooth:sec}--\ref{chern:sec}).}
\begin{itemize}[leftmargin=1.2em]
\item \emph{Smoothness and $\ell$-adic Weak Lefschetz.} Lemma~\ref{proj:span} extends the span-height bound \cite[Lemma~10.1]{Goel26OddP} to arbitrary irreducible projective subvarieties $W\subseteq\mathbb P^{h-1}$, proving that over $\overline{K^{1/p}}$ the singular locus of $\{Q_y=0\}\subset\mathbb P^{h-1}$ has codimension at least $r-c$ whenever $p\nmid d_0$ (Theorem~\ref{sing:codim}; Remark~\ref{pdiv:sharp} proves $p\nmid d_0$ is strictly necessary). Combining smooth Gauss-map linear sections, $\ell$-adic Weak Lefschetz ($\ell\ne p$), and Mac Lane's criterion yields
\[
  \mathrm{CH}^k(\mathbb P(V)_K)/D_n\xrightarrow{\;\sim\;}\mathrm{CH}^k(\Omega_0)/D_n
\]
for every $k\ge 1$ whenever $p\nmid d_0$ and $r-c-2s\ge 2k+1$ (or $r-c-s\ge 2k+1$ when $V$ is defined over $k$; Theorem~\ref{high:chow}), with Proposition~\ref{frob:pow} extending this to pure Frobenius powers when $p^\nu\parallel d_0$ and Remark~\ref{quadric:sharp} showing $r-c\ge 2k+1$ is sharp up to $1$.
\item \emph{Universal higher Chern bounds.} Using a flat linear determinantal perturbation on a general linear subspace, Fulton's localized Porteous formula \cite{Fulton}, and Eagon--Northcott Cohen--Macaulayness \cite{EagonNorthcott}, Theorem~\ref{high:chern} proves that the pushforward degree $m_k$ of the $k$-th Chern class of the twisted dual norm-image bundle on the graph closure satisfies $\binom{t}{k}\le m_k\le\binom{t}{k}p^k$ for every $1\le k\le\min(t,e-1)$, where $t$ is the generic norm rank and $e=\dim_K V$.
\end{itemize}

\item \textbf{Arbitrary-$B$-block Carlsson rank bounds, arbitrary-$B$ depth-$k$ annihilation, and linear-in-$B$ top-codimension elimination (Sections~\ref{bblock:sec}--\ref{topcodim:sec}).}
\begin{itemize}[leftmargin=1.2em]
\item \emph{Arbitrary-$B$-block Carlsson rank theorem and logarithmic norm growth.} Writing $a=\dim_K H^d(M_K,m_y)\ge 1$, Theorem~\ref{arb:block} establishes the general $k$-jump inequality $n+1\le 2\binom{t_V}{k}p^{k-1}$ at $k=t_V-a+1$, forcing unbounded logarithmic growth $b_{d+n}>\log_{p+1}(p(n+1)/2)$ (and $b_{d+n}\ge 1+\lceil\log_p((n+1)/2)\rceil$ at $a=1$) whenever $p\nmid (n+1)/2$ and $r-c-2s\ge 2k+1$. For every fixed integer $B\ge 3$, if $b_j\le B$ for all $j$, $n>M(B,p)$ is odd with $p\nmid (n+1)/2$, and $r\ge\max(R(B),h-3)$, then $\operatorname{codim}_U\mathcal Z\ge r$ and $\dim_k M\ge 2^h$ (in particular $B=3$, $n\ge 2p^2+1$, $r\ge\max(10,h-3)$).
\item \emph{Arbitrary-$B$ depth-$k$ segment annihilation.} For every $B\ge 3$, odd $n>M(B,p)$ with $p\nmid (n+1)/2$, and any integer $k\ge 0$, Theorem~\ref{depth:B}(a) proves that if $r\ge\max(k+B+1,R(B))$ and a summand $D_\alpha$ starting at $d_{\min}$ has $b_{d_{\min}}(D_\alpha)=\cdots=b_{d_{\min}+(k-1)n}(D_\alpha)=0$ and $1\le b_{d_{\min}+kn}(D_\alpha)\le B$, then $b_{d_{\min}+(k+1)n}(D_\alpha)\ge B+1$ (with the corresponding threshold $r\ge\max(k+3,7)$ for $B=2$, $n\ge 2p+1$, without requiring $p\nmid(n+1)/2$). Consequently, Theorem~\ref{depth:B}(b) yields $I^{p-1}D_\alpha=0$ on every individual $U$-connected segment $D_\alpha$ of length $\le 2(r-B)+1$ with $\max_j b_j(D_\alpha)\le B$ whenever $r\ge R(B)$ (and length $\le 2r-3$ for $B=2$, $n\ge 2p+1$, $r\ge 7$).
\item \emph{Linear-in-$B$ top-codimension elimination.} For every $B\ge 2$, assuming $b_j\le B$, odd $n\ge 2B-1$ with $p\nmid (n+1)/2$, and $r\ge 3B+1+2\lfloor B^2/4\rfloor$, Theorem~\ref{top:codim} eliminates every component of $\mathcal Z$ of codimension $B\le c<r$ via a top-Chern-class obstruction on a global locally free cyclic resolution, yielding $\dim_k M\ge 2^h$ whenever additionally $\operatorname{codim}_U\mathcal Z\ge B$ and $r\ge\max(3B+1+2\lfloor B^2/4\rfloor,h-3)$ (Corollary~\ref{top:carlsson}) with a linear, $p$-independent degree threshold $n\ge 2B-1$.
\end{itemize}
\end{enumerate}

The unrestricted odd-prime topological Carlsson conjecture remains open.

\paragraph{Relation to prior work and companion papers.}
This paper builds directly on the companion paper \cite{Goel26OddP} (specifically the mixed-degree regular-sequence criterion \cite[Subsection~8.1, Theorem~8.1]{Goel26OddP}, the cyclic restriction and norm-rank framework \cite[Corollary~6.6, Theorems~7.1, 7.6, 7.9, 7.12, Lemma~7.3, Lemma~9.2]{Goel26OddP}, and the uniform height and two-bundle lemmas \cite[Lemmas~10.1--10.2, Theorem~10.4]{Goel26OddP}) as well as the local-ring exponential rank bound \cite[Corollary~1.2]{Goel26ABI} (which adapts the characteristic-$2$ deformation of VandeBogert \cite{VB}). Our proofs invoke standard classical results from commutative algebra and algebraic geometry: Walker \cite{Walker}, Simon \cite{Simon} (citing the Evans--Griffith syzygy theorem), Eagon and Northcott \cite{EagonNorthcott}, Grothendieck's parafactoriality theorem \cite{SGA2}, Fulton's localized Chern classes and Porteous formula \cite{Fulton}, Hartshorne \cite{Hartshorne}, Milne \cite{Milne}, \cite{SGA4}, \cite{SGA4half}, and the Stacks Project \cite{Chow,Stacks}. Whereas \cite{Goel26OddP} required coefficient-identity survival on higher Borel pages ($n\ge 3$) and obtained only mod-$p$ Chow divisibility, the present work eliminates coefficient-identity survival under ordinary Borel vanishing alone and introduces Frobenius-transported derivations, Grothendieck parafactoriality, $\ell$-adic Weak Lefschetz, and flat determinantal perturbation to settle Carlsson's rank bound for arbitrary bounded cyclic norm rank $b_j\le B$.

\section{Idea of the proof}\label{sec:sketch}

Four linked geometric and homological mechanisms drive the arguments across Sections~\ref{choice:sec}--\ref{topcodim:sec}.

\paragraph{1. Derived cyclic perfectness and the global norm-shift map (Sections~\ref{choice:sec}--\ref{sharp:sec}).}
Under ordinary Borel vanishing $d_2=\cdots=d_n=0$, a cohomological obstruction argument on the minimal tensor resolution shows that a power of the universal transgression operator vanishes on the universal multiplication complex over $U$ in the bounded derived category (Theorem~\ref{der:family}). Because this nilpotence is derived rather than cochain-level, it base-changes along any commutative algebra without flatness and forces restriction to a cyclic group algebra to be globally perfect wherever the projected transgression polynomial is invertible. Over local rings, Frobenius splitting yields minimal bounded free summands (Lemma~\ref{rel:split}) and recovers all consecutive-degree norm and homology upper bounds (Theorems~\ref{rel:main}--\ref{der:upper}); globally on the nonvanishing locus of the projected transgression, a locally free bi-graded cyclic resolution produces a canonical derived norm-shift bundle map (Proposition~\ref{glob:shift}), giving mod-$p$ Chern divisibility, the complete $B=1$ Carlsson rank bound (Theorem~\ref{det:obst}), and the uniform-in-$p$ endpoint bound $r\le b^2+b+1$ (Theorem~\ref{first:unif}).

\paragraph{2. Frobenius-transported derivations, Grothendieck parafactoriality, and codimension-two Chow obstructions (Sections~\ref{fact:sec}--\ref{steenrod:sec}).}
To lift mod-$p$ divisibility to mod-$D_n$ divisibility without assuming linearity of $Z$ or triviality of the $E$-action, Section~\ref{fact:sec} transports $K$-derivations along the scalar Frobenius isomorphism $\varphi:K^{1/p}\xrightarrow{\sim} K$ ($z\mapsto z^p$), extending them to act trivially on the projective coordinates of $V$, so that they act directly on $Q_y|_V=(P_y|_V)^{1/p}$ over $K^{1/p}$. Height bounds force the Schmidt rank of $Q_y|_V$ to exceed $(r-c-s-1)/2$, giving universal irreducibility for $r-c-s\ge 3$ and regularity of the hypersurface ring of $\{Q_y|_V=0\}$ in codimension $\le r-c-s-2$ for $r-c-s\ge 5$ (even when $p\mid (n+1)/2$). Grothendieck's parafactoriality theorem \cite{SGA2} makes this ring a UFD, and Mac Lane's criterion \cite{Stacks} descends $\mathrm{CH}^2(\mathbb P(V)_K)/D_n\xrightarrow{\sim}\mathrm{CH}^2(\Omega_0)/D_n$ (Theorem~\ref{univ:fact}). Pushing forward the second Chern class of the twisted dual norm-image bundle on the reduced graph closure and bounding its degree via Hilbert--Burch saturation on a general $2$-plane forces $D_n$ to divide a positive integer in $[\binom{t_V}{2},\binom{t_V}{2}p^2]$, settling the two-block ($B=2$) Carlsson rank bound for $n\ge 2p+1$ (Theorem~\ref{two:block:high}). Transversal slicing, a zero-intersection lemma for injective linear pencils, and reflexive rank-$1$ sheaf cohomology on projective spaces then deliver the width-$5n$, width-$4n$, and sharp length-$(2r-1)$ single-block annihilation theorems (Theorems~\ref{two:block:low}, \ref{width:4n}, and~\ref{depth:k}), followed by an unconditional Steenrod--Kudo transgression persistence proof and a short elementary proof of Serre's height formula (Theorem~\ref{steenrod:serre}).

\paragraph{3. High-codimension smoothness and $\ell$-adic Weak Lefschetz (Sections~\ref{smooth:sec}--\ref{chow:sec}).}
Beyond codimension $2$, parafactoriality no longer controls higher-codimension cycles. Section~\ref{smooth:sec} generalizes \cite[Lemma~10.1]{Goel26OddP} to arbitrary irreducible projective subvarieties $W\subseteq\mathbb P^{h-1}$ (Lemma~\ref{proj:span}) and counts singular incidences over the Frobenius twist $Z^{(1/p)}$: whenever $p\nmid d_0=(n+1)/2$, Euler's identity forces the singular locus of $\{Q_y=0\}$ over $\overline{K^{1/p}}$ to have codimension at least $r-c$ (Theorem~\ref{sing:codim}), while an explicit family shows $p\nmid d_0$ is sharp (Remark~\ref{pdiv:sharp}). Intersecting $\{Q_y=0\}$ with a characteristic-free Gauss-map smooth linear section of dimension $r-c-1$, applying $\ell$-adic Weak Lefschetz ($\ell\ne p$) to control cycle classes in $\ell$-adic \'etale cohomology, and descending via Mac Lane's criterion establishes $\mathrm{CH}^k(\mathbb P(V)_K)/D_n\xrightarrow{\sim}\mathrm{CH}^k(\Omega_0)/D_n$ for every $k\ge 1$ whenever $r-c-2s\ge 2k+1$ (Theorem~\ref{high:chow}), with iterated Mac Lane descent handling pure Frobenius powers when $p^\nu\parallel d_0$ (Proposition~\ref{frob:pow}).

\paragraph{4. Flat determinantal perturbation and arbitrary-$B$-block Carlsson bounds (Sections~\ref{chern:sec}--\ref{topcodim:sec}).}
Because reflexive sheaves on projective spaces of dimension $\ge 3$ need not be locally free, Section~\ref{chern:sec} replaces Hilbert--Burch saturation with a flat linear determinantal perturbation on a general linear subspace; Eagon--Northcott Cohen--Macaulayness and Fulton's localized Porteous formula yield $\binom{t}{k}\le m_k\le\binom{t}{k}p^k$ for the $k$-th Chern pushforward degree $m_k$ for every $1\le k\le\min(t,e-1)$ (Theorem~\ref{high:chern}). Pairing Theorem~\ref{high:chow} with Theorem~\ref{high:chern} at $k=t_V-\dim_K H^d(M_K,m_y)+1$ proves $n+1\le 2\binom{t_V}{k}p^{k-1}$, giving unbounded logarithmic norm-rank growth and the arbitrary-$B$-block Carlsson rank theorem for all $B\ge 3$ (Theorem~\ref{arb:block}), arbitrary-$B$ depth-$k$ segment annihilation up to length $2(r-B)+1$ (Theorem~\ref{depth:B}), and---by computing the $B$-th Chern class of the top cyclic norm quotient on a global locally free cyclic resolution---linear-in-$B$ elimination of all components of codimension $B\le c<r$ for $n\ge 2B-1$ (Theorem~\ref{top:codim}, Corollary~\ref{top:carlsson}).

\section{Selecting transgressions degree by degree}\label{choice:sec}

Let $E=(\mathbb Z/p)^h$, $p$ odd, $h\ge4$, act freely on a
connected nonempty finite $E$-CW complex $X$. Write
$k=\overline{\mathbb F}_p$, $M=H^*(X;k)$ and $R=H^*(BE;k)$.
The index ideal $J$ is the kernel of $R\to H^*(X/E;k)$
induced by the classifying map, and $\pi$ is projection to
the polynomial quotient of $R$. For $i\ge1$ define
\[
   r_i=\operatorname{ht}\big(\pi(J^{2i})\big),\qquad
   U_i=\{\text{transgressive classes in }M^{2i-1}\}.
\]
Here $J^{2i}$ means the homogeneous component, and height
refers to the ideal it generates after projection. Put
$r_0=0$. Include classes with zero transgression in $U_i$.
Define
\[
   Z_i=\{y\in U_i:H(M,m_y)\ne0\},\qquad
   c_i=\operatorname{codim}_{U_i}Z_i,
\]
where $m_y$ is multiplication by $y$, with $m_y^2=0$.
This is a closed cone by rank conditions. It contains
zero, so $c_i=0$ when $U_i=0$.

\begin{theorem}\label{choice:main}
The maximum size of a list of odd transgressive classes
with regular polynomial projections of chosen lift scalars
and with $M$ free over the exterior algebra on the list is
\[
            \sigma=\min_{i\ge0}
                   \left(r_i+\sum_{j>i}c_j\right).
\]
In particular, if $\sigma\ge h-3$ then $\dim_k M\ge2^h$.
For arbitrary $\sigma$, $2^\sigma$ divides $\dim_k M$.
\end{theorem}

\begin{proof}
The sequence of heights $r_i$ is nondecreasing. Indeed the
zero set for index $i$ is the common zero set of all
projected index elements through degree $2i$: every lower
even degree can be brought to degree $2i$ by multiplication
by a power of any coordinate nonzero at the point under
consideration, while odd degrees have zero projection and
the origin belongs to all zero sets.

Suppose a list contains $s_i$ letters of degree $2i-1$.
Necessarily
\begin{equation}\label{choice:counts}
       s_i\le c_i,\qquad \sum_{j\le i}s_j\le r_i
                        \qquad(i\ge1).
\end{equation}
Indeed multiplication by any nonzero linear combination of
the letters acts exactly on a free exterior module, by
extending the combination to a basis of the letter space.
Thus the letters in each degree $2i-1$ are linearly
independent and their $s_i$-plane in $U_i$ meets $Z_i$
only at zero, implying $s_i\le c_i$ by dimension. All lift
scalars belong to $J$ by the unit triangle, and any
sublist of a regular homogeneous sequence cuts in the
expected codimension, giving $\sum_{j\le i}s_j\le r_i$.

Conversely suppose \eqref{choice:counts} holds for a finite
choice of nonnegative counts $s_i$. Use the equivariant
cochain object $C$ and the unit triangle
$k\to C\to Q\xrightarrow{\partial}k[1]$ as in
\cite[Subsection~8.1]{Goel26OddP}. Consider the finite-dimensional
vector space
\[
             V_i=\operatorname{Hom}_{D^b(kE)}(k[1-2i],Q).
\]
There are linear surjections $V_i\twoheadrightarrow U_i$
by ordinary cohomology and $V_i\twoheadrightarrow J^{2i}$
by composition with $\partial$. For the former, removing
row zero gives a lift of any transgressive class by the
edge map, and conversely any lift gives a two-cell object
mapping to $C$ by completing a square of triangles whose
upper class in degree $2i-1$ is transgressive (its only
lower row is zero), so its image lies in $U_i$. The latter
surjection is exactness of the triangle, since the unit
induces the classifying map on equivariant cohomology.

Choose the $s_i$ lifts as a tuple in the irreducible affine
space $\prod_i V_i^{s_i}$. Each of the two requirements
below holds on a nonempty Zariski-open subset, so they hold
simultaneously (we do not need $V_i\to U_i\oplus J^{2i}$
to be surjective):
\begin{enumerate}
\item The chosen letters in each degree $2i-1$ are
independent and their span meets $Z_i$ only at zero.
A general $s_i$-plane in $U_i$ has this property since
$s_i\le c_i$, by general linear sections of the
projectivized cone, and failure for independent tuples is
closed by projective incidence.
\item The projected scalars form a regular sequence.
Choose them in increasing degree: with $a$ forms already
chosen, every associated prime of their complete
intersection has height $a$; at the next index $i$ one has
$a<r_i$, so none contains $\pi(J^{2i})$, and prime
avoidance supplies the next form. Expected codimension of
the projective common zero set (including emptiness at
length $h$) is Zariski-open by upper semicontinuity of
fibre dimension.
\end{enumerate}
The first condition implies freeness over the entire list.
Indeed for any nonzero sum of letters, its least-degree
component acts exactly, hence so does the sum by
successively removing the lowest term of a cycle by a
boundary. Forgetting the grading on $M$ and applying the
rank-one detection argument in \cite[Theorem~7.1, proof]{Goel26OddP}
(choosing an arbitrary vector-space complement $Q$ to
$y_1M$, which uses only finite dimension over the
algebraically closed field $k$, anticommutation, and
square-zero action) then yields ungraded freeness of $M$
over $P=\Lambda(y_1,\ldots,y_m)$; since $P$ is a
positively graded local ring and $M$ is finite-dimensional,
lifting a homogeneous basis of $M/P_+M$ gives a graded
surjection from a free graded $P$-module of the same
$k$-dimension by graded Nakayama's lemma, hence graded
freeness.

Finally define cumulative counts recursively by $a_0=0$
and $a_i=\min(r_i,a_{i-1}+c_i)$, setting $s_i=a_i-a_{i-1}$.
They satisfy \eqref{choice:counts} and maximize every
cumulative count by induction. Induction also gives
$a_k=\min_{0\le i\le k}(r_i+\sum_{i<j\le k}c_j)$.
Since $c_j=0$ beyond the top degree of $M$ and $r_i$ is
nondecreasing, $a_k$ stabilizes to $\sigma$. Divisibility
follows from freeness, and for $\sigma\ge h-3$ applying
\cite[Theorem~8.1]{Goel26OddP} to a sublist of length $h-3$ gives
$\dim_k M\ge2^h$.
\end{proof}

\section{Derived nilpotence and perfect cyclic restrictions in families}\label{der:sec}

Keep $E=(\mathbb Z/p)^h$, $p$ odd, $h\ge4$, $k=\overline{\mathbb F}_p$
and $M=H^*(X;k)$. Let $n>0$ be odd and assume that
$d_2=\cdots=d_n=0$ in the ordinary cohomological Borel
spectral sequence of $X$. Put $U=(M^n)^E$ and
$F_y=d_{n+1}y\in R^{n+1}$ for $y\in U$. Using a group basis
$g_1,\ldots,g_h$ and the Bocksteins of its dual basis for
polynomial coordinates, set
\[
  P_y(u)=\pi(F_y)(u_1^p,\ldots,u_h^p),\qquad
  D_n=p(n+1)/2,\qquad
  r=\operatorname{ht}(P_y:y\in U).
\]
For any element $x=\sum_{i=1}^h u_i(g_i-1)+Z\in kE$ with
$Z\in I^2$, write $L_x(y)=P_y(u)$.

For a linear subspace $W\subseteq U$ with $k$-basis
$y_1,\ldots,y_m$, let $S=k[w_1,\ldots,w_m]$ be its
coordinate ring and $z=\sum_{i=1}^m w_i y_i\in U\otimes_k S$
the universal letter, with $F_z=\sum_{i=1}^m w_i F_{y_i}\in
R^{n+1}\otimes_k S$ and $P_z(u)=\sum_{i=1}^m w_i P_{y_i}(u)$.
Fixing a residue class modulo $n$ and indexing in steps of
$n$, let $D_S=(M\otimes_k S,m_z)$ be the bounded complex
of $SE$-modules whose term at position $q$ (corresponding
to cohomological degree $j_0+qn$) is $M^{j_0+qn}\otimes_k S$
with differential $m_z$. When tracking the $S$-grading, we
twist position $q$ by $S(q)$ so that $m_z$ has $S$-degree
zero and $F_z$ has $S$-degree one.

\begin{theorem}\label{der:family}
Under ordinary Borel vanishing $d_2=\cdots=d_n=0$:
\begin{enumerate}
\item[(a)] There exists an integer $a\ge1$ such that the
diagonal tensor morphism
\[
   F_{z,D_S}^a: D_S\longrightarrow D_S[a(n+1)]
\]
vanishes in $D^b(SE)$ (and in the $S$-graded derived
category $D^b(\mathrm{Mod}^{\mathbb Z}(SE))$ as a map
$D_S\to D_S(a)[a(n+1)]$).
\item[(b)] Let $R$ be any commutative $S$-algebra and let
$u=(u_1,\ldots,u_h)\in R^h$, $Z\in I^2\otimes_k R$ be such
that $P_z(u)\in R^\times$ is a unit in $R$. Regard
$\Lambda=R[t]/(t^p)$ as an $R$-subalgebra of $RE$ via
$t\mapsto x=\sum_{i=1}^h u_i(g_i-1)+Z$. Then the
restriction of $D_R=D_S\otimes_S R$ to $\Lambda$ is
perfect in $D^b(\Lambda)$. Moreover, if $Z=0$ and
$R=k[u_1,\ldots,u_h,w_1,\ldots,w_m][1/P_z(u)]$ is
bi-graded with $\deg u_i=(1,0)$, $\deg w_i=(0,1)$ and
$\deg t=(1,0)$, then $D_R|_\Lambda$ is perfect in the
bi-graded derived category $D^b(\mathrm{Mod}^{\mathbb Z^2}(\Lambda))$.
\item[(c)] In particular, for any field extension $K/k$,
$y\in U_K$ and $x=\sum_i u_i(g_i-1)+Z\in KE$ with
$L_x(y)=P_y(u)\ne0$, the restriction of $D=(M_K,m_y)$ to
$A=K[t]/(t^p)$ ($t\mapsto x$) is perfect. If $\beta_j$ is
the rank in cohomological degree $j$ of its minimal bounded
free model $P$ over $A$, then
\[
   \dim_K\ker\big(x:H^j(D)\to H^j(D)\big)
      \ \le\ \beta_j\ \le\ \dim_K H^j(x^{p-1}D).
\]
In particular $x^{p-1}M^j=0$ implies $H^j(M_K,m_y)=0$.
Furthermore, if $d$ is the least nonzero homology degree
of $D$ in its residue class, then $P^{<d}=0$,
$t^{p-1}P^d=\ker(x|_{H^d(D)})$, and
$\beta_d=\dim_K\ker(x|_{H^d(D)})$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
Let $F_{z,B}:B\to B[n+1]$ denote the diagonal tensor action
of $F_z:S\to S[n+1]$ on any complex $B$ of $SE$-modules.
Take a resolution $P_\bullet\to k$ by degreewise finite
free $kE$-modules; then $P_\bullet\otimes_k S\to S$ is a
projective resolution over $SE$. Represent $F_z$ by an
$S$-graded chain map $\tilde F_z:P_\bullet\otimes_k S\to
(P_\bullet\otimes_k S)(1)[n+1]$. Since $S$ is flat over $k$,
the hypercohomology spectral sequence for the stupid
filtration of $D_S$ computing $\operatorname{Hom}^*_{D(SE)}(S,D_S)$
has $E_1^{q,s}=H^s(E;M^{j_0+qn})\otimes_k S(q)$ and
$d_1=m_z$ (up to a column sign). Precomposition by
$\tilde F_z$ preserves the stupid filtration and agrees on
$\operatorname{Hom}^*_{D(SE)}(S,D_S)$ with postcomposition
by $F_{z,D_S}$ (since $n+1$ is even, no Koszul sign
intervenes).

On the $E_{n+1}$ page of the ordinary Borel spectral
sequence of $X$ extended by scalars to $S$, we have
$E_{n+1}^{s,t}\otimes_k S=H^s(E;M^t)\otimes_k S$ by
hypothesis. For $v\in H^s(E;M^t)\otimes_k S$, the Leibniz
rule for odd $n$ gives
\[
        d_{n+1}(z\cdot v)+z\cdot d_{n+1}(v)=F_z\cdot v.
\]
In the Borel spectral sequence, $z\cdot v=(-1)^s m_z(v)$,
and $d_{n+1}$ shifts $s$ by the even integer $n+1$, so
both $z\cdot v$ and $z\cdot d_{n+1}(v)$ carry the same
sign $(-1)^s$. Hence if $m_z(v)=0$, then
$F_z\cdot v=(-1)^s m_z(d_{n+1}(v))$ lies in
$\operatorname{im}(m_z)$ in bidegree $(s+n+1,t)$. Thus
$F_z$ annihilates the $E_2$ page of the hypercohomology
spectral sequence for $D_S$, hence annihilates $E_\infty$.
Since $D_S$ is bounded of length $L$, the stupid filtration
has length $L$, so $F_{z,D_S}^L$ kills
$\operatorname{Hom}^*_{D(SE)}(S,D_S)$ (and the same holds
in the $S$-graded derived category).

The class of objects $B$ for which some power of
$F_{z,D_S}$ kills $\operatorname{Hom}^*(B,D_S)$ under
postcomposition is closed under shifts and distinguished
triangles (adding exponents in extensions). Every finite
$kE$-module $M^t$ has a finite composition series with
simple factors $k$; base-changing to $S$ gives a finite
filtration of $M^t\otimes_k S$ with quotients $S$ (twisted
by $q$ in the graded case). Since $D_S$ is bounded, this
property holds for $B=D_S$. Applying $F_{z,D_S}^a$ to
$\mathrm{id}_{D_S}$ gives $F_{z,D_S}^a=0$.

\paragraph{Part (b).}
Let $P_\bullet\to S$ be a resolution by free $SE$-modules
(for instance $P_\bullet=P^k_\bullet\otimes_k S$ from a
free $kE$-resolution $P^k_\bullet\to k$). Then
$P_\bullet\otimes_S D_S\to D_S$ is a quasi-isomorphism from
a bounded-above complex of projective $SE$-modules, and
$F_{z,D_S}^a$ is represented by an $SE$-linear chain map
$\phi:P_\bullet\otimes_S D_S\to(P_\bullet\otimes_S D_S)[a(n+1)]$.
By Part~(a), $\phi$ vanishes in $D^b(SE)$, hence is
$SE$-linearly null-homotopic: $\phi=dh+hd$. Because
$P_\bullet\to S$ is $S$-contractible and $D_S$ is termwise
free over $S$, base-changing along any commutative
$S$-algebra $R$ preserves both the free resolution
$P_\bullet\otimes_S R\to R$ and the quasi-isomorphism
$(P_\bullet\otimes_S D_S)\otimes_S R\to D_R$, and yields
$\phi\otimes_S R=d(h\otimes_S R)+(h\otimes_S R)d$. Thus
$F_{z,D_R}^a=0$ in $D^b(RE)$ (with no flatness assumption
on $R$). Forming the distinguished triangle
\[
   R\xrightarrow{F_z^a} R[a(n+1)]\longrightarrow K_R
     \longrightarrow R[1]
\]
in $D^b(RE)$ and tensoring with $D_R$ over $R$ splits the
triangle, so $D_R[1]$ (and hence $D_R$, up to shift) is a
direct summand of $K_R\otimes_R D_R$ in $D^b(RE)$.

Restrict along the $R$-algebra homomorphism
$\Lambda=R[t]/(t^p)\to RE$, $t\mapsto x$. Restriction of
scalars is exact on complexes of modules, hence induces an
exact triangulated functor $D^b(RE)\to D^b(\Lambda)$.
By the periodic resolution computation in
\cite[Lemma~7.3]{Goel26OddP} applied to the trivial module over $R$
(which uses only polynomial expressions in $u_1,\ldots,u_h$
and the coefficients of $Z$, with no denominators),
$\operatorname{res}_\Lambda(F_z)\in\operatorname{Ext}^{n+1}_\Lambda(R,R)$
is represented by $\gamma^{(n+1)/2}P_z(u)$ times the
even periodic shift of degree $n+1$ on the periodic free
resolution of $R$ over $\Lambda$, with $\gamma\in k^\times$.
Since $P_z(u)\in R^\times$ is a unit, $\operatorname{res}_\Lambda(F_z^a)$
is a unit times the periodic shift of degree $a(n+1)$.
Its mapping cone $K_R|_\Lambda$ is therefore quasi-isomorphic
to the truncation consisting of the first $a(n+1)$ free
terms of the periodic resolution of $R$ over $\Lambda$, a
bounded complex of finite free $\Lambda$-modules.

Because $D_R$ is built in finitely many exact triangles in
$D^b(RE)$ from shifts of $R$ (base-changing the composition
series of $M$), the exact functor $(K_R\otimes_R-)|_\Lambda$
builds $(K_R\otimes_R D_R)|_\Lambda$ in finitely many
triangles in $D^b(\Lambda)$ from shifts of $K_R|_\Lambda$.
Thus $(K_R\otimes_R D_R)|_\Lambda$ is perfect over
$\Lambda$, and so is its direct summand $D_R|_\Lambda$.
In the bi-graded case ($Z=0$), the periodic resolution of
$R$ over $\Lambda$ has term $\Lambda(-pm,0)$ in homological
degree $2m$, so multiplication by $P_z(u)^a$ of bidegree
$(aD_n,a)$ is a bi-graded isomorphism
$\Lambda(-aD_n,0)\xrightarrow{\sim}\Lambda(0,a)$, giving
the exact same proof in $D^b(\mathrm{Mod}^{\mathbb Z^2}(\Lambda))$.

\paragraph{Part (c).}
Specializing $S\to K$ at $y\in U_K$ and taking $R=K$ gives
perfectness of $D|_A$. Let $P$ be a minimal bounded free
complex over $A=K[t]/(t^p)$ quasi-isomorphic to $D|_A$.
Since $P$ is bounded projective and bounded injective over
the Frobenius algebra $A$, there exist $A$-linear chain
quasi-isomorphisms $i:P\to D$ and $r:D\to P$ whose
composite $r\circ i$ is $A$-linearly homotopic to
$\mathrm{id}_P$. Passing to termwise norm images preserves
both maps and the homotopy, so $H^j(t^{p-1}P)$ injects into
$H^j(x^{p-1}D)$. Since $P$ is minimal, $t^{p-1}P$ has zero
differential and dimension $\beta_j$ in degree $j$, giving
$\beta_j\le\dim_K H^j(x^{p-1}D)$.

Next, $H^j(D)\cong H^j(P)$ is a subquotient of $A^{\beta_j}$.
Submodules inherit the kernel bound $\dim\ker(t)\le\beta_j$
and quotients inherit the cokernel bound, which equals the
kernel dimension for finite-dimensional modules; hence
$\dim_K\ker(x|_{H^j(D)})\le\beta_j$. Nilpotence of $x$
gives $H^j(D)=0$ whenever $x^{p-1}M^j=0$.

Finally, let $d$ be the least nonzero homology degree of
$D$ in its residue class. If $P$ had a nonzero term in a
degree $d'<d$, then by minimality of $P$ the socle
$t^{p-1}P^{d'}$ would lie in $\ker(d_P^{d'})$ with no
incoming differential at the lowest nonzero degree of $P$,
forcing nonzero homology below $d$, a contradiction. Thus
$P^{<d}=0$. Hence $H^d(D)\cong H^d(P)=\ker(d_P^d:P^d\to P^{d+n})$
is a submodule of $P^d=A^{\beta_d}$ containing the entire
socle $t^{p-1}P^d$ (since $d_P^d(P^d)\subseteq tP^{d+n}$).
Since $\ker(t|_{P^d})=t^{p-1}P^d$, we obtain
$\ker(x|_{H^d(D)})=t^{p-1}P^d$ and
$\beta_d=\dim_K\ker(x|_{H^d(D)})$.
\end{proof}

\begin{remark}\label{der:dual}
Because $E$ is abelian, the un-inverted transpose $M^*$
with action $(g\cdot\lambda)(v)=\lambda(gv)$ is a $kE$-module
on which $X(u)=\sum_i u_i(g_i-1)$ acts literally as
$X(u)^{\mathsf T}$, preserving the norm rank
$\operatorname{rank}(X(u)^{p-1}|_{M^j})$ at every $u\in k^h$.
For this action, $(-)^*$ is a symmetric monoidal exact
functor on $D^b(kE)^{\mathrm{op}}\to D^b(kE)$ fixing the
periodic generator $0\to k\to D_p\to D_p\to k\to0$ of
\cite[Lemma~7.3]{Goel26OddP} via the pairing $\langle v^a,v^b\rangle=\delta_{a+b,p-1}$.
Hence $(F_{z,D_S}^*)^a=0$ in $D^b(SE)$ with the exact same
polynomial $P_z(u)$, so Theorem~\ref{der:family} applies
verbatim to the reversed dual complex $D_S^*$ with degrees
negated.
\end{remark}

\begin{corollary}\label{der:height}
In the setting of Theorem~\ref{der:family}, put
\[
   B_j=\operatorname{span}_k\{L_x:x^{p-1}M^j=0\}\subseteq U^*
\]
for each occupied $j$. Suppose $h\ge4$ and $r\ge h-3$.
If $\dim(B_j+B_l)\ge h-3$ for every even occupied $j$ and
odd occupied $l$, then $\dim_k M\ge2^h$. In particular
this holds whenever $I^{p-1}M=0$.
\end{corollary}

\begin{proof}
In a deficit $\dim_k M<2^h$, freeness of the $E$-action
implies $p^h\mid\chi(X)$ and hence $\chi(X)=0$. Since $n$
is odd, any $y\in U$ with $H(M,m_y)\ne0$ must have nonzero
homology in both parities. By Theorem~\ref{der:family}(c),
the nonexact locus $\mathcal Z=\{y\in U:H(M,m_y)\ne0\}$
is contained in the finite union of annihilators of the
spaces $B_j+B_l$, so $c_{(n+1)/2}\ge h-3$. Since
$r_{(n+1)/2}\ge r\ge h-3$, Theorem~\ref{choice:main}
(using $h-3$ letters in degree $n$) yields $\dim_k M\ge2^h$.
If $I^{p-1}M=0$, every nonzero linear direction is
available in every degree; by infinitude of $k$ and
surjectivity of Frobenius, the evaluations $L_x$ span a
space of the dimension of $\operatorname{span}\{\pi(F_y):y\in U\}$,
which is at least $r\ge h-3$.
\end{proof}

\section{Local splitting on components and the derived homology upper bound}\label{rel:sec}

Keep the hypotheses of Section~\ref{der:sec}: $n>0$ odd and
$d_2=\cdots=d_n=0$ in the ordinary cohomological Borel
spectral sequence of $X$. Write
$\mathcal Z=\{y\in U:H(M,m_y)\ne0\}$,
$N_j(x)=\dim_k x^{p-1}M^j$, and
$b_j=\max_{u\in k^h}\operatorname{rank}(X(u)^{p-1}|_{M^j})$.

\begin{lemma}\label{rel:split}
Let $S$ be a Noetherian local ring with residue field $K$,
and $\Lambda=S[t]/(t^p)$. Let $D'$ be a bounded complex of
finite $\Lambda$-modules that are free over $S$. If
$K\otimes_S D'$ is perfect over $K[t]/(t^p)$, then $D'$
contains a minimal bounded free $\Lambda$-model $P$ as an
actual direct summand of complexes, with acyclic complement.
\end{lemma}

\begin{proof}
Take a minimal bounded-above free resolution $f:P\to D'$
over the Noetherian local ring $\Lambda$, obtained by
cancelling unit entries from the top down in a bounded-above
resolution by finite free $\Lambda$-modules. Its cone $C$
is a bounded-above acyclic complex of finite free
$S$-modules, hence splits over $S$ from the top down.
Reducing modulo the maximal ideal of $S$ therefore preserves
the quasi-isomorphism $f$, and $K\otimes_S P$ remains
minimal over $K[t]/(t^p)$. Since $K\otimes_S D'$ is perfect
over $K[t]/(t^p)$, the derived tensor
$K\otimes^L_{K[t]/(t^p)}(K\otimes_S D')$ has bounded
homology, which is computed by $K\otimes_{K[t]/(t^p)}(K\otimes_S P)$
with zero differential. Thus $K\otimes_S P$ is bounded,
and hence $P$ is bounded.

Since $\Lambda\cong\operatorname{Hom}_S(\Lambda,S)$ as
$\Lambda$-modules via the pairing into the coefficient of
$t^{p-1}$, adjunction shows that every finite free
$\Lambda$-module is injective for $S$-split exact sequences.
Because $C$ is $S$-contractible and $P$ is bounded,
filtering $\operatorname{Hom}_\Lambda^\bullet(C,P)$ by the
terms of $P$ shows that $\operatorname{Hom}_\Lambda^\bullet(C,P)$
is acyclic. Hence there exists a $\Lambda$-linear chain map
$g:D'\to P$ with $g\circ f$ homotopic to $\mathrm{id}_P$.
By minimality of $P$, $g\circ f\equiv\mathrm{id}_P$ modulo
the maximal ideal of $\Lambda$, so $g\circ f$ is invertible
in every degree. Setting $r=(g\circ f)^{-1}\circ g$ yields
a retraction $r\circ f=\mathrm{id}_P$.
\end{proof}

For an irreducible component $Z$ of $\mathcal Z$ of
codimension $c$ in $U$, choose a residue class modulo $n$
in which multiplication by the generic letter $y$ on $Z$
has nonzero homology, and let $d,D$ be its least and
greatest nonzero homology degrees in that residue class.
Put $q_{\mathrm{deg}}=1$ if $Z$ equals its linear span $W$,
and otherwise let $q_{\mathrm{deg}}\ge2$ be the least
degree of a nonzero homogeneous polynomial on $W$ vanishing
on $Z$.

\begin{theorem}\label{rel:main}
Let $x=\sum_i u_i(g_i-1)+Z_0$ ($Z_0\in I^2$) be such that
$L_x$ is not identically zero on $Z$. Then $N_d(x),N_D(x)\ge1$.
For $c\ge1$, put
\[
  a_0=a_c=1,\qquad a_1=c\ \ (c\ge2),\qquad
  a_i=2(c-i)+1\ \ (2\le i<c).
\]
Then for every $0\le i\le c$,
\[
   N_{d+in}(x),N_{D-in}(x)\ \ge\
      a_i+(q_{\mathrm{deg}}-1)\big(1+\mathbf 1_{\{0<i<c\}}\big).
\]
Moreover, setting $\beta_d=\dim_{k(Z)}\ker(x|_{H^d(M_{k(Z)},m_y)})$,
one has $N_{d+n}(x)\ge\beta_d+(c-1)+(q_{\mathrm{deg}}-1)(1+\mathbf 1_{\{c>1\}})$
for $c\ge1$. In particular a single full block at either
end ($N_d(x)=1$ or $N_D(x)=1$) forces $Z$ to be linear.
For $c\ge1$, set
\[
   R_c=2(c+1)+2\sum_{j=2}^{c-1}\min(c-1,2(c-j)).
\]
Then
\[
   \sum_{\substack{d\le j\le D\\j\equiv d\bmod n}}N_j(x)
     \ \ge\ \max\{p^{c/(p-1)},\min(2^c,R_c)\}+2c(q_{\mathrm{deg}}-1).
\]
If the first run of nonzero counts $N_{d+in}(x)$ from $d$
in steps of $n$ has length exactly $c+1$, one may replace
the maximum by $2^c$.
\end{theorem}

\begin{proof}
Take $S=k[U]_{\mathfrak p}$ at the prime $\mathfrak p$ of
$Z$, with residue field $K=k(Z)$, and let $D'$ be the
universal multiplication complex in the chosen residue over
$S$, with $t$ acting by $x$. By Theorem~\ref{der:family}(c),
$K\otimes_S D'$ is perfect over $K[t]/(t^p)$, so
Lemma~\ref{rel:split} splits off a minimal bounded free
$\Lambda$-model $P$ as a direct summand of $D'$. In
particular $P/tP\cong t^{p-1}P$ is a direct summand of the
norm-image complex $t^{p-1}D'$ over $S$.

Reducing modulo $\mathfrak p$ yields a minimal bounded free
model $P_K$ of $D'_K$ over $K[t]/(t^p)$, whose first and
last nonzero terms lie in degrees $d$ and $D$ by
Theorem~\ref{der:family}(c) and Remark~\ref{der:dual},
with rank $\beta_d$ in degree $d$. Thus $N_d(x),N_D(x)\ge1$,
and we assume $c>0$.

By minimality of $\mathfrak p$ in $\mathcal Z$, $D'$ is
exact away from the closed point of $\operatorname{Spec}S$,
so $P$ is split exact over $\Lambda$ on the punctured
spectrum by bounded freeness. Hence $P/tP$ is a minimal
bounded free $S$-complex with nonzero finite-length
homology over the regular local ring $S$ of dimension $c$.
Its first and last segments separated by zero differentials
are nonempty minimal complexes with nonzero finite-length
homology. Applying the free-complex bounds in the proof of
\cite[Theorem~7.6]{Goel26OddP} (using \cite[Theorem~2]{Walker},
\cite[p.~73]{Simon} and \cite[Corollary~1.2]{Goel26ABI}) to the first
segment and the dual of the last gives at least $c$
consecutive nonzero maps in each segment, with generic
differential ranks $r_1=\beta_d\ge1$ and $r_i\ge c-i+1$
for $2\le i\le c$. Hence $\beta_{d+n}=r_1+r_2\ge\beta_d+c-1$
(for $c\ge2$, and $\beta_{d+n}\ge r_1=\beta_d$ for $c=1$),
while $\beta_{d+in},\beta_{D-in}\ge a_i$ and the first
segment has total rank at least the stated maximum (or
$2^c$ when the first run of nonzero norm counts has length
$c+1$, forcing the first segment to have exactly $c$ maps).

If $q_{\mathrm{deg}}>1$, the linear span $W$ of $Z$ has
generic point in $\operatorname{Spec}S\setminus\{\mathfrak p\}$,
so $P/tP$ is split exact there. Each of its nonzero maps
in a segment therefore has positive rank at the generic
point of $W$ and rank zero at $\mathfrak p$. If $u_j$ is
the rank of the original norm-image map $j\to j+n$ at $Z$,
the direct-summand decomposition shows that its rank at
the generic point of $W$ strictly exceeds $u_j$ (since the
complementary map's rank cannot drop under generization).
The original map has entries linear in the letter
coordinates before localization; a surviving $(u_j+1)$-minor
on $W$ vanishing on $Z$ gives $u_j\ge q_{\mathrm{deg}}-1$.
At $\mathfrak p$, these ranks come entirely from the
complement of $P/tP$, where square zero gives term rank
at least the sum of the two incident ranks. Accounting
for the first $c$ maps from either end yields all stated
increments.
\end{proof}

\begin{theorem}\label{der:upper}
Under ordinary Borel vanishing $d_2=\cdots=d_n=0$, let
$Z\subseteq U$ be any irreducible closed subvariety of
codimension $c$ (including $Z=U$), $K=k(Z)$, and $y\in U_K$
its generic letter. Fix $d$ and put $q=b_d$,
$l=b_{d-n}+b_{d+n}$. If
\[
          r-c>\left\lfloor (q+1)^2/4\right\rfloor,
\]
then
\[
          \dim_K H^d(M_K,m_y)\ \le\ \min\{q,l\}.
\]
If $d$ is the least nonzero homology degree of $(M_K,m_y)$
in its residue class, then
$\dim_K H^d(M_K,m_y)\le\min\{b_d,b_{d+n}\}$.
\end{theorem}

\begin{proof}
Put $H=H^d(M_K,m_y)$ and $a=\dim_K H$. By the rational
direction argument in \cite[Theorem~7.12, proof]{Goel26OddP} (which
uses only the height $r$ of $(P_{y_i})$ and the degree
$[K:K^p]=p^{\dim Z}$), every $K$-linear subspace of $K^h$
of codimension strictly less than $r-c$ contains a vector
$u$ with $P_y(u)\ne0$.

For any $u\in K^h$ with $P_y(u)\ne0$, Theorem~\ref{der:family}(c)
gives a minimal bounded free model $P$ of $(M_K,m_y)|_A$
with ranks $\beta_j\le b_j$ and
$\dim_K\ker(X(u)|_H)\le\beta_d\le q$.
Moreover, if $X(u)$ annihilates $H$, then $a=\dim_K H\le\beta_d$
and necessarily $\beta_d\le\beta_{d-n}+\beta_{d+n}$.
Indeed, if $\beta_d>\beta_{d-n}+\beta_{d+n}$, diagonal
reduction over the principal ideal ring $A=K[t]/(t^p)$
would produce a free $A$-summand of rank at least
$\beta_d-\beta_{d+n}>\beta_{d-n}$ inside $\ker(d_P^d)$,
whose quotient by $\operatorname{im}(d_P^{d-n})$ would
possess a nonzero free $A$-quotient---a quotient of $H$,
contradicting $X(u)H=0$. Hence $X(u)H=0$ implies
$a\le\beta_d\le\beta_{d-n}+\beta_{d+n}\le l$ (and
$a\le\beta_{d+n}\le b_{d+n}$ when $P^{d-n}=0$, which holds
at the least nonzero homology degree by
Theorem~\ref{der:family}(c)).

If $a>q$, choose an $E$-stable $(q+1)$-dimensional subspace
of $H$ using nilpotence of $I$. By the Schur--Jacobson
bound for commuting nilpotent operators (recalled in
\cite[Theorem~7.12, proof]{Goel26OddP}), the $K$-linear subspace of
directions killing this $(q+1)$-space has codimension at
most $\lfloor(q+1)^2/4\rfloor<r-c$, yielding $u$ with
$P_y(u)\ne0$ and $\dim_K\ker(X(u)|_H)\ge q+1$, a
contradiction. Thus $a\le q$. Applying the same dimension
bound to $H$ itself gives a direction $u$ with $P_y(u)\ne0$
killing $H$, hence $a\le l$ (or $a\le b_{d+n}$ at the least
nonzero homology degree).
\end{proof}

\section{Global derived norm-shift maps and the single-block theorem}\label{glob:sec}

We now construct a canonical norm-shift bundle map directly
from Theorem~\ref{der:family}(b), avoiding the polynomial
anticommutator of \cite{Goel26OddP}.

\begin{proposition}\label{glob:shift}
Keep $d_2=\cdots=d_n=0$. Let $K/k$ be a field extension
($K=k$ in the two-factor case below), let $W\subseteq U$
be a nonzero $k$-linear subspace (or fix a single generic
letter $y\in U_K$, in which case omit the $\mathbb P(W)$
factor and second twist), let $V_0\subseteq K^h$ be a
nonzero $K$-linear subspace, and set
\[
  \Omega_0=(\mathbb P(V_0)\times\mathbb P(W))\setminus\{P_z(u)=0\}
\]
(or $\Omega_0=\mathbb P(V_0)\setminus\{P_y|_{V_0}=0\}$ for
a single letter). Let $D_{\ge d}$ be a direct summand of
$D=(M,m_z)$ (in a residue class modulo $n$) satisfying
$H^{<d}(D_{\ge d}\otimes k(x))=0$ at every point $x\in\Omega_0$
(for instance $D_{\ge d}^{<d}=0$, or a single letter $y$
with $d$ the least nonzero homology degree). Suppose that
at every $x\in\Omega_0$ the minimal free cyclic rank
$\beta_d(x)$ equals a constant $a\ge1$, and (in the
two-factor case) that $X(u)^{p-1}\mathcal D_x^d$ has
constant dimension $a$ at every $x\in\Omega_0$, forming a
rank-$a$ vector subbundle
$\mathcal E_0\subseteq M^d\otimes\mathcal O_{\Omega_0}$
(for a single letter $y$ with $X(u)$ killing $H=H^d(D_{\ge d})$
on $V_0$, take $\mathcal E_0=H\otimes_K\mathcal O_{\Omega_0}$
via the isomorphism $t^{p-1}P_x^d\xrightarrow{\sim}H$).
Then there is a global morphism of vector bundles on $\Omega_0$,
\[
   \Psi:\mathcal E_0\longrightarrow M^{d+n}\otimes\mathcal O_{\Omega_0}(-1,1)
   \qquad(\text{or }\Psi:H\otimes_K\mathcal O_{\Omega_0}(1)
         \to M^{d+n}\otimes_K\mathcal O_{\Omega_0}\text{ for fixed }y),
\]
whose image at every point $x=(u,z)\in\Omega_0$ lies in
$X(u)^{p-1}M^{d+n}$, and such that $\Psi_x$ is injective
whenever $\ker(d_{P_x}^d)=t^{p-1}P_x^d$ (equivalently
$\dim H^d(D_{\ge d}\otimes k(x))=a$ when $D_{\ge d}^{<d}=0$,
or automatically when $\mathcal E_0=H\otimes\mathcal O_{\Omega_0}$).
\end{proposition}

\begin{proof}
Write the proof in the two-factor case; the single-letter
case is identical with the second grading omitted.
Because $P_z(u)$ is homogeneous of positive degree $D_n$
in $u$ and $1$ in $z$, the divisor $\{P_z(u)=0\}$ is ample
on $\mathbb P(V_0)\times\mathbb P(W)$, so $\Omega_0$ is an
affine smooth scheme. Moreover, $P_z(u)\ne0$ forces
$u\ne0$ and $z\ne0$, so $\mathbb G_m\times\mathbb G_m$ acts
freely on $\operatorname{Spec}R_{\mathrm{bg}}$, where
$R_{\mathrm{bg}}=K[V_0,W][1/P_z(u)]$, with quotient
$\Omega_0$. By faithfully flat descent, bi-graded
$R_{\mathrm{bg}}$-modules correspond equivalently to
quasi-coherent sheaves on $\Omega_0$, with
$R_{\mathrm{bg}}(i,j)$ corresponding to
$\mathcal O_{\Omega_0}(i,j)$. Under this equivalence,
$\Lambda_{\mathrm{bg}}=R_{\mathrm{bg}}[t]/(t^p)$
($\deg t=(1,0)$) corresponds to the finite locally free
$\mathcal O_{\Omega_0}$-algebra
$\mathcal A=\bigoplus_{i=0}^{p-1}\mathcal O_{\Omega_0}(-i,0)t^i$,
satisfying the Frobenius isomorphism
$\mathcal A\cong\mathcal{H}om_{\mathcal O_{\Omega_0}}(\mathcal A,\mathcal O_{\Omega_0})\otimes\mathcal O_{\Omega_0}(-(p-1),0)$.
Because $\Omega_0$ is affine, every vector bundle is
projective in $\mathrm{Coh}(\Omega_0)$, and every locally
free $\mathcal A$-module is injective for
$\mathcal O_{\Omega_0}$-split exact sequences.

Set $\mathcal D^{d+qn}=M^{d+qn}\otimes\mathcal O_{\Omega_0}(0,q)$
for the terms of $D_{\ge d}$, so $d_{\mathcal D}=m_z$ has
bidegree $(0,0)$ and $t=X(u):\mathcal D^{d+qn}\to\mathcal D^{d+qn}(1,0)$
commutes with $m_z$. By Theorem~\ref{der:family}(b),
$\mathcal D|_{\mathcal A}$ is perfect in
$D^b(\mathrm{Coh}(\Omega_0,\mathcal A))$, meaning it is a
direct summand of a bounded complex of finite locally free
$\mathcal A$-modules. Taking a bounded-above resolution $\mathcal F^\bullet\to\mathcal D$
by finite locally free $\mathcal A$-modules and truncating
below a degree $m$ strictly less than both the lowest
occupied degree of $\mathcal D$ and $2-N$ (where
$\operatorname{Ext}^{>N}_{\Gamma(\Omega_0,\mathcal A)}(\mathcal D,-)=0$)
replaces $\mathcal F^{<m}$ by $\ker(d_{\mathcal F}^m)$ in
degree $m-1$, which is finitely generated projective over
$\Gamma(\Omega_0,\mathcal A)$ and hence locally free over
$\mathcal A$ (every stalk $\mathcal A_x=\mathcal O_{\Omega_0,x}[t]/(t^p)$
being local), yielding a bounded
complex $\mathcal P$ of finite locally free $\mathcal A$-modules
and an $\mathcal A$-linear quasi-isomorphism $i:\mathcal P\to\mathcal D$. Since
$\operatorname{cone}(i)$ is a bounded acyclic complex of
vector bundles on the affine scheme $\Omega_0$, it is
$\mathcal O_{\Omega_0}$-contractible. Hence
$\operatorname{Hom}_{\mathcal A}^\bullet(\operatorname{cone}(i),\mathcal P)$
is acyclic, giving an $\mathcal A$-linear chain map
$r:\mathcal D\to\mathcal P$ with $r\circ i-\mathrm{id}_{\mathcal P}=d_{\mathcal P}h+hd_{\mathcal P}$
for an $\mathcal A$-linear homotopy $h$; moreover, base
change to any fibre $k(x)$ preserves the quasi-isomorphism $i$.

\paragraph{Splitting off $\mathcal P^{<d}$ and unit entries
at $d$.}
If the least nonzero degree $j_{\min}$ of $\mathcal P$
satisfies $j_{\min}<d$, then at every $x\in\Omega_0$ we
have $H^{j_{\min}}(\mathcal P\otimes k(x))=H^{j_{\min}}(\mathcal D\otimes k(x))=0$,
so $d_{\mathcal P}^{j_{\min}}\otimes k(x)$ is injective.
Since $\Omega_0$ is reduced, the cokernel of
$d_{\mathcal P}^{j_{\min}}$ is $\mathcal O_{\Omega_0}$-locally
free; hence $d_{\mathcal P}^{j_{\min}}$ is
$\mathcal O_{\Omega_0}$-split and therefore $\mathcal A$-split
by injectivity of $\mathcal P^{j_{\min}}$. Splitting off
$\mathcal P^{j_{\min}}\xrightarrow{\sim}\operatorname{im}(d_{\mathcal P}^{j_{\min}})$
and inducting removes all terms below $d$, so $\mathcal P^{<d}=0$.

Next consider $\bar d:\mathcal P^d/t\mathcal P^d\to\mathcal P^{d+n}/t\mathcal P^{d+n}$.
At every $x\in\Omega_0$, $\dim\ker(\bar d_x)=\beta_d(x)=a$
is constant. Since $\Omega_0$ is reduced and affine,
$\mathcal K=\ker(\bar d)$ is a rank-$a$ subbundle with a
complement $\mathcal C$, so
$\mathcal P^d/t\mathcal P^d=\mathcal K\oplus\mathcal C$.
Lifting $\mathcal K,\mathcal C$ to $\mathcal A$-maps from
$\mathcal K\otimes\mathcal A$ and $\mathcal C\otimes\mathcal A$
to $\mathcal P^d$ gives an $\mathcal A$-linear isomorphism
modulo the nilpotent ideal $(t)$, hence an isomorphism
$\mathcal P^d\cong\mathcal P_0^d\oplus\mathcal Q$ by
Nakayama's lemma. On $\mathcal Q$, $d_{\mathcal P}^d$ is
injective on every fibre (being injective modulo $t$), so
it splits over $\mathcal O_{\Omega_0}$ and hence over
$\mathcal A$. Splitting off $\mathcal Q\xrightarrow{\sim}d_{\mathcal P}^d(\mathcal Q)$
leaves $\mathcal P^{<d}=0$, $\operatorname{rank}(\mathcal P^d/t\mathcal P^d)=a$,
and $d_{\mathcal P}^d(\mathcal P^d)\subseteq t\mathcal P^{d+n}$.

\paragraph{The norm-shift morphism.}
On $t^{p-1}\mathcal P^d\subseteq\mathcal P^d$, we have
$r\circ i=\mathrm{id}+d_{\mathcal P}h+hd_{\mathcal P}=\mathrm{id}$
because $\mathcal P^{<d}=0$ and
$t^{p-1}h(d_{\mathcal P}^d(\mathcal P^d))\subseteq t^p\mathcal P^d=0$.
In the two-factor case, $i_x$ maps $t^{p-1}\mathcal P_x^d$
injectively into $X(u)^{p-1}\mathcal D_x^d=\mathcal E_{0,x}$
at every $x\in\Omega_0$ (both having dimension $a$), giving
an isomorphism of bundles $t^{p-1}\mathcal P^d\xrightarrow{\sim}\mathcal E_0$.
In the single-letter case, since $\mathcal P^{<d}=0$ and
$d_{\mathcal P}^d(\mathcal P^d)\subseteq t\mathcal P^{d+n}$,
we have $t^{p-1}\mathcal P^d\subseteq\ker(d_{\mathcal P}^d)=H^d(\mathcal P)$,
and composing with $H^d(i):H^d(\mathcal P)\xrightarrow{\sim}H\otimes_K\mathcal O_{\Omega_0}$
gives a bundle map that is an isomorphism on every fibre
by Theorem~\ref{der:family}(c), hence an isomorphism
$t^{p-1}\mathcal P^d\xrightarrow{\sim}H\otimes_K\mathcal O_{\Omega_0}$.
Note that in the single-letter case the resulting map
$\Psi:H\otimes_K\mathcal O_{\Omega_0}\to M^{d+n}\otimes_K\mathcal O_{\Omega_0}(-1)$
twists by $\mathcal O_{\Omega_0}(1)$ to
$H\otimes_K\mathcal O_{\Omega_0}(1)\to M^{d+n}\otimes_K\mathcal O_{\Omega_0}$.

Since $t^{p-1}:(\mathcal P^d/t\mathcal P^d)(-(p-1),0)\xrightarrow{\sim}t^{p-1}\mathcal P^d$
is an isomorphism and $p\ge3$, define a morphism of vector
bundles on $\Omega_0$ by sending a local section $a_0\in\mathcal E_0$
to $e\in\mathcal P^d(-(p-1),0)$ with $t^{p-1}e=a_0$ and setting
\[
   \Psi(a_0)=i\big(t^{p-2}d_{\mathcal P}^d(e)\big)
     \in\mathcal D^{d+n}(-1,0)=M^{d+n}\otimes\mathcal O_{\Omega_0}(-1,1).
\]
This is independent of the choice of lift $e$: changing $e$
by $tw$ changes $t^{p-2}d_{\mathcal P}^d(e)$ by
$t^{p-1}d_{\mathcal P}^d(w)\in t^p\mathcal P^{d+n}=0$.
Because $d_{\mathcal P}^d(e)\in t\mathcal P^{d+n}(-(p-1),0)$,
we have $t^{p-2}d_{\mathcal P}^d(e)\in t^{p-1}\mathcal P^{d+n}(-1,0)$,
so $\Psi(a_0)$ lies in $X(u)^{p-1}M^{d+n}$ at every point.
For $y_0=t^{p-2}d_{\mathcal P}^d(e)\in t^{p-1}\mathcal P^{d+n}$,
we compute
\[
  (r\circ i)(y_0)=y_0+d_{\mathcal P}^d(h(y_0))+h(d_{\mathcal P}^{d+n}(y_0))=y_0,
\]
since $d_{\mathcal P}^d(h(y_0))\in t^{p-1}d_{\mathcal P}^d(\mathcal P^d)\subseteq t^p\mathcal P^{d+n}=0$
and $d_{\mathcal P}^{d+n}(y_0)=t^{p-2}d_{\mathcal P}^{d+n}(d_{\mathcal P}^d(e))=0$.
Hence $\Psi_x(a_0)=0$ if and only if
$t^{p-2}d_{\mathcal P,x}^d(e)=0$. Passing to the minimal
summand $P_x$ of $\mathcal P_x$ (which satisfies
$P_x^d=\mathcal P_x^d\cong A^a$ and through which
$d_{\mathcal P,x}^d$ factors) and writing
$d_{P_x}^d=t\Phi_x$ on $A^a\to A^{\beta_{d+n}}$, this means
$\Phi_x(e)\in t P_x^{d+n}$, which fails for every
$e\notin t P_x^d$ precisely when every invariant
factor of $d_{P_x}^d$ is $t^1$, i.e., when
$\ker(d_{P_x}^d)=t^{p-1}P_x^d$.
\end{proof}

\begin{lemma}\label{ppow:irred}
Let $Z\subseteq U$ be an irreducible closed subvariety of
codimension $c$, $K=k(Z)$, $y\in U_K$ its generic letter,
and $V\subseteq K^h$ a $K$-linear subspace of codimension
$s$. Set $\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}$.
\begin{enumerate}
\item[(a)] For every integer $m$ with $1\le m<r-c-s$,
every irreducible closed subvariety
$W\subseteq\{P_y|_V=0\}\subset\mathbb P(V)_K$ of
codimension $m$ in $\mathbb P(V)_K$ has degree divisible
by $p$. Consequently, pullback induces an isomorphism
\[
  \mathrm{CH}^m(\mathbb P(V)_K)/p\,\mathrm{CH}^m(\mathbb P(V)_K)
    \xrightarrow{\ \sim\ }
  \mathrm{CH}^m(\Omega_0)/p\,\mathrm{CH}^m(\Omega_0)
  \qquad(0\le m<r-c-s).
\]
In particular, if $r-c-s\ge2$, then in any linear
coordinates $\xi_1,\ldots,\xi_e$ on $V$, every irreducible
factor of $P_y|_V$ in $K[\xi_1,\ldots,\xi_e]$ lies in
$K[\xi_1^p,\ldots,\xi_e^p]$ and has degree divisible by $p$.
\item[(b)] If moreover $Z$ is linear and $V=K^h$ with
$r-c\ge2$, then $P_y$ is irreducible over $K$ of degree
$D_n=p(n+1)/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $y=\sum_{i=1}^N t_i y_i$ in a $k$-basis of $U$. As
in \cite[Theorem~7.12, proof]{Goel26OddP}, $[K:K^p]=p^{\dim Z}$, so
$\operatorname{span}_{K^p}(t_1,\ldots,t_N)$ has a basis
$w_1,\ldots,w_\sigma$ of size $\sigma\ge N-c$. Writing
$t_i=\sum_a c_{ai}w_a$ ($c_{ai}\in K^p$), the forms
$G_a(u)=\sum_i c_{ai}P_{y_i}(u)$ generate an ideal of
height at least $r-c$ in $K[u]$, and hence their
restrictions $G_a|_V$ generate an ideal of height at least
$r-c-s$ in $K[\xi_1,\ldots,\xi_e]$. Thus the common zero
locus $\Sigma_G=V(G_1|_V,\ldots,G_\sigma|_V)\subseteq\mathbb P(V)_K$
has codimension at least $r-c-s$ in $\mathbb P(V)_K$.
At any point $v\in\{P_y|_V=0\}(K^{\mathrm{sep}})$ we have
$0=P_y(v)=\sum_a w_a G_a(v)$ with $G_a(v)\in(K^{\mathrm{sep}})^p$
(since $v\in V(K^{\mathrm{sep}})\subseteq(K^{\mathrm{sep}})^h$
has coordinates in $K^{\mathrm{sep}}$ and $c_{ai}\in K^p$).
Because $K/K^p$ is purely inseparable while
$(K^{\mathrm{sep}})^p/K^p$ is separable, they are linearly
disjoint over $K^p$; hence the $w_a$ remain linearly
independent over $(K^{\mathrm{sep}})^p$, forcing
$G_a(v)=0$ for all $a$, i.e., $v\in\Sigma_G(K^{\mathrm{sep}})$.

Now let $1\le m<r-c-s$ and let
$W\subseteq\{P_y|_V=0\}\subset\mathbb P(V)_K$ be an
irreducible closed subvariety of codimension $m$ in
$\mathbb P(V)_K$ (note $m\le h-s-1=\dim\mathbb P(V)_K$).
Since $\operatorname{codim}_{\mathbb P(V)}(\Sigma_G)\ge r-c-s>m$
and $K$ is infinite, the Grassmannian of $m$-planes in
$\mathbb P(V)_K$ contains a $K$-rational $m$-plane
$L\subset\mathbb P(V)_K$ disjoint from $\Sigma_G$ (over
$\overline K$) and meeting $W$ properly in dimension zero
(taking $L=\mathbb P(V)_K$ when $m=\dim\mathbb P(V)_K$).
In $\mathrm{CH}_0(\mathbb P(V)_K)\cong\mathbb Z$, the
intersection product $[W]\cdot[L]$ has degree $\deg(W)$
and is supported on the finite set $W\cap L$, giving
$\deg(W)=\sum_{x\in W\cap L}m_x[k(x):K]$ for integers $m_x$.
If $p\nmid\deg(W)$, some closed point $x\in W\cap L$ has
$p\nmid[k(x):K]$, so $k(x)/K$ is separable and embeds in
$K^{\mathrm{sep}}$. Then $x$ defines a point of
$(L\cap\{P_y|_V=0\})(K^{\mathrm{sep}})\subseteq(L\cap\Sigma_G)(K^{\mathrm{sep}})$,
contradicting $L\cap\Sigma_G=\emptyset$. Thus $p\mid\deg(W)$.
Writing $d_V=\dim\mathbb P(V)_K$, the Chow localization
exact sequence
$\mathrm{CH}_{d_V-m}(\{P_y|_V=0\})\to\mathrm{CH}_{d_V-m}(\mathbb P(V)_K)\to\mathrm{CH}_{d_V-m}(\Omega_0)\to0$
(\cite[Tag~02RX]{Chow}) together with
$\deg:\mathrm{CH}_{d_V-m}(\mathbb P(V)_K)\xrightarrow{\sim}\mathbb Z$
yields the asserted mod-$p$ isomorphism (trivial for $m=0$).
For $r-c-s\ge2$, if an irreducible homogeneous factor
$Q\in K[\xi_1,\ldots,\xi_e]$ of $P_y|_V$ did not lie in
$K[\xi_1^p,\ldots,\xi_e^p]$, then some partial derivative
$\partial Q/\partial\xi_\alpha$ would be nonzero, so
$K^{\mathrm{sep}}$-points would be Zariski dense in
$\{Q=0\}$ and hence $\{Q=0\}\subseteq\Sigma_G$,
contradicting $\operatorname{codim}_{\mathbb P(V)}(\Sigma_G)\ge2$.

For Part~(b), the coordinates $t_j$ in a $k$-basis $z_j$
of $Z$ are algebraically independent over $k$, and the
forms $P_{z_j}(u)\in k[u]$ generate an ideal of height at
least $r-c\ge2$, hence have greatest common divisor $1$.
Thus $\sum_j t_j P_{z_j}(u)$ is primitive in $k[u][t_j]$
and linear in the $t_j$, hence irreducible in $k[u,t_j]$
by Gauss's lemma and therefore irreducible in $K[u]$.
\end{proof}

\begin{theorem}\label{det:obst}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ ($n>0$ odd).
\begin{enumerate}
\item[(a)] Let $Z$ be an irreducible closed subvariety of
$U$ of codimension $c$ (including $Z=U$), $K=k(Z)$,
$y\in U_K$ generic, and $d$ the least nonzero homology
degree of $(M_K,m_y)$ in a residue class with nonzero
homology. Put $a=\dim_K H^d(M_K,m_y)$. Suppose
$r-c>\lfloor(b_d+1)^2/4\rfloor$, let $V\subseteq K^h$ be
the space of directions killing $H^d(M_K,m_y)$ (of
codimension $s\le\lfloor a^2/4\rfloor$), set
$t_V=\max_{u\in V}\operatorname{rank}_K(X(u)^{p-1}|_{M_K^{d+n}})$
(so $1\le a\le t_V\le b_{d+n}$), and put $l=t_V-a+1$.
Suppose $r-c-s>l$. Choose a general $K$-linear $l$-plane
$L\cong\mathbb P^l_K\subset\mathbb P(V)_K$ avoiding the
locus $\Sigma_G$ of Lemma~\ref{ppow:irred} and meeting the
nonempty rank-$t_V$ open of $X(u)^{p-1}|_{M_K^{d+n}}$ in
$\mathbb P(V)_K$, and let $f:Y\to L$ be the reduced graph
closure of $[u]\mapsto X(u)^{p-1}M_K^{d+n}$ with
tautological rank-$t_V$ subbundle $E_1$. Then
\[
      p\ \Big|\ \deg\Big(c_l\big(E_1^\vee(1)\big)\cap[Y]\Big).
\]
In particular, when $a=t_V$ ($l=1$, which holds automatically
whenever $a=b_{d+n}$), letting $b\in[0,t_V(p-1)]$ be the
degree of the primitive Pl\"ucker vector of the image
bundle $E_1$ on $\mathbb P(V)_K$, we have $p\mid(t_V+b)$;
if moreover $Z$ is linear and $E$ acts trivially on
$H^d(M_K,m_y)$ (for instance whenever $Z$ is linear and
$a=b_{d+n}=1$), then $p(n+1)/2\mid(t_V+b)$ and hence
$b_{d+n}=t_V\ge(n+1)/2$.
\item[(b)] If $n\ge3$ is odd, $r\ge3$, and $b_j\le1$ for
every $j$, then $\operatorname{codim}_U\mathcal Z\ge r$.
Consequently, for \emph{every} odd $n\ge1$ with
$d_2=\cdots=d_n=0$, if $b_j\le1$ for all $j$ and
$r\ge\max(3,h-3)$, then $\dim_k M\ge2^h$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
By Theorem~\ref{der:upper}, $1\le a\le\min\{b_d,b_{d+n}\}$,
and by Schur--Jacobson $s=\operatorname{codim}_{K^h}V\le\lfloor a^2/4\rfloor<r-c$,
so $\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}$ is
nonempty. On $\Omega_0$, Proposition~\ref{glob:shift} gives
an injective bundle map
$\Psi:H\otimes_K\mathcal O_{\Omega_0}(1)\hookrightarrow M_K^{d+n}\otimes_K\mathcal O_{\Omega_0}$
landing pointwise in $X(u)^{p-1}M_K^{d+n}$; evaluating at
any point of $\Omega_0$ forces $a\le t_V\le b_{d+n}$.
Since $\operatorname{codim}_{\mathbb P(V)}(\Sigma_G)\ge r-c-s>l$
and $K$ is infinite, a $K$-linear $l$-plane
$L\cong\mathbb P^l_K\subset\mathbb P(V)_K$ disjoint from
$\Sigma_G$ and meeting the nonempty rank-$t_V$ open of
$X(u)^{p-1}|_{M_K^{d+n}}$ in $\mathbb P(V)_K$ exists. On
$\Omega_Y=f^{-1}(L\setminus\{P_y|_L=0\})\subset Y$, pulling
back $\Psi$ gives an injective bundle map
$H\otimes_K f^*\mathcal O_L(1)|_{\Omega_Y}\hookrightarrow E_1|_{\Omega_Y}$
(it lands in $E_1$ on the dense rank-$t_V$ open of the
reduced scheme $\Omega_Y$, hence everywhere on $\Omega_Y$).
Dualizing and twisting by $f^*\mathcal O_L(1)$ yields a
surjection $E_1^\vee(1)|_{\Omega_Y}\twoheadrightarrow H^\vee\otimes_K\mathcal O_{\Omega_Y}$
whose kernel $Q$ is locally free of rank $t_V-a=l-1<l$.
Thus $c_l(E_1^\vee(1))|_{\Omega_Y}\cap[\Omega_Y]=c_l(Q)\cap[\Omega_Y]=0$
in $\mathrm{CH}_0(\Omega_Y)$ (\cite[Tags~0B7H, 02UI, 02SP]{Chow}).
By the localization exact sequence on $Y$ (\cite[Tag~02RX]{Chow}),
$c_l(E_1^\vee(1))\cap[Y]$ lies in the image of
$\mathrm{CH}_0(f^{-1}(\{P_y|_L=0\}))\to\mathrm{CH}_0(Y)$.
Pushing forward along the proper morphism $f:Y\to L$,
$f_*(c_l(E_1^\vee(1))\cap[Y])$ lies in the image of
$\mathrm{CH}_0(\{P_y|_L=0\})\to\mathrm{CH}_0(L)\xrightarrow{\deg}\mathbb Z$.
Since $L\cap\Sigma_G=\emptyset$, the proof of
Lemma~\ref{ppow:irred}(a) shows that every closed point
$x\in\{P_y|_L=0\}$ has $p\mid[k(x):K]$; hence
$p\mid\deg(c_l(E_1^\vee(1))\cap[Y])$.

When $a=t_V$ ($l=1$), $X(u)^{p-1}|_{M_K^{d+n}}$ has constant
rank $t_V$ on $\Omega_0$, so $\Psi$ is an isomorphism onto
$E_1|_{\Omega_0}$. Over the unique factorization domain
$K[V]$, the rank-one exterior matrix
$\Lambda^{t_V}(X(u)^{p-1}|_{M_K^{d+n}})$ factors as
$g(u)\,v(u)w(u)^{\mathsf T}$ with $v(u),w(u)$ primitive
homogeneous polynomial vectors; dividing any nonzero column
of $\Lambda^{t_V}(X(u)^{p-1}|_{M_K^{d+n}})$ by the greatest
common divisor of its entries recovers the primitive
Pl\"ucker vector $v(u)$ of degree $b\in[0,t_V(p-1)]$
representing $\Lambda^{t_V}E_1$. Because
$\Lambda^{t_V}(X(u)^{p-1}|_{M_K^{d+n}})$ is nowhere zero on
$\Omega_0$, $v(u)$ is nowhere zero on $\Omega_0$, giving
$\det(E_1|_{\Omega_0})\cong\mathcal O_{\Omega_0}(-b)$,
so $\Lambda^{t_V}\Psi$ gives
$\mathcal O_{\Omega_0}(t_V)\xrightarrow{\sim}\mathcal O_{\Omega_0}(-b)$.
Since $\dim\mathbb P(V)_K=h-1-s\ge r-c-s-1\ge1$, we have
$\operatorname{Pic}(\Omega_0)=\mathbb Z/(\gcd_i\deg Q_i)\mathbb Z$,
where $Q_i$ are the irreducible factors of $P_y|_V$ in
$K[V]$. By Lemma~\ref{ppow:irred}(a), every $\deg Q_i$ is
divisible by $p$, so $p\mid(t_V+b)$. When $Z$ is linear and
$E$ acts trivially on $H$, we have $V=K^h$ (hence
$t_V=b_{d+n}$), so Lemma~\ref{ppow:irred}(b) makes $P_y$
irreducible of degree $p(n+1)/2$, giving
$p(n+1)/2\mid(t_V+b)$. Since $1\le t_V\le t_V+b\le t_V p$,
this forces $b_{d+n}=t_V\ge(n+1)/2$.

\paragraph{Part (b).}
For $n=1$ the result is \cite[Theorem~7.9]{Goel26OddP} (since
coefficient identity survival is automatic for $n=1$).
Assume $n\ge3$, $r\ge3$, and $b_j\le1$ for all $j$.
Suppose $\mathcal Z$ has an irreducible component $Z$ of
codimension $c<r$. Then some $L_x$ is not identically zero
on $Z$ (otherwise $Z\subseteq\ker(\pi\circ d_{n+1})$, of
codimension at least $r$). By Theorem~\ref{rel:main}:
if $c\ge2$ then $b_{d+n}\ge a_1=c\ge2$, impossible; if
$c=1$ then $1\ge b_d\ge1+(q_{\mathrm{deg}}-1)$, forcing
$q_{\mathrm{deg}}=1$ so $Z$ is a hyperplane; if $c=0$ then
$Z=U$. Thus $Z$ is linear of codimension $c\le1$, so
$r-c\ge2>1=\lfloor(1+1)^2/4\rfloor$. By
Theorem~\ref{der:upper}, $1\le a\le\min\{b_d,b_{d+n}\}\le1$,
so $a=t=1$, and $E$ acts trivially on the one-dimensional
space $H$. Part (a) gives $1=t\ge(n+1)/2\ge2$, a
contradiction. Hence $\operatorname{codim}_U\mathcal Z\ge r$.
If $r\ge h-3$, Theorem~\ref{choice:main} gives
$\dim_k M\ge2^h$.
\end{proof}

\begin{proposition}\label{two:adj}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ ($n>0$
odd). Let $Z\subseteq U$ be an irreducible closed
subvariety of codimension $c$ (including $Z=U$),
$K=k(Z)$, and $y\in U_K$ its generic letter.
\begin{enumerate}
\item[(a)] If $H^*(M_K,m_y)$ in a residue class modulo $n$
is concentrated in a single degree $d$ and
$r-c>\lfloor(b_d+1)^2/4\rfloor$, then $H^d(M_K,m_y)=0$.
\item[(b)] Suppose $H^*(M_K,m_y)$ in a residue class modulo
$n$ is nonzero and concentrated in two degrees $d$ and
$d+mn$ ($m\ge1$). Put $a_1=\dim_K H^d(M_K,m_y)$ and
$a_2=\dim_K H^{d+mn}(M_K,m_y)$. Assume
$r-c>\lfloor(\max\{b_d,b_{d+n}\}+1)^2/4\rfloor$ when $m=1$,
and $r-c>\lfloor(b_d+1)^2/4\rfloor+\lfloor(b_{d+mn}+1)^2/4\rfloor$
when $m\ge2$. Then $m$ must be odd, $a_1=a_2=:a\ge1$, and
$b_{d+jn}\ge a$ for every $0\le j\le m$.
\item[(c)] In the setting of Part~(b) ($m\ge1$ odd), if
moreover $Z$ is linear and $E$ acts trivially on both
$H^d(M_K,m_y)$ and $H^{d+mn}(M_K,m_y)$ (in which case
$r-c\ge2$ alone suffices in place of the quadratic
threshold of Part~(b); for $m=1$, trivial action on $H^d$
alone suffices together with Part~(b)), then
$(n+1)/2$ divides $a\cdot(m+1)/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textbf{Part (a).}
By Theorem~\ref{der:upper}, $a_1=\dim_K H^d(M_K,m_y)\le b_d$,
so by Schur--Jacobson there exists $u\in K^h$ with
$P_y(u)\ne0$ killing $H^d(M_K,m_y)$. At $u$, the minimal
bounded free $A$-model $P$ of $(M_K,m_y)|_A$ satisfies
$P^{<d}=0$ and $P^{>d}=0$ by Theorem~\ref{der:family}(c)
and Remark~\ref{der:dual}. Hence $H^d(M_K,m_y)\cong P^d=A^{\beta_d}$.
Since $t=X(u)$ kills $H^d(M_K,m_y)$ and $p\ge3$, this
forces $\beta_d=0$ and $H^d(M_K,m_y)=0$.

\paragraph{Part (b).}
By Theorem~\ref{der:upper}, $a_1\le b_d$ and
$a_2\le b_{d+mn}$, and Part~(a) forces $a_1,a_2\ge1$.
For $m=1$, let $V_1\subseteq K^h$ kill $H^d(M_K,m_y)$; by
Schur--Jacobson $\operatorname{codim}V_1\le\lfloor a_1^2/4\rfloor<r-c$,
so there exists $u_1\in V_1$ with $P_y(u_1)\ne0$. At $u_1$,
$P$ is concentrated in degrees $d,d+n$ with $\beta_d=a_1$
and $\ker(d_P^d:A^{a_1}\to A^{\beta_{d+n}})=t^{p-1}A^{a_1}$.
By Smith normal form over $A=K[t]/(t^p)$, every invariant
factor of $d_P^d$ is $t$, so $\beta_{d+n}\ge a_1$ and
$H^{d+n}(M_K,m_y)\cong(A/tA)^{a_1}\oplus A^{\beta_{d+n}-a_1}$,
giving $a_2=a_1+p(\beta_{d+n}-a_1)\ge a_1$. Applying the
same argument to the reversed dual of Remark~\ref{der:dual}
gives $a_1\ge a_2$, hence $a_1=a_2=:a\ge1$, and at every
$u\in V_1$ with $P_y(u)\ne0$ we have $\beta_d=\beta_{d+n}=a$
and $d_P^d:A^a\to A^a$ is $t$ times an invertible matrix.

Now suppose $m\ge2$. Let $V_1,V_2\subseteq K^h$ be the
spaces killing $H^d(M_K,m_y)$ and $H^{d+mn}(M_K,m_y)$.
By Schur--Jacobson,
$\operatorname{codim}(V_1\cap V_2)\le\lfloor a_1^2/4\rfloor+\lfloor a_2^2/4\rfloor<r-c$,
so there exists $u\in V_1\cap V_2$ with $P_y(u)\ne0$.
At any such $u$, $P$ is concentrated in degrees
$d,d+n,\ldots,d+mn$ with minimal differentials
$d_j:P^{d+jn}\to P^{d+(j+1)n}$ ($d_j(P^{d+jn})\subseteq tP^{d+(j+1)n}$).
We verify by induction on $0\le j\le m-1$ that
$\beta_{d+jn}=a_1$, $\beta_{d+(j+1)n}\ge a_1$, and all
invariant factors of $d_j$ equal $t^{e_j}$, where $e_j=1$
for $j$ even and $e_j=p-1$ for $j$ odd, so
$\operatorname{im}(d_j)=t^{e_j}A^{a_1}\oplus0\subseteq A^{a_1}\oplus A^{\beta_{d+(j+1)n}-a_1}$.
For $j=0$, $\ker(d_0)=H^d(P)$ is killed by $t$, giving
$\beta_d=a_1$, $\ker(d_0)=t^{p-1}P^d$, and $e_0=1$.
For $1\le j\le m-1$, vanishing of $H^{d+jn}(P)$ gives
$\ker(d_j)=\operatorname{im}(d_{j-1})=t^{e_{j-1}}A^{a_1}\oplus0$.
Since $d_j(P^{d+jn})\subseteq tP^{d+(j+1)n}$, the socle
$t^{p-1}A^{\beta_{d+jn}-a_1}$ lies in $\ker(d_j)$, forcing
$\beta_{d+jn}=a_1$; then $\ker(d_j)=t^{e_{j-1}}A^{a_1}$
forces every invariant factor of $d_j$ to be
$t^{p-e_{j-1}}=t^{e_j}$, completing the induction.
Finally, $H^{d+mn}(P)=\operatorname{coker}(d_{m-1})\cong(A/t^{e_{m-1}}A)^{a_1}\oplus A^{\beta_{d+mn}-a_1}$.
Since $t=X(u)$ kills $H^{d+mn}(P)$ and $p\ge3$, we must
have $\beta_{d+mn}=a_1$ and $e_{m-1}=1$. Thus $m-1$ is
even (i.e., $m$ is odd), $a_2=a_1=:a$, and
$b_{d+jn}\ge\beta_{d+jn}=a$ for every $0\le j\le m$.

\paragraph{Part (c).}
Write $m=2k+1$ ($k\ge0$). By hypothesis, every $u\in K^h$
with $P_y(u)\ne0$ lies in $V_1\cap V_2$ (or $V_1=K^h$ when
$m=1$), so at every point $x\in\Omega_0=\mathbb P^{h-1}\setminus\{P_y=0\}$
the minimal free $A$-model $P_x$ is concentrated in degrees
$d,d+n,\ldots,d+mn$ with constant ranks $\beta_{d+jn}(x)=a$
and invariant factors $t^{e_j}$ ($e_j=1$ for $j$ even,
$e_j=p-1$ for $j$ odd). Construct a bounded locally free
$\mathcal A$-resolution $\mathcal P\to\mathcal D$ on
$\Omega_0$ as in Proposition~\ref{glob:shift}. Split off
$\mathcal P^{<d}$ from the left as there, and split off
$\mathcal P^{>d+mn}$ from the right: at the highest nonzero
degree $j_{\max}>d+mn$, vanishing of
$H^{j_{\max}}(\mathcal P\otimes k(x))$ makes
$d_{\mathcal P}^{j_{\max}-n}:\mathcal P^{j_{\max}-n}\to\mathcal P^{j_{\max}}$
surjective onto the projective $\mathcal A$-module
$\mathcal P^{j_{\max}}$, hence $\mathcal A$-split.
Next split off the unit-entry summands of
$d_{\mathcal P}^d,d_{\mathcal P}^{d+n},\ldots,d_{\mathcal P}^{d+(m-1)n}$
inductively from left to right: once
$d_{\mathcal P}^{d+(j-1)n}\equiv0\pmod t$, the kernel of
$\bar d^{d+jn}:\mathcal P^{d+jn}/t\mathcal P^{d+jn}\to\mathcal P^{d+(j+1)n}/t\mathcal P^{d+(j+1)n}$
has constant dimension $\beta_{d+jn}(x)=a$ at every
$x\in\Omega_0$; lifting a complement $\mathcal Q_j$ gives
an $\mathcal A$-split injection
$d_{\mathcal P}^{d+jn}|_{\mathcal Q_j}:\mathcal Q_j\hookrightarrow\mathcal P^{d+(j+1)n}$
with $\mathcal A$-retraction $\rho$, and taking the
complementary summand $\ker(\rho\circ d_{\mathcal P}^{d+jn})\subseteq\mathcal P^{d+jn}$
(which contains $\operatorname{im}(d_{\mathcal P}^{d+(j-1)n})$
since $d_{\mathcal P}^{d+jn}\circ d_{\mathcal P}^{d+(j-1)n}=0$)
splits off $\mathcal Q_j\xrightarrow{\sim}d_{\mathcal P}^{d+jn}(\mathcal Q_j)$
as a contractible direct summand of the complex $\mathcal P$.
This leaves a complex
$0\to\mathcal P^d\xrightarrow{d_0}\mathcal P^{d+n}\xrightarrow{d_1}\cdots\xrightarrow{d_{m-1}}\mathcal P^{d+mn}\to0$
of rank-$a$ locally free $\mathcal A$-modules with
$d_j(\mathcal P^{d+jn})\subseteq t\mathcal P^{d+(j+1)n}$.

Put $\mathcal B_j=\mathcal P^{d+jn}/t\mathcal P^{d+jn}$.
Using $\mathcal A=\bigoplus_{i=0}^{p-1}\mathcal O_{\Omega_0}(-i)t^i$,
we have $t^i\mathcal P^{d+jn}/t^{i+1}\mathcal P^{d+jn}\cong\mathcal B_j(-i)$
for $0\le i\le p-1$. Since
$t^{p-1}\mathcal P^d\xrightarrow{\sim}H^d\otimes_K\mathcal O_{\Omega_0}$,
we obtain $\mathcal B_0\cong H^d\otimes_K\mathcal O_{\Omega_0}(p-1)$.
For each even $j\in[0,m-1]$, $d_j$ has invariant factors
$t$ on every fibre, hence induces a bundle isomorphism
$\mathcal B_j\xrightarrow{\sim}t\mathcal P^{d+(j+1)n}/t^2\mathcal P^{d+(j+1)n}\cong\mathcal B_{j+1}(-1)$,
so $\mathcal B_{j+1}\cong\mathcal B_j(1)$.
For each odd $j\in[1,m-2]$, $d_j$ has invariant factors
$t^{p-1}$ on every fibre; since $\Omega_0$ is reduced and
$\mathcal P^{d+(j+1)n}/t^{p-1}\mathcal P^{d+(j+1)n}$ is
locally free over $\mathcal O_{\Omega_0}$, we have
$d_j(\mathcal P^{d+jn})\subseteq t^{p-1}\mathcal P^{d+(j+1)n}$
globally, and $d_j$ induces a bundle isomorphism
$\mathcal B_j\xrightarrow{\sim}t^{p-1}\mathcal P^{d+(j+1)n}\cong\mathcal B_{j+1}(-(p-1))$,
so $\mathcal B_{j+1}\cong\mathcal B_j(p-1)$.
By induction,
$\mathcal B_m\cong H^d\otimes_K\mathcal O_{\Omega_0}((k+1)p)$.
Because $m-1=2k$ is even, $d_{m-1}$ induces an isomorphism
$\mathcal B_{m-1}\xrightarrow{\sim}t\mathcal P^{d+mn}/t^2\mathcal P^{d+mn}$
on every fibre; by Nakayama's lemma
$\operatorname{im}(d_{m-1})=t\mathcal P^{d+mn}$, so
$\mathcal B_m=H^{d+mn}(\mathcal P)\xrightarrow{\sim}H^{d+mn}\otimes_K\mathcal O_{\Omega_0}$.
Thus $H^d\otimes_K\mathcal O_{\Omega_0}((k+1)p)\cong H^{d+mn}\otimes_K\mathcal O_{\Omega_0}$,
and taking $\Lambda^a$ gives
$\mathcal O_{\Omega_0}(a(k+1)p)\cong\mathcal O_{\Omega_0}$.
By Lemma~\ref{ppow:irred}(b), $P_y$ is irreducible over $K$
of degree $p(n+1)/2$, so
$\operatorname{Pic}(\Omega_0)=\mathbb Z/\big(p(n+1)/2\big)\mathbb Z$,
forcing $(n+1)/2\mid a(k+1)=a(m+1)/2$.
\end{proof}

\section{Uniform-in-\texorpdfstring{$p$}{p} endpoint bounds and width-\texorpdfstring{$3n$}{3n} complexes}\label{first:sec}

We first record the bundle obstruction on the open set
$\Omega=\{P\ne0\}$ directly (following the proof of
\cite[Lemma~10.2]{Goel26OddP} without requiring the bundle map to
extend across $P=0$).

\begin{lemma}\label{first:bundle}
Fix integers $1\le q\le t$ and set $l=t-q+1$. Let $Y$ be
an integral projective variety of dimension $l$ over an
algebraically closed field $k$, with a morphism
$f:Y\to\mathbb P^l$ that is an isomorphism over a nonempty
open subset. Write $\mathcal O(i,j)$ on $Y\times\mathbb P(W)$
using $f^*\mathcal O(1)$ and the hyperplane bundle of
$\mathbb P(W)$ ($W\ne0$). Let $E_0,E_1$ be vector bundles
on $Y$ of ranks $q,t$ such that $E_0(e)$ is globally
generated ($0\le e\le D$) and $E_1$ is a subbundle of a
trivial bundle. Let $P$ be a section of $\mathcal O(D,1)$
($D\ge1$) inducing a nonzero linear form on each fibre
over $Y$, and put $\Omega=\{P\ne0\}$. Then there is no
injective morphism of vector bundles
\[
  E_0|_\Omega\hookrightarrow E_1|_\Omega\otimes\mathcal O_\Omega(-1,1).
\]
\end{lemma}

\begin{proof}
Let $g:\Omega\to Y$ be the projection. By the localization
and projective bundle calculation in \cite[Lemma~9.2]{Goel26OddP}
(using \cite[Tags~02RX, 02SP, 02SQ, 02TX, 0B7H, 02UI, 02TY]{Chow}),
pullback along $\Omega\times\mathbb P^N\to Y\times\mathbb P^N$
is injective on Chow groups for every $N\ge0$.

On $\Omega$, $P$ trivializes $\mathcal O(D,1)$, so
$\mathcal O_\Omega(-1,1)\cong\mathcal O_\Omega(-D-1,0)$.
An injection $E_0|_\Omega\hookrightarrow E_1|_\Omega\otimes\mathcal O_\Omega(-D-1,0)$
dualizes and twists by $-e$ to a surjection
$g^*F\twoheadrightarrow g^*H_0$, where
$F=E_1^\vee(D+1-e)$ and $H_0=E_0^\vee(-e)$, with locally
free kernel $K$ of rank $t-q$. Global generation of
$E_0(e)$ yields an exact sequence
$0\to H_0\to\mathcal O_Y^{q+m}\to Q\to0$ with $Q$ locally
free of rank $m$. On $Y\times\mathbb P^{q+m-1}$ with
hyperplane bundle $T$, pulling back to
$\Omega\times\mathbb P^{q+m-1}$ gives total Chern class
$c((F\oplus Q)\otimes T)=c(K\otimes T)c(T^{\oplus(q+m)})$,
whose degree-$(t+m)$ component vanishes because
$c_1(T)^{q+m}=0$ and $q>0$. By injectivity on Chow groups,
$c_{t+m}((F\oplus Q)\otimes T)\cap[Y\times\mathbb P^{q+m-1}]=0$.

On the other hand, $(F\oplus Q)\otimes T$ admits a global
section with finite nonempty zero scheme contained in the
smooth locus. Pick $y_0\in Y$ over a point where $f$ is an
isomorphism and $z_0\in\mathbb P^{q+m-1}$. Since $E_1^\vee$
is globally generated and $D+1-e>0$, multiplying generators
of $E_1^\vee$ by pullbacks from $\mathbb P^l\times\mathbb P^{q+m-1}$
of sections of $\mathcal O(D+1-e,1)$ vanishing at
$(f(y_0),z_0)$ gives a linear system in $F\otimes T$
vanishing at $(y_0,z_0)$ and generating $F\otimes T$
everywhere else (using that $f^{-1}(f(y_0))=\{y_0\}$).
Multiplying global generators of $Q$ by linear forms on
$\mathbb P^{q+m-1}$ vanishing at $z_0$ gives a linear
system in $Q\otimes T$ vanishing on $Y\times\{z_0\}$ and
generating $Q\otimes T$ off that slice. Off $Y\times\{z_0\}$,
vanishing imposes $t+m$ independent conditions, while on
$(Y\setminus\{y_0\})\times\{z_0\}$ it imposes $t\ge l$
conditions. Since $\dim(Y\times\mathbb P^{q+m-1})=l+q+m-1=t+m$,
in either stratum the incidence dimension is at most the
parameter dimension and strictly smaller over the singular
locus. Thus a general section has finite nonempty zero
scheme contained in the smooth locus (including $(y_0,z_0)$),
so its local equations form regular sequences and
$c_{t+m}((F\oplus Q)\otimes T)\cap[Y\times\mathbb P^{q+m-1}]$
has positive degree by \cite[Tag~0FA9]{Chow}, a
contradiction.
\end{proof}

\begin{theorem}\label{first:unif}
Under ordinary Borel vanishing $d_2=\cdots=d_n=0$ ($n>0$
odd), suppose $d$ is a degree such that $U\cdot M^{d-n}=0$
(in particular this holds whenever $M^{d-n}=0$). Let
$q=b_d>0$ and $t=b_{d+n}$. For general $u\in k^h$ put
$L=X(u)^{p-1}M^d$, $j=\dim_k IL$, and $k_0=\dim_k L^E$.
Then
\[
   r\ \le\ \min\Big\{(q-j)(t+j)+k_0,\ qt+\lfloor(q+1)^2/4\rfloor\Big\}
           +\max(0,t-q+1).
\]
In particular, if $1\le q\le b$ and $0\le t\le b$ for an
integer $b\ge1$, then $r\le b^2+b+1$. In reverse order
whenever $U\cdot M^d=0$ (in particular whenever
$M^{d+n}=0$), with $q=b_d>0$ and $t=b_{d-n}$, the dualized
bound holds with $L$ replaced by
$L^*=X(u)^{p-1}(M^d)^*$ (where
$j^*=\dim_k IL^*=q-k_0$ and $k_0^*=\dim_k(L^*)^E=q-j$):
\[
   r\ \le\ \min\Big\{k_0(t+q-k_0)+(q-j),\ qt+\lfloor(q+1)^2/4\rfloor\Big\}
           +\max(0,t-q+1);
\]
in particular, the symmetric bound
$qt+\lfloor(q+1)^2/4\rfloor+\max(0,t-q+1)$ and the uniform
bound $r\le b^2+b+1$ ($1\le q\le b$, $0\le t\le b$) hold
verbatim in reverse order.
\end{theorem}

\begin{proof}
Because $U\cdot M^{d-n}=0$, the multiplication complex
$D=(M,m_z)$ splits as $D_{<d}\oplus D_{\ge d}$ for every
$z\in U$, so Theorem~\ref{der:family} applies directly to
the summand $D_{\ge d}$ with $D_{\ge d}^{<d}=0$.

We prove the two bounds in the minimum separately. First
suppose $r>(q-j)(t+j)+k_0+\max(0,t-q+1)$. Both $j$ and
$k_0$ are constant on a nonempty Zariski-open subset of
$u\in k^h$. Fix $q-j$ vectors $w_1,\ldots,w_{q-j}\in M^d$
whose images under $X(u)^{p-1}$ generate
$X(u)^{p-1}M^d/I\cdot X(u)^{p-1}M^d$ generically (hence
generate $X(u)^{p-1}M^d$ over $kE$ by Nakayama's lemma).
If $t=0$, then $m_y X(u)^{p-1}M^d=0$ identically (since
$X(u)^{p-1}M^{d+n}=0$), so $W=U$ ($c=0$), and since $r>0$
we pick any $u_0\in k^h$ with maximal norm ranks (and
generic $j,k_0$) such that $P_{(-)}(u_0)\ne0$. If $t\ge1$,
the linear constraints $m_y(X(u)^{p-1}w_\alpha)=0$ on
$y\in U$ have coefficients of degree $p-1<D_n$ in $u$ and
rank at most $(q-j)t$ over $k(u)$ (landing in
$(X(u)^{p-1}M^{d+n})^{q-j}$). Since $r>(q-j)t$,
\cite[Lemma~10.1]{Goel26OddP} provides a direction $u_0\in k^h$ of
maximal norm ranks (and generic $j,k_0$) such that
$P_{(-)}(u_0)$ does not vanish identically on
\[
  W=\{z\in U:m_z L=0\},\qquad L=X(u_0)^{p-1}M^d,\qquad
  c=\operatorname{codim}_U W\le(q-j)t.
\]
The $k$-linear space $V\subseteq k^h$ killing $L$ has
codimension $s\le(q-j)j$, since $X(u)$ is determined on
the $q-j$ generators and maps into $IL$.

\paragraph{Refined homology bound.}
Let $Z\subseteq U$ be irreducible of codimension $c'$ with
$r>c'+s+k_0$, $K'=k(Z)$, and $y'\in U_{K'}$ generic.
Suppose $H=H^d(D_{\ge d}\otimes K')$ contains a
$q$-dimensional $E$-submodule $L'$ on which the directions
$X(u)$ span a space of dimension $s$ and $\dim(L')^E=k_0$.
Then $H=L'$. Otherwise extend $L'$ inside $H$ by one
dimension to an $E$-submodule $L''$; directions killing
$L'$ map the added vector into $(L')^E$ by commutation, so
directions killing $L''$ have codimension at most
$s+k_0<r-c'$. By \cite[Theorem~7.12, proof]{Goel26OddP} there is a
direction $u$ with $P_{y'}(u)\ne0$ killing $L''$, giving
$\dim\ker(X(u)|_H)\ge q+1$, contradicting
$\dim\ker(X(u)|_H)\le\beta_d\le b_d=q$
(Theorem~\ref{der:family}(c)).

Apply this first to $Z=W$ ($K=k(W)$, generic letter $y$).
Because $D_{\ge d}^{<d}=0$ and $m_y L_K=0$, we have
$L_K\subseteq\ker(m_y|_{M_K^d})=H^d(D_{\ge d}\otimes K)$.
Since $r>c+s+k_0$, the refined bound gives
$H^d(D_{\ge d}\otimes K)=L_K$. At $u_0\in V$ we have
$P_y(u_0)\ne0$ and $X(u_0)L_K=0$; by Theorem~\ref{der:family}(c),
$\beta_d(u_0)=q$ and $\ker(d_{P_{u_0}}^d)=t^{p-1}P_{u_0}^d$.
Hence $d_{P_{u_0}}^d$ has kernel of dimension $q$, so its
image has dimension $(p-1)q$; because
$d_{P_{u_0}}^d(P_{u_0}^d)\subseteq tP_{u_0}^{d+n}$ has
dimension at most $(p-1)\beta_{d+n}(u_0)$, this gives
$\beta_{d+n}(u_0)\ge q$, forcing $t=b_{d+n}\ge q$ (in
particular $t=0$ is already excluded).

\paragraph{Applying Proposition~\ref{glob:shift} and
Lemma~\ref{first:bundle}.}
Set $l=t-q+1\ge1$. Then $r>c+s+k_0+l$, so $r-c-s>l$.
Choose a general projective $l$-plane $\mathbb P^l\subset\mathbb P(V)$
avoiding the common zero locus of $\{P_z|_V:z\in W\}$ and
meeting the rank-$t$ open of $X(u)^{p-1}|_{M^{d+n}}$.
At every $[u]\in\mathbb P^l$, we have $P_y(u)\ne0$ and
$X(u)$ kills $H^d(D_{\ge d}\otimes K)=L_K$. By
Theorem~\ref{der:family}(c), $\beta_d(u)=q$ and
$H^d(i):t^{p-1}P_u^d\xrightarrow{\sim}L_K$. Since
$D_{\ge d}^{<d}=0$, $H^d(D_{\ge d}\otimes K)=\ker(m_y|_{M_K^d})\subseteq M_K^d$,
so $L_K=i^d(t^{p-1}P_u^d)\subseteq X(u)^{p-1}M_K^d$.
Because $\dim_K X(u)^{p-1}M_K^d\le b_d=q=\dim_K L_K$, we
have $X(u)^{p-1}M^d=L$ identically for every
$[u]\in\mathbb P^l$ (in particular $m_z(X(u)^{p-1}M^d)=0$
for all $z\in W$, and $s,k_0$ are unchanged).

Consider $\Omega_0=(\mathbb P^l\times\mathbb P(W))\setminus\{P_z(u)=0\}$.
At every point $x=(u,z)\in\Omega_0$, write
$D_{\ge d,x}|_{k(x)[X(u)]}\cong P_x\oplus C_{\mathrm{acyc},x}$.
Because $D_{\ge d}^{<d}=0$, the map $m_z:C_{\mathrm{acyc},x}^d\to C_{\mathrm{acyc},x}^{d+n}$
is injective; since $m_z$ kills $X(u)^{p-1}M^d=L$, we get
$X(u)^{p-1}C_{\mathrm{acyc},x}^d=0$, so
$X(u)^{p-1}D_{\ge d,x}^d=t^{p-1}P_x^d=L\otimes_k k(x)$ has
constant dimension $q$ at every point of $\Omega_0$. Thus
Proposition~\ref{glob:shift} applies with the constant
rank-$q$ trivial subbundle $E_0=L\otimes_k\mathcal O_{\mathbb P^l}$
(globally generated with $e=0\le D_n$), giving
\[
  \Psi:E_0|_{\Omega_0}\longrightarrow M^{d+n}\otimes\mathcal O_{\Omega_0}(-1,1).
\]
Let $Y\to\mathbb P^l$ be the reduced closure of the graph
of $[u]\mapsto X(u)^{p-1}M^{d+n}$ to the Grassmannian of
$t$-planes in $M^{d+n}$, with tautological subbundle $E_1$,
and put $\Omega=(Y\times\mathbb P(W))\setminus\{P_z(u)=0\}$.
Pulling back $\Psi$ to $\Omega$ lands in
$E_1|_\Omega\otimes\mathcal O_\Omega(-1,1)$, since this
holds over the dense rank-$t$ open of $Y$.

Fix $[u]\in\mathbb P^l$ and choose a point of $Y$ over
$[u]$; its fibre of $E_1$ is a $t$-space containing the
image of $\Psi_u(z)$ for all $z\in\Omega_{0,u}=\{z\in\mathbb P(W):P_z(u)\ne0\}$.
By the determinantal codimension bound (intersecting the
graph of the $t\times q$ regular matrix $\Psi_u$ with the
rank-$<q$ locus of codimension $l$ in $\mathbb A^{tq}$),
every irreducible component of $\{\operatorname{rank}\Psi_u(z)<q\}$
in $\Omega_{0,u}$ has codimension at most $l$ in $\mathbb P(W)$,
so its closure $Z'$ in $U$ has codimension $c'\le c+l$.
At its generic letter $z'$, we have
$X(u)^{p-1}M^d\subseteq H^d(D_{\ge d}\otimes k(Z'))$, and
since $r>c+l+s+k_0\ge c'+s+k_0$, the refined homology
bound forces $\dim H^d(D_{\ge d}\otimes k(Z'))=q$. By
Proposition~\ref{glob:shift}, $\Psi_u(z')$ has full rank
$q$, a contradiction. Therefore $\Psi|_\Omega$ is an
injective bundle map $E_0|_\Omega\hookrightarrow E_1|_\Omega\otimes\mathcal O_\Omega(-1,1)$,
contradicting Lemma~\ref{first:bundle} with $e=0\le D_n$.

To prove the second bound
$r\le qt+\lfloor(q+1)^2/4\rfloor+\max(0,t-q+1)$, suppose
instead that $r>qt+\lfloor(q+1)^2/4\rfloor+\max(0,t-q+1)$.
The same construction applies verbatim using $c\le qt$
(from $m_y X(u)^{p-1}|_{M^d}=0$ of rank at most $qt$ over
$k(u)$), $s=\operatorname{codim}V\le\lfloor q^2/4\rfloor$
(by Schur--Jacobson on $L$), and Theorem~\ref{der:upper}
in place of the refined homology bound: we have
$r-c>\lfloor(q+1)^2/4\rfloor$ (giving $H^d(D_{\ge d}\otimes K)=L_K$
and $t\ge q$), $r-c-s>l$ (since $\lfloor q^2/4\rfloor\le\lfloor(q+1)^2/4\rfloor$),
and $r-c'\ge r-c-l>\lfloor(q+1)^2/4\rfloor$ for every
component $Z'$ of codimension $c'\le c+l$, yielding the
same contradiction to Lemma~\ref{first:bundle}.
For $1\le q\le b$ and $0\le t\le b$, nilpotence of $I$
gives $0\le j\le q-1<b$, whence
$(q-j)(t+j)\le(b-j)(b+j)\le b^2$ and
$k_0+\max(0,t-q+1)\le q+\max(0,t-q+1)=\max(q,t+1)\le b+1$,
yielding $r\le b^2+b+1$.

Finally, if $U\cdot M^d=0$, then $D=(M,m_z)$ splits as
$D_{\le d}\oplus D_{>d}$ for all $z\in U$. Applying the
forward proof to the reversed un-inverted dual complex
$(D_{\le d})^*$ of Remark~\ref{der:dual} (on which
$L^*=X(u)^{p-1}(M^d)^*$ satisfies
$j^*=\dim_k IL^*=q-\dim_k L^E=q-k_0$ and
$k_0^*=\dim_k(L^*)^E=q-\dim_k IL=q-j$, so
$(q-j^*)(t+j^*)+k_0^*=k_0(t+q-k_0)+(q-j)\le b^2+b+1-\max(0,t-q+1)$)
yields the reverse-order bounds.
\end{proof}

\begin{corollary}\label{width:3n}
Under ordinary Borel vanishing $d_2=\cdots=d_n=0$ ($n>0$
odd), partition each residue class of $M$ modulo $n$ into
maximal contiguous segments separated by degrees $j$ where
$U\cdot M^j=0$. Suppose every such segment has length at
most three (in particular, this holds whenever every
residue class modulo $n$ has at most three occupied
degrees, hence whenever $\dim X<3n$ or $M$ is supported in
an interval of length strictly less than $3n$). Put
$b=\max_j b_j$. Then
\[
   r\ \le\ \begin{cases}
      2 & \text{if } b=0,\\
      b^2+b+1 & \text{if } b\ge1.
   \end{cases}
\]
Equivalently, whenever $r\ge3$ and every $U$-connected
segment has length at most three (e.g.\ $\dim X<3n$), the
$E$-action on $M$ must satisfy
$b\ge\lceil\sqrt{r-3/4}-1/2\rceil\ge1$.
\end{corollary}

\begin{proof}
Suppose the bound fails, so either $b=0$ and $r\ge3$, or
$b\ge1$ and $r>b^2+b+1\ge3$. We first show
$\operatorname{codim}_U\mathcal Z\ge r$. If $b=0$, then
$X(u)^{p-1}M^j=0$ for every $u\in k^h$ and every $j$, so
Theorem~\ref{der:family}(c) implies
$\mathcal Z\subseteq\{y\in U:P_y\equiv0\}$, of codimension
at least $r$. If $b\ge1$, each maximal segment $D_\alpha$
spanning degrees $d,d+n,\ldots,d+(m-1)n$ ($1\le m\le3$) is
a direct summand of $(M,m_z)$ with $U\cdot M^{d-n}=0$ and
$U\cdot M^{d+(m-1)n}=0$; Theorem~\ref{first:unif} (forward
at $d$ and reversed at $d+(m-1)n$) forces
$b_d=b_{d+(m-1)n}=0$. If $\mathcal Z$ had an irreducible
component $Z$ of codimension $c<r$, some $L_x$ would be
nonzero on $Z$ and some $D_\alpha\otimes k(Z)$ would have
nonzero homology; by Theorem~\ref{der:family}(c),
$H^d(D_\alpha\otimes k(Z))=H^{d+(m-1)n}(D_\alpha\otimes k(Z))=0$,
ruling out $m\le2$ and concentrating homology of $D_\alpha$
in the single middle degree $d+n$ for $m=3$. Applying
Theorem~\ref{rel:main} to the direct summand $D_\alpha$
(since $Z$ is also an irreducible component of
$\mathcal Z(D_\alpha)$), $b_d=b_{d+2n}=0$ forces $c=0$
($Z=U$), and since $r>b^2+b+1\ge\lfloor(b+1)^2/4\rfloor$,
Proposition~\ref{two:adj}(a) applied to $D_\alpha$ (or
Theorem~\ref{der:upper} applied to $D_\alpha$ at $d+n$
with $l=b_d+b_{d+2n}=0$) forces
$H^{d+n}(D_\alpha\otimes k(U),m_y)=0$, a contradiction.

Thus $\operatorname{codim}_U\mathcal Z\ge r\ge3$. Choosing
a $3$-dimensional subspace of $U$ meeting $\mathcal Z$ only
at zero, exterior rank-one detection (\cite[Theorem~7.1,
proof]{Goel26OddP}) shows that $M$ is free over
$\Lambda(y_1,y_2,y_3)$ for three classes $y_1,y_2,y_3\in U$.
Then $1,y_1,y_1y_2,y_1y_2y_3$ are nonzero in degrees
$0,n,2n,3n$, so $U\cdot M^0$, $U\cdot M^n$, and
$U\cdot M^{2n}$ are all nonzero, producing a $U$-connected
segment of length at least four---a contradiction.
\end{proof}

\section{Sharpness examples}\label{sharp:sec}

We record three concrete examples showing that three
natural strengthenings of Theorems~\ref{der:family}
and~\ref{first:unif} fail in general.

\paragraph{1. Acyclic complexes can carry norm-image homology
even when group cohomology is exact.}
Let $h\ge2$, $E=(\mathbb Z/p)^h$ with basis $g_1,\ldots,g_h$,
and $X_i=g_i-1$. Let $T_1\in H^2(E;k)$ be the Bockstein of
the first dual basis element, represented by a surjection
$\widehat T_1:\Omega^2_E(k)\twoheadrightarrow k$ with
kernel the Carlson module $L_{T_1}$. Dualizing yields a
short exact sequence of finite $kE$-modules
\[
  C_{\mathrm{ex}}:\qquad
  0\longrightarrow k\xrightarrow{\widehat T_1^*}
   \Omega^{-2}_E(k)\longrightarrow L_{T_1}^*\longrightarrow0.
\]
Then $C_{\mathrm{ex}}$ is a bounded acyclic complex of
finite $kE$-modules. On group cohomology,
$H^s(E;k)\to H^s(E;\Omega^{-2}_E(k))\cong H^{s+2}(E;k)$
is multiplication by the non-zerodivisor $T_1$, hence is
injective for all $s\ge0$. Thus the connecting homomorphism
$H^s(E;L_{T_1}^*)\to H^{s+1}(E;k)$ vanishes, so
$H^*(E;C_{\mathrm{ex}})$ is exact in every degree $s\ge0$.
Yet restricting $C_{\mathrm{ex}}$ to $A=k[X_2]\cong k[t]/(t^p)$
(where $T_1|_A=0$ while $T_2|_A\ne0$), we have
$\Omega^{-2}_E(k)|_A\cong\Omega^{-2}_A(k)\oplus F\cong k\oplus F$
($F$ free over $A$). Since $T_1|_A=0$ in $H^2(A;k)$, the
monomorphism $\widehat T_1^*|_A$ vanishes in the stable
category $\underline{\mathrm{mod}}(A)$ and therefore
factors through the free summand $F$, mapping $k$ into the
socle $t^{p-1}F$. Splitting off a single free summand $A$
containing that socle vector shows that $C_{\mathrm{ex}}|_A$
contains the direct summand
$0\to k\xrightarrow{t^{p-1}}A\to A/(t^{p-1})\to0$.
Applying $X_2^{p-1}$ to this summand produces
$0\to0\to k\to0\to0$, which has nonzero homology in degree
one even though $C_{\mathrm{ex}}|_A$ is acyclic (minimal
free model $P=0$). Hence the inequality
$\beta_j\le\dim H^j(x^{p-1}D)$ in Theorem~\ref{der:family}(c)
cannot be upgraded to equality purely from exactness of
$H^*(E;D)[1/F_y]$ when $h\ge2$.

\paragraph{2. Ordinary Borel vanishing on positive rows is
necessary even for trivial action in rank one.}
Let $h=1$, $E=\mathbb Z/p$, and let $L^3=S^3/E$ be a
$3$-dimensional lens space with $1$-skeleton $L^1=S^1/E$.
Form $B=L^3\cup_{L^1}(L^1\times S^1_b)$, and let $X$ be its
$E$-cover:
\[
  X=S^3\cup_{S^1}(S^1\times S^1_b),
\]
a connected finite free $E$-CW complex. By Mayer--Vietoris
(since $H^1(S^1\times S^1_b)\to H^1(S^1)$ is surjective),
$H^*(X;k)$ has dimension $4$ with basis
$1\in H^0$, $w_1\in H^1$, $z_2\in H^2$, $y_3\in H^3$,
and \emph{trivial} $E$-action in every degree. The
retraction $X\to S^3$ collapsing $S^1_b$ is $E$-equivariant,
so $y_3$ is transgressive with $d_4(y_3)=T^2\in H^4(BE;k)$
(up to a nonzero scalar, with nonzero polynomial projection).
Moreover $d_2(M^1)=0$, while pulling back along the
$E$-equivariant inclusion $S^1\times S^1_b\hookrightarrow X$
(which induces an isomorphism on $H^2$ and injects $H^1(X)$
onto $H^1(S^1_b)$, with $d_2(u_1\cup w_1)=T\cdot w_1$ on
$S^1\times S^1_b$) shows $d_2(z_2)=T\cdot w_1\ne0$ (up to a
nonzero scalar) in the Borel spectral sequence of $X$. Because $H^4(X)=H^5(X)=0$, multiplication
$m_{y_3}$ annihilates $w_1$ and $z_2$, so $(M,m_{y_3})$ is
not exact and not perfect over $kE$ despite trivial action
and $\pi(d_4 y_3)=T^2\ne0$.

\paragraph{3. Purely derived nilpotence cannot force
$I^{p-1}M=0$ at interior degrees.}
Let $h\ge1$, $E=(\mathbb Z/p)^h$, $n\ge1$ odd, and
$r\ge1$ be arbitrary. Inflate $A=k[t]/(t^p)$ along a
surjection $E\twoheadrightarrow\mathbb Z/p$, giving a
short exact sequence of finite $kE$-modules
$0\to k\xrightarrow{\operatorname{soc}}A\xrightarrow{\pi}A/k\to0$
whose generic full-block counts are $b(k)=0$, $b(A)=1$,
and $b(A/k)=0$. Let $S=k[z_1,\ldots,z_r]$ with maximal
ideal $\mathfrak m=(z_1,\ldots,z_r)$, and let
$K^\bullet(z_1,\ldots,z_r)$ be the cohomological Koszul
complex $0\to\Lambda^0(S^r)\xrightarrow{\delta^0}\cdots\xrightarrow{\delta^{r-1}}\Lambda^r(S^r)\to0$
with $\delta^q(\omega)=(\sum_{i=1}^r z_i e_i)\wedge\omega$.
Form the bounded complex $D_{\mathrm{Kos}}$ of finite free
$S$-modules with $kE$-linear differentials homogeneous of
degree one in $z_1,\ldots,z_r$ by placing
$k\otimes_k K^{\le r-1}$ in degrees $0,\ldots,r-1$,
$A\otimes_k S$ in degree $r$, and
$(A/k)\otimes_k K^{\ge1}$ in degrees $r+1,\ldots,2r$,
spliced via $\operatorname{soc}\otimes\delta^{r-1}$
(degree $r-1\to r$) and $\pi\otimes\delta^0$ (degree
$r\to r+1$). Since $\pi\circ\operatorname{soc}=0$, this
is a complex. Exactness of $K^\bullet$ away from degree
$r$, injectivity of $\operatorname{soc}$ and $\delta^0$,
and surjectivity of $\pi$ yield $H^q(D_{\mathrm{Kos}})=0$
for $q\notin\{r,2r\}$,
$H^r(D_{\mathrm{Kos}})\cong k\otimes_k(S/\mathfrak m)$,
and $H^{2r}(D_{\mathrm{Kos}})\cong(A/k)\otimes_k(S/\mathfrak m)$.
In particular, $D_{\mathrm{Kos}}$ is exact on
$U\setminus\{0\}$ ($\operatorname{codim}_U\mathcal Z=r$),
and because both homology modules are annihilated by
$\mathfrak m$, every homogeneous linear class
$F_z\in R^{n+1}\otimes_k S_1$ annihilates both the canonical
truncation subcomplex $\tau_{\le r}D_{\mathrm{Kos}}$ and
the quotient $\tau_{>r}D_{\mathrm{Kos}}$, whence
$F_{z,D_{\mathrm{Kos}}}^2=0$ in $D^b(SE)$. Yet
$b_r=1$ while $b_q=0$ for every $q\ne r$, and $r\ge1$ is
unbounded. Thus purely derived nilpotence
$F_{z,D_S}^a=0$ cannot force $I^{p-1}M=0$ (neither
$b_{d-n}=0,b_d=1\Rightarrow b_{d+n}\ge2$ nor
$r\le b^2+b+1$) without either coefficient identity
survival or the endpoint hypothesis $U\cdot M^{d-n}=0$
(or $U\cdot M^d=0$) of Theorem~\ref{first:unif}.

\section{Universal irreducibility, Schmidt rank, and factoriality}\label{fact:sec}

Keep the standing notation of the Introduction with
$d_2=\cdots=d_n=0$ ($n\ge1$ odd), $d_0=(n+1)/2$, and
$D_n=p d_0$. Fix a $k$-basis $y_1,\ldots,y_N$ of $U$ and
write $P_{y_i}(u)=F_i(u)^p$, where
$F_i\in k[u_1,\ldots,u_h]_{d_0}$ is obtained from
$\pi(d_{n+1}y_i)\in k[u_1,\ldots,u_h]_{d_0}$ by applying
the inverse Frobenius to its coefficients (which lie in
$k=\overline{\mathbb F}_p$); then $(F_1,\ldots,F_N)$ has
the same radical and height $r$ as $(P_{y_1},\ldots,P_{y_N})$.

Let $Z\subseteq U$ be any irreducible closed subvariety of
codimension $c$ (linear or nonlinear), $K=k(Z)$, and
$y=\sum_{i=1}^N t_i y_i\in Z(K)$ its generic letter. Let
$V\subseteq K^h$ be any $K$-linear subspace of codimension
$s$ and dimension $e=h-s$, with linear coordinates
$\xi=(\xi_1,\ldots,\xi_e)$. Put
$\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}$, $L_0=K^{1/p}$,
and $R_0=L_0[\xi_1,\ldots,\xi_e]$. Restricting each $F_i$
to $V$ gives homogeneous forms $\widetilde F_i\in K[\xi]_{d_0}$
such that
\[
  P_y|_V(\xi)=\sum_{i=1}^N t_i\widetilde F_i(\xi)^p\in K[\xi]_{D_n},
  \qquad
  Q_y|_V(\xi)=\sum_{i=1}^N t_i^{1/p}\widetilde F_i(\xi)\in R_0,
\]
with $P_y|_V=(Q_y|_V)^p$ in $R_0$.

\begin{theorem}\label{univ:fact}
In the setting above:
\begin{enumerate}
\item[(a)] \emph{(Schmidt rank and universal irreducibility.)}
For every integer $k_0\ge1$, if $r-c-s>2k_0$, then $Q_y|_V$
cannot be written as $\sum_{\alpha=1}^{k_0} C_\alpha A_\alpha$
with homogeneous $A_\alpha,C_\alpha\in R_0$ of positive
degrees. In particular, whenever $r-c-s\ge3$, $Q_y|_V$ is
irreducible in $R_0$ and $P_y|_V$ is irreducible in $K[\xi]$
of degree $D_n=p(n+1)/2$, so
$\operatorname{Pic}(\Omega_0)=\mathbb Z/(D_n\mathbb Z)$.
\item[(b)] \emph{(Universal factoriality and codimension-two
Chow ring.)}
Whenever $r-c-s\ge5$, the graded hypersurface domain
$A_0=R_0/(Q_y|_V)$ is regular at every prime of height at
most $r-c-s-2$ (in particular regular in codimension
$\le3$), and both its localization $A_{0,\mathfrak m_0}$ at
the irrelevant maximal ideal
$\mathfrak m_0=(\xi_1,\ldots,\xi_e)/(Q_y|_V)$ and the
positively graded ring $A_0$ itself are unique factorization
domains. Every irreducible closed
subvariety $W\subseteq\{P_y|_V=0\}\subset\mathbb P(V)_K$ of
codimension $2$ in $\mathbb P(V)_K$ has degree divisible by
$D_n=p(n+1)/2$, and pullback induces an isomorphism
\[
  \mathrm{CH}^2(\mathbb P(V)_K)/D_n\,\mathrm{CH}^2(\mathbb P(V)_K)
    \ \xrightarrow{\ \sim\ }\
  \mathrm{CH}^2(\Omega_0)/D_n\,\mathrm{CH}^2(\Omega_0).
\]
\item[(c)] \emph{(Unconditional Picard obstructions.)}
Let $D_\alpha$ be any $kE$-equivariant direct summand of
$(M,m_z)$ (in particular $D_\alpha=M$), let $d$ be the
least nonzero homology degree of $(D_\alpha\otimes K,m_y)$
in a residue class modulo $n$ with
$a=\dim_K H^d(D_\alpha\otimes K,m_y)\ge1$, let
$V\subseteq K^h$ be a $K$-subspace of codimension $s$
killing $H^d(D_\alpha\otimes K,m_y)$, and let $t_V$ denote
the maximum of $\operatorname{rank}_K(X(u)^{p-1}|_{D_{\alpha,K}^{d+n}})$
over $u\in V$. Whenever $a=t_V$ and $r-c-s\ge3$, one has
$D_n\mid(t_V+b')$ for some integer $0\le b'\le t_V(p-1)$
and hence $b_{d+n}\ge t_V\ge(n+1)/2$ (without requiring
$r-c>\lfloor(b_d+1)^2/4\rfloor$, linearity of $Z$, or
trivial $E$-action on $H^d$). Likewise, in
Proposition~\ref{two:adj}(c), whenever $r-c-s\ge3$ (with
$V=V_1\cap V_2$ killing $H^d$ and $H^{d+mn}$), one has
$(n+1)/2\mid a(m+1)/2$ without assuming linearity of $Z$ or
trivial $E$-action.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $k=\overline{\mathbb F}_p$ is perfect and $Z$ is
reduced and irreducible, $K/k$ is separably generated of
transcendence degree $m=N-c$. Choose a separating
transcendence basis $x_1,\ldots,x_m$ of $K/k$. Since
$K=k(t_1,\ldots,t_N)$ is separably generated with
$\Omega_{K/k}=\bigoplus_{j=1}^m K\,dx_j$, the differentials
$dt_1,\ldots,dt_N$ span $\Omega_{K/k}$, so the $m\times N$
Jacobian matrix $(\partial t_i/\partial x_j)$ over $K$ has
full rank $m=N-c$. Transport $\partial/\partial x_j$ along
the Frobenius isomorphism $\varphi^{-1}:K\xrightarrow{\sim}L_0$
($z\mapsto z^{1/p}$) to define
\[
  D_j=\varphi^{-1}\circ\frac{\partial}{\partial x_j}\circ\varphi
     :L_0\longrightarrow L_0\qquad(1\le j\le m).
\]
Each $D_j$ is a derivation of $L_0$ that vanishes on $K$
(because $\partial/\partial x_j$ vanishes on $K^p$). Extend
$D_j$ to a derivation of $R_0=L_0[\xi_1,\ldots,\xi_e]$ by
setting $D_j(\xi_\ell)=0$. Since every coefficient of
$\widetilde F_i(\xi)$ lies in $K$, we have
$D_j(\widetilde F_i(\xi))=0$, and hence
\[
  H_j|_V:=D_j(Q_y|_V)
    =\sum_{i=1}^N\left(\frac{\partial t_i}{\partial x_j}\right)^{1/p}
     \widetilde F_i(\xi)\in R_0\qquad(1\le j\le m).
\]
Because the matrix $((\partial t_i/\partial x_j)^{1/p})$
has rank $m=N-c$ over $L_0$, the $L_0$-span of
$H_1,\ldots,H_m$ has codimension at most $c$ in the
$L_0$-span of $F_1,\ldots,F_N$ inside $L_0[u_1,\ldots,u_h]$.
Completing to a spanning set with at most $c$ additional
homogeneous forms of positive degree and quotienting by the
$s$ linear forms defining $V$ drops the height by at most
$c+s$ by Krull's height theorem and catenarity of
polynomial rings (all ideals being homogeneous, hence
contained in the irrelevant maximal ideal). Thus
\[
  \operatorname{ht}(H_1|_V,\ldots,H_m|_V)\ \ge\ r-c-s
  \qquad\text{in }R_0,
\]
and in particular $e=\operatorname{ht}(\xi_1,\ldots,\xi_e)\ge r-c-s$.

\paragraph{Part (a).}
If $Q_y|_V=\sum_{\alpha=1}^{k_0} C_\alpha A_\alpha$ with
homogeneous $A_\alpha,C_\alpha\in R_0$ of positive degrees,
applying $D_j$ gives
$H_j|_V=\sum_\alpha(D_j(C_\alpha)A_\alpha+C_\alpha D_j(A_\alpha))\in(A_1,\ldots,A_{k_0},C_1,\ldots,C_{k_0})$
for all $j$. Since this ideal is proper (homogeneous of
positive degrees) and generated by $2k_0$ elements, Krull's
height theorem yields $r-c-s\le2k_0$.

Now assume $r-c-s\ge3$. Taking $k_0=1$ shows $Q_y|_V$ is
irreducible in $R_0$. Suppose $P_y|_V=G_1 G_2$ in $K[\xi]$
with $\deg G_1,\deg G_2\ge1$. Since $G_1 G_2=(Q_y|_V)^p$ in
the unique factorization domain $R_0$, we have
$G_1=c_1(Q_y|_V)^a$ for some $c_1\in L_0^\times$ and
$1\le a\le p-1$. Because $G_1\in K[\xi]$, applying $D_j$
gives
\[
  0=D_j(G_1)=D_j(c_1)(Q_y|_V)^a+a c_1(Q_y|_V)^{a-1}H_j|_V.
\]
Cancelling $(Q_y|_V)^{a-1}$ and noting $a c_1\ne0$ in $L_0$
(as $p\nmid a$) yields $H_j|_V\in(Q_y|_V)$ for every $j$,
forcing $r-c-s\le\operatorname{ht}(Q_y|_V)=1$, a
contradiction. Hence $P_y|_V$ is irreducible in $K[\xi]$ of
degree $D_n$, and $\operatorname{Pic}(\Omega_0)=\mathbb Z/(D_n\mathbb Z)$.

\paragraph{Part (b).}
Assume $r-c-s\ge5$. By Part~(a), $Q_y|_V$ is irreducible in
$R_0$, so $A_0=R_0/(Q_y|_V)$ is a graded integral domain of
Krull dimension $e-1\ge4$. Let $\mathfrak q\subset R_0$ be
any prime ideal containing $Q_y|_V$ such that
$A_{0,\mathfrak q}=R_{0,\mathfrak q}/(Q_y|_V)$ is not
regular. Since $R_{0,\mathfrak q}$ is a regular local ring
with maximal ideal $\mathfrak m=\mathfrak q R_{0,\mathfrak q}$,
non-regularity of $R_{0,\mathfrak q}/(Q_y|_V)$ is
equivalent to $Q_y|_V\in\mathfrak m^2$. Extending $D_j$ to
a derivation of $R_{0,\mathfrak q}$ by the quotient rule,
$D_j(\mathfrak m^2)\subseteq\mathfrak m$ gives
$H_j|_V=D_j(Q_y|_V)\in\mathfrak m\cap R_0=\mathfrak q$ for
every $j=1,\ldots,m$, whence
$\operatorname{ht}(\mathfrak q)\ge r-c-s$. Therefore every
prime of $A_0$ of height $\le r-c-s-2$ (in particular every
prime of $A_{0,\mathfrak m_0}$ of height $\le3$, since
$\operatorname{ht}(\mathfrak m_0)=e-1\ge4$) has regular,
hence factorial, localization. Because $A_{0,\mathfrak m_0}$
is a Noetherian local hypersurface ring (a local complete
intersection), Grothendieck's parafactoriality theorem
\cite[Exp.~XI, Cor.~3.14]{SGA2} shows that
$A_{0,\mathfrak m_0}$ is a unique factorization domain; as
the graded lifting argument below shows, every homogeneous
height-$1$ prime of $A_0$ is principal, so $A_0$ itself is
a UFD as well.

Let $W\subseteq\{P_y|_V=0\}\subset\mathbb P(V)_K$ be an
irreducible closed subvariety of codimension $2$ in
$\mathbb P(V)_K$, with homogeneous prime ideal
$\mathfrak P\subset K[\xi]$ of height $2$ containing
$P_y|_V=(Q_y|_V)^p$. Since $R_0/K[\xi]$ is finite and
purely inseparable, $\mathfrak Q=\sqrt{\mathfrak P R_0}$ is
the unique prime ideal of $R_0$ lying over $\mathfrak P$;
it is homogeneous of height $2$ and contains $Q_y|_V$. Thus
$\overline{\mathfrak Q}=\mathfrak Q/(Q_y|_V)\subset\mathfrak m_0$
is a homogeneous height-$1$ prime of $A_0$. Because
$A_{0,\mathfrak m_0}$ is a UFD,
$\overline{\mathfrak Q}A_{0,\mathfrak m_0}=(f)A_{0,\mathfrak m_0}$
for some $f\in\overline{\mathfrak Q}$. Let $f_0\in\overline{\mathfrak Q}$
be the lowest-degree nonzero homogeneous component of $f$.
Writing $f_0=(a/s)f$ in $A_{0,\mathfrak m_0}$ with
$s\notin\mathfrak m_0$ and comparing lowest-degree terms
shows that $a$ has nonzero degree-$0$ component, so
$a\notin\mathfrak m_0$ is a unit and
$\overline{\mathfrak Q}A_{0,\mathfrak m_0}=(f_0)A_{0,\mathfrak m_0}$.
For any homogeneous $g\in\overline{\mathfrak Q}$, writing
$sg=hf_0$ in $A_0$ ($s\notin\mathfrak m_0$) and comparing
terms of degree $\deg g$ yields $g\in(f_0)A_0$, so
$\overline{\mathfrak Q}=(f_0)A_0$. Lifting $f_0$ to a
homogeneous $F\in R_0$ of degree $\delta\ge1$, we obtain
$\mathfrak Q=(Q_y|_V,F)$, a complete intersection in $R_0$
of degree $d_0\delta$.

Set $\ell=\operatorname{length}_{R_{0,\mathfrak Q}}(R_{0,\mathfrak Q}/\mathfrak P R_{0,\mathfrak Q})$.
Base change from $K$ to $L_0$ preserves the Hilbert
polynomial of $K[\xi]/\mathfrak P$, while a graded prime
filtration of $R_0/\mathfrak P R_0$ (whose unique minimal
prime is $\mathfrak Q$) compares leading terms to give
$\deg(W)=\ell\cdot\deg(V(\mathfrak Q))=\ell\delta d_0$.
Put $B=K[\xi]_{\mathfrak P}$; since $\mathfrak Q$ is the
unique prime of $R_0$ over $\mathfrak P$, we have
$C:=R_{0,\mathfrak Q}=L_0\otimes_K B$, so
$C/\mathfrak P C=L_0\otimes_K\kappa(\mathfrak P)$ has
$\kappa(\mathfrak P)$-dimension $[L_0:K]=p^{\dim Z}$ and
$C$-length $\ell$, yielding
$p^{\dim Z}=\ell\cdot[\kappa(\mathfrak Q):\kappa(\mathfrak P)]$.
Hence $\ell=p^a$ for an integer $a\ge0$. If $\ell=1$, then
$L_0\otimes_K\kappa(\mathfrak P)=\kappa(\mathfrak Q)$ is a
field. Since $K(W)\subset\kappa(\mathfrak P)$ is the
degree-$0$ subfield of the function field $\kappa(\mathfrak P)$
of the affine cone over $W$, the subring
$L_0\otimes_K K(W)\hookrightarrow L_0\otimes_K\kappa(\mathfrak P)$
is a field (in particular reduced); by Mac Lane's criterion
\cite[Tag~030W]{Stacks}, $K(W)$ is separably generated over
$K$, so $W$ is geometrically reduced over $K$ and
$W(K^{\mathrm{sep}})$ is Zariski dense in $W$. Extending
each derivation $\partial/\partial x_j:K\to K$ uniquely to
$K^{\mathrm{sep}}$ (where it vanishes on $(K^{\mathrm{sep}})^p$)
and applying it to $\sum_{i=1}^N t_i\widetilde F_i(u)^p=0$
shows that every point $u\in\{P_y|_V=0\}(K^{\mathrm{sep}})$
satisfies
$G_j|_V(u):=\sum_{i=1}^N(\partial t_i/\partial x_j)\widetilde F_i(u)^p=(H_j|_V(u))^p=0$
for $1\le j\le m$, hence lies in the closed locus
$\Sigma_G=V(G_1|_V,\ldots,G_m|_V)\subset\mathbb P(V)_K$ of
codimension $\ge r-c-s$ (since
$\operatorname{ht}(H_1|_V,\ldots,H_m|_V)\ge r-c-s$ in $R_0$),
forcing $W\subseteq\Sigma_G$ and
$2=\operatorname{codim}(W)\ge r-c-s\ge5$, a contradiction.
Thus $a\ge1$, so $p\mid\ell$ and hence
$D_n=p d_0\mid\deg(W)$. The Chow localization exact
sequence \cite[Tag~02RX]{Chow} yields the stated
codimension-$2$ isomorphism modulo $D_n$.

\paragraph{Part (c).}
In the first claim, since $r-c-s\ge3>0$, $\Omega_0$ is
nonempty and Proposition~\ref{glob:shift} (which applies to any
$kE$-equivariant direct summand $D_\alpha$ of $(M,m_z)$)
gives the global injection
$\Psi:H^d(D_\alpha\otimes K,m_y)\otimes_K\mathcal O_{\Omega_0}(1)\hookrightarrow E_1|_{\Omega_0}$,
which is an isomorphism when $a=t_V$. Taking $\Lambda^{t_V}$
as in Theorem~\ref{det:obst}(a) gives
$\mathcal O_{\Omega_0}(t_V+b')\cong\mathcal O_{\Omega_0}$
($0\le b'\le t_V(p-1)$) in
$\operatorname{Pic}(\Omega_0)=\mathbb Z/(D_n\mathbb Z)$
by Part~(a), yielding $D_n\mid(t_V+b')\in[1,t_V p]$ and
hence $t_V\ge(n+1)/2$. In Proposition~\ref{two:adj}(c),
linearity of $Z$ and trivial $E$-action were used solely to
invoke Lemma~\ref{ppow:irred}(b) for
$\operatorname{Pic}(\Omega_0)=\mathbb Z/(D_n\mathbb Z)$;
replacing Lemma~\ref{ppow:irred}(b) by Part~(a) removes both
hypotheses whenever $r-c-s\ge3$.
\end{proof}

\begin{remark}\label{ch3:sharp}
Codimensions $1$ and $2$ are the exact sharp
Grothendieck--Lefschetz levels for mod-$D_n$ Chow
divisibility on $\Omega_0$: already at $n=3$ ($d_0=2$), a
smooth quadric hypersurface in $\mathbb P^{2k+1}_{\overline K}$
contains linear $k$-planes of degree $1$ (codimension
$k+1\ge3$ in $\mathbb P^{2k+1}$), so $d_0\mid\deg(W)$ fails
in codimension $3$.
\end{remark}

\section{Global codimension-two \texorpdfstring{$D_n$}{Dn}-divisibility and the two-block Carlsson rank theorem (\texorpdfstring{$n\ge2p+1$}{n >= 2p+1})}\label{twoblock:high:sec}

\begin{lemma}\label{chern:bound}
Let $K$ be any field, $X_V=\mathbb P(V)_K$ of dimension
$e-1\ge2$, $W$ a finite-dimensional $K$-vector space, and
$A(u):W\otimes\mathcal O_{X_V}(-(p-1))\to W\otimes\mathcal O_{X_V}$
a morphism of generic rank $t\ge2$. Let $f:Y\to X_V$ be the
reduced closure of the graph of $[u]\mapsto\operatorname{im}A(u)\in\operatorname{Gr}(t,W)$
over the rank-$t$ open $U_{\mathrm{rk}}\subseteq X_V$, with
tautological rank-$t$ subbundle $E_1\subset W\otimes\mathcal O_Y$.
Then $m=\deg\big(f_*(c_2(E_1^\vee(1))\cap[Y])\big)$
satisfies
\[
  \binom{t}{2}\ \le\ m\ \le\ \binom{t}{2}p^2.
\]
\end{lemma}

\begin{proof}
Work over $\overline K$ (degrees are invariant under field
extension). Expanding
$c_2(E_1^\vee(1))=c_2(E_1^\vee)+(t-1)c_1(E_1^\vee)f^*H+\binom{t}{2}(f^*H)^2$
and pushing forward along the birational morphism
$f:Y\to X_V$ gives
\[
  m=N_2+(t-1)b'+\binom{t}{2},
\]
where $N_2=\deg\big(f_*(c_2(E_1^\vee)\cap[Y])\big)$ and
$b'=\deg\big(f_*(c_1(E_1^\vee)\cap[Y])\big)\in[0,t(p-1)]$
is the degree of the primitive Pl\"ucker vector of $A(u)$ on
$X_V$ (since $f$ is an isomorphism over the complement of
the codimension-$\ge2$ zero locus of the primitive Pl\"ucker
vector, all remaining exceptional divisors on $Y$ are
contracted by $f$ and push forward to $0$ in
$\mathrm{CH}^1(X_V)$).

Choose $t$ columns $v_1(u),\ldots,v_t(u)$ of $A(u)$
(homogeneous of degree $p-1$) linearly independent at the
generic point of $X_V$, with nonempty open
$U_B=\{v_1\wedge\cdots\wedge v_t\ne0\}\subseteq U_{\mathrm{rk}}$.
Because $Y$ is irreducible of dimension $e-1$ and $f$ is an
isomorphism over $U_B$, the complement
$S_0=Y\setminus f^{-1}(U_B)$ has dimension at most $e-2$.
Because $E_1^\vee$ is globally generated by $W^\vee$, at
each point $x\in Y$ the tuples
$\underline{\lambda}=(\lambda_1,\ldots,\lambda_{t-1})\in(W^\vee)^{t-1}$
whose images in $E_{1,x}^\vee\cong\overline K^t$ are
linearly dependent form a subvariety of codimension $2$ in
$(W^\vee)^{t-1}$. An incidence dimension count (valid in
any characteristic) shows that for general
$\underline{\lambda}\in(W^\vee)^{t-1}$, the degeneracy
scheme $D(\underline{\lambda})\subset Y$ of
$\mathcal O_Y^{\oplus(t-1)}\to E_1^\vee$ has dimension at
most $e-3$ on $Y$ and dimension at most $e-4$ on $S_0$. By
localized Chern classes \cite[Theorem~14.4]{Fulton},
$c_2(E_1^\vee)\cap[Y]$ is represented by a cycle in
$\mathrm{CH}_{e-3}(D(\underline{\lambda}))$. Since
$\mathrm{CH}_{e-3}(D(\underline{\lambda})\cap S_0)=0$ and
$f^{-1}(U_B)\cong U_B$ is smooth (hence Cohen--Macaulay),
restricting to $U_B$ shows via \cite[Theorem~14.4(c)]{Fulton}
that $f_*(c_2(E_1^\vee)\cap[Y])=[\overline{D(\underline{\lambda})\cap U_B}]$
is effective; hence $N_2\ge0$ and $m\ge\binom{t}{2}$.

Choose a general $2$-plane $L\cong\mathbb P^2_{\overline K}\subset X_V$
disjoint from the $(e-4)$-dimensional locus
$f(D(\underline{\lambda})\cap S_0)$ and meeting
$\overline{D(\underline{\lambda})\cap U_B}$ properly inside
$L\cap U_B$. Because $D(\underline{\lambda})\cap U_B$ is
determinantal of expected codimension $2$ in the smooth
open $U_B$ (hence Cohen--Macaulay),
$N_2=\operatorname{length}(D(\underline{\lambda})\cap U_B\cap L)$.
On $L$, the $(t-1)\times t$ matrix
$M(u)=(\lambda_i(v_j(u)))$ of degree-$(p-1)$ forms defines
$M^T:\mathcal O_L^{\oplus(t-1)}\to\mathcal O_L(p-1)^{\oplus t}$,
which agrees with $\underline{\lambda}:\mathcal O_L^{\oplus(t-1)}\to E_1^\vee|_L$
via the bundle isomorphism
$B^\vee:E_1^\vee\xrightarrow{\sim}\mathcal O_L(p-1)^{\oplus t}$
on $L\cap U_B$. Let $\widetilde{\mathcal F}\subset\mathcal O_L(p-1)^{\oplus t}$
be the saturation of $\operatorname{im}(M^T)$. On the
smooth surface $L=\mathbb P^2$, $\widetilde{\mathcal F}$ is
locally free of rank $t-1$ and its torsion-free rank-$1$
quotient has the form $\mathcal I_Z(d_Z)$ for a
$0$-dimensional subscheme $Z\subset L$, giving
\[
  0\longrightarrow\widetilde{\mathcal F}
   \longrightarrow\mathcal O_L(p-1)^{\oplus t}
   \longrightarrow\mathcal I_Z(d_Z)\longrightarrow0.
\]
On $L\cap U_B$, $M^T$ drops rank only at the finite set
$D(\underline{\lambda})\cap U_B\cap L$, so by the
Hilbert--Burch theorem $\operatorname{coker}(M^T)$ is
torsion-free on $L\cap U_B$ (making $\operatorname{im}(M^T)$
already saturated there) and $Z$ coincides
scheme-theoretically with $D(\underline{\lambda})\cap U_B\cap L$
on $L\cap U_B$, giving $N_2\le\operatorname{length}(Z)$. Set
$\delta=c_1(\widetilde{\mathcal F})$. Because
$\mathcal O_L^{\oplus(t-1)}\hookrightarrow\widetilde{\mathcal F}$
has full rank $t-1$, $\widetilde{\mathcal F}$ is
generically globally generated, so $\delta\ge0$; also
$d_Z=t(p-1)-\delta\ge p-1\ge0$ since
$\mathcal O_L(p-1)^{\oplus t}\twoheadrightarrow\mathcal I_Z(d_Z)$
is nonzero.

We claim $c_2(\widetilde{\mathcal G})\ge0$ for every
generically globally generated vector bundle
$\widetilde{\mathcal G}$ on $\mathbb P^2$. Induct on
$\operatorname{rank}\widetilde{\mathcal G}$ (trivial for
rank $1$). Saturating a nonzero global section yields
$0\to\mathcal O(e_0)\to\widetilde{\mathcal G}\to\mathcal Q\to0$
with $e_0\ge0$ and $\mathcal Q$ torsion-free and
generically globally generated; embedding $\mathcal Q$ in
its double dual $\mathcal Q^{\vee\vee}$ (a generically
globally generated bundle of smaller rank with
$c_1(\mathcal Q^{\vee\vee})=c_1(\widetilde{\mathcal G})-e_0\ge0$
and $0$-dimensional cokernel $\mathcal T$) gives
$c_2(\widetilde{\mathcal G})=e_0(c_1(\widetilde{\mathcal G})-e_0)+c_2(\mathcal Q^{\vee\vee})+\operatorname{length}(\mathcal T)\ge0$.

Comparing $c_2$ in the saturation sequence gives
\[
  \binom{t}{2}(p-1)^2
    =\operatorname{length}(Z)+\delta d_Z+c_2(\widetilde{\mathcal F}),
\]
whence $N_2\le\operatorname{length}(Z)\le\binom{t}{2}(p-1)^2$.
Consequently
\[
  m=N_2+(t-1)b'+\binom{t}{2}
   \le\binom{t}{2}(p-1)^2+(t-1)t(p-1)+\binom{t}{2}
   =\binom{t}{2}p^2.\qedhere
\]
\end{proof}

\begin{theorem}\label{two:block:high}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ ($n>0$
odd).
\begin{enumerate}
\item[(a)] \emph{(Global codimension-two $D_n$-divisibility
at $a=t_V-1$.)}
In the setting of Theorem~\ref{det:obst}(a), let
$a=\dim_K H^d(M_K,m_y)\ge1$, $V\subseteq K^h$ be the
subspace killing $H^d(M_K,m_y)$ (of codimension
$s\le\lfloor a^2/4\rfloor$), and
$t_V=\max_{u\in V}\operatorname{rank}_K(X(u)^{p-1}|_{M_K^{d+n}})$
(so $a\le t_V\le b_{d+n}$). If $a=t_V-1$ and $r-c-s\ge5$,
then $m=\deg\big(f_*(c_2(E_1^\vee(1))\cap[Y])\big)$
satisfies $D_n=p(n+1)/2\mid m$ and
$\binom{t_V}{2}\le m\le\binom{t_V}{2}p^2$; in particular,
\[
  t_V(t_V-1)p\ \ge\ n+1.
\]
Consequently, whenever $r-c-\lfloor a^2/4\rfloor\ge5$ and
$a(a+1)p<n+1$, one has the double jump $b_{d+n}\ge t_V\ge a+2$.
\item[(b)] \emph{(Unconditional two-block Carlsson rank
theorem for $n\ge2p+1$.)}
If $n\ge2p+1$ is odd, $b_j\le2$ for every degree $j$, and
$r\ge7$, then $\operatorname{codim}_U\mathcal Z\ge r$. If
moreover $r\ge\max(7,h-3)$, then $\dim_k M\ge2^h$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
Set $X_V=\mathbb P(V)_K$ ($\dim X_V=e-1\ge4$) and
$\Omega_Y=f^{-1}(\Omega_0)\subset Y$, where $f:Y\to X_V$ is
the reduced graph closure over the nonempty rank-$t_V$ open
$U_{\mathrm{rk}}\subseteq X_V$ ($t_V=a+1\ge2$). Pulling back
the global norm-shift injection
$\Psi:H\otimes\mathcal O_{\Omega_0}(1)\hookrightarrow M_K^{d+n}\otimes\mathcal O_{\Omega_0}$
of Proposition~\ref{glob:shift} lands in $E_1|_{\Omega_Y}$ on
the dense open $f^{-1}(U_{\mathrm{rk}}\cap\Omega_0)$ of the
reduced scheme $\Omega_Y$, hence everywhere on $\Omega_Y$.
Dualizing and twisting by $f^*\mathcal O(1)$ gives a
surjection
$E_1^\vee(1)|_{\Omega_Y}\twoheadrightarrow H^\vee\otimes\mathcal O_{\Omega_Y}$
with locally free kernel $Q$ of rank $t_V-a=1$. Hence
$c_2(E_1^\vee(1))|_{\Omega_Y}\cap[\Omega_Y]=c_2(Q)\cap[\Omega_Y]=0$
in $\mathrm{CH}_{e-3}(\Omega_Y)$. By Chow localization on
$Y$ and proper pushforward along $f:Y\to X_V$,
$f_*(c_2(E_1^\vee(1))\cap[Y])=m H^2$ lies in
$\operatorname{im}\big(\mathrm{CH}_{e-3}(\{P_y|_V=0\})\to\mathrm{CH}^2(X_V)\big)$,
so $D_n\mid m$ by Theorem~\ref{univ:fact}(b). Combining
with Lemma~\ref{chern:bound} gives
$p(n+1)/2\le\binom{t_V}{2}p^2$, i.e.\ $t_V(t_V-1)p\ge n+1$.
Since $a\ge1$ and $a(a+1)p<n+1$ imply both $a<(n+1)/2$ (as
$2a\le a(a+1)<a(a+1)p$) and $(a+1)ap<n+1$,
Theorem~\ref{univ:fact}(c) rules out $t_V=a$ while the above
rules out $t_V=a+1$, forcing $b_{d+n}\ge t_V\ge a+2$.

\paragraph{Part (b).}
Suppose $b_j\le2$ for all $j$, $n\ge2p+1$ is odd, $r\ge7$,
and $Z\subseteq\mathcal Z$ is an irreducible component of
codimension $c<r$. By Theorem~\ref{rel:main}, $c\ge3$ would
force $b_{d+n}\ge c\ge3$, impossible; hence $c\le2$. Then
$r-c\ge5>2=\lfloor(2+1)^2/4\rfloor$, so
Theorems~\ref{der:upper} and~\ref{det:obst}(a) give $1\le a\le t_V\le b_{d+n}\le2$.
\begin{itemize}
\item $(a,t_V)=(1,1)$: $s=0$, $r-c-s\ge5\ge3$, so
Theorem~\ref{univ:fact}(c) forces $1=t_V\ge(n+1)/2\ge p+1$,
impossible.
\item $(a,t_V)=(2,2)$: $s\le\lfloor2^2/4\rfloor=1$,
$r-c-s\ge4\ge3$, so Theorem~\ref{univ:fact}(c) forces
$2=t_V\ge(n+1)/2\ge p+1$, impossible.
\item $(a,t_V)=(1,2)$: $s=0$, $r-c-s\ge5$, so Part~(a) forces
$2p\ge n+1\ge2p+2$, impossible.
\end{itemize}
Thus $\operatorname{codim}_U\mathcal Z\ge r$. If
$r\ge\max(7,h-3)$, Theorem~\ref{choice:main} gives
$\dim_k M\ge2^h$.
\end{proof}

\section{Transversal slices, two-block codimension jump, and width-\texorpdfstring{$5n$}{5n} bound}\label{twoblock:low:sec}

\begin{lemma}\label{trans:slice}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ ($n>0$
odd). Let $Z\subseteq\mathcal Z\subseteq U$ be an
irreducible component of $\mathcal Z$ of codimension
$c\ge1$, $K=k(Z)$, $y\in Z(K)$ generic, and $d$ the least
nonzero homology degree of $(M_K,m_y)$ in a residue class
with nonzero homology. Put $a_1=\dim_K H^d(M_K,m_y)$. If
$r-c>\lfloor(b_d+1)^2/4\rfloor$, then
\[
  b_{d+n}\ \ge\ a_1+(c-1).
\]
Symmetrically, at the greatest nonzero homology degree $D$
in that residue class, $r-c>\lfloor(b_D+1)^2/4\rfloor$
implies $b_{D-n}\ge\dim_K H^D(M_K,m_y)+(c-1)$.
\end{lemma}

\begin{proof}
Because $k=\overline{\mathbb F}_p$ is algebraically closed
and $y\in Z(K)$ is the generic point of the reduced
irreducible component $Z$, the canonical $K$-point
$p_y\in Z_K(K)\subset U_K$ is a smooth point of $Z_K$ and
lies on no other irreducible component of
$\mathcal Z_K=\mathcal Z\times_k K$. Choose an affine
$c$-dimensional $K$-linear subspace $L_c\subset U_K$
through $p_y$ transverse to $T_{p_y}Z_K$, so $p_y$ is an
isolated point of $L_c\cap\mathcal Z_K$, and put
$S_K=\mathcal O_{L_c,p_y}$ (a regular local ring of
dimension $c$ with residue field $K$). By
Theorem~\ref{der:upper}, $a_1\le b_d$, so by Schur--Jacobson
there exists $u\in K^h$ with $P_y(u)\ne0$ killing
$H^d(M_K,m_y)$. Taking $t=X(u)\in K[E]$ (constant over
$S_K$), the complex $D'=(M\otimes_k S_K,m_z)$ is exact on
$\operatorname{Spec}(S_K)\setminus\{\mathfrak m_{p_y}\}$
with special fibre $(M_K,m_y)$ perfect over $K[t]/(t^p)$ by
Theorem~\ref{der:family}(c). By Lemma~\ref{rel:split}, $D'$ splits
off a minimal bounded free $S_K[t]/(t^p)$-model $P$, whose
reduction $P/tP$ is a minimal bounded free $S_K$-complex
with finite-length homology and rank
$\beta_d=\dim_K\ker(X(u)|_{H^d})=a_1\ge1$. Because
$(P/tP)_{\mathfrak q}$ is exact (hence its first differential
$(d_0)_{\mathfrak q}:S_{K,\mathfrak q}^{a_1}\to S_{K,\mathfrak q}^{\beta_{d+n}}$
is split injective) at every non-maximal prime
$\mathfrak q\subsetneq\mathfrak m_{p_y}$, while minimality
puts $I_{a_1}(d_0)\subseteq\mathfrak m_{p_y}$, the ideal
$I_{a_1}(d_0)$ of $a_1\times a_1$ minors of $d_0$ has
radical $\mathfrak m_{p_y}$; by the Eagon--Northcott
determinantal height bound (upgrading Theorem~\ref{rel:main}),
$c=\operatorname{ht}(I_{a_1}(d_0))\le\beta_{d+n}-a_1+1$,
giving $b_{d+n}\ge\beta_{d+n}\ge a_1+c-1$. Reversing
degrees via Remark~\ref{der:dual} gives the symmetric bound
at $D$.
\end{proof}

\begin{theorem}\label{two:block:low}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$, and
suppose $b_j\le2$ for every degree $j$.
\begin{enumerate}
\item[(a)] \emph{(Two-block codimension jump.)}
If $n\ge3$ is odd with $n\ne2p-1$ and $r\ge8$, then no
irreducible component of $\mathcal Z$ has codimension
$2\le c<r$. In particular, if $r\ge\max(8,h-3)$ and
$\operatorname{codim}_U\mathcal Z\ge2$, then
$\operatorname{codim}_U\mathcal Z\ge r$ and
$\dim_k M\ge2^h$.
\item[(b)] \emph{(Structure of $c\le1$ components and
width-$5n$ bound.)}
Suppose $n\ge5$ is odd with $n\ne2p-1$ and $r\ge8$. On any
irreducible component $Z\subseteq\mathcal Z$ of codimension
$c\le1$ and any $kE$-equivariant direct summand $D_\alpha$
of $(M,m_z)$ (in particular, any residue class modulo $n$
or any $U$-connected segment) with nonzero homology of
$(D_\alpha\otimes K,m_y)$, letting $d,D$ be the least and
greatest nonzero homology degrees of $(D_\alpha\otimes K,m_y)$,
one has $\dim_K H^d=\dim_K H^D=1$, $b_{d+n}=b_{D-n}=2$,
$H^{d+n}=H^{D-n}=0$, $\beta_{d+n}(u)=\beta_{D-n}(u)=1$
for every $u\in\Omega_0$, and $D-d\ge5n$. Consequently, if
every $U$-connected segment of $M$ has length at most $5$
(in particular whenever $\dim X<5n$), then $r\le7$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
Suppose $Z\subseteq\mathcal Z$ is an irreducible component
of codimension $c$ with $2\le c<r$. By Theorem~\ref{rel:main},
$c\ge3$ forces $b_{d+n}\ge c\ge3$, impossible; hence $c=2$
and $b_{d+n}=2$. By Lemma~\ref{trans:slice}
($r-c\ge6>2$), $2=b_{d+n}\ge a_1+1$, so
$a_1=\dim_K H^d(M_K,m_y)=1$ and $E$ acts trivially on $H^d$.
Applying the transversal slice of Lemma~\ref{trans:slice}
(base-changing $L_c\subset U_K$ to the residue field
$\kappa(u)$) at every $u\in\Omega_0=\mathbb P^{h-1}_K\setminus\{P_y=0\}$
yields $\beta_d(u)=1$ and $\beta_{d+n}(u)=2$ identically on
$\Omega_0$.

At each $u\in\Omega_0$, the minimal $A$-model $P_u$
($A=K[t]/(t^p)$) has $P_u^d=A$, $P_u^{d+n}=A e_1\oplus A e_2$,
and $d_P^d(1)=t e_1$ (since $\ker d_P^d=t^{p-1}A$). By
minimality of $P_u$, $d_P^{d+n}(e_2)\in t P_u^{d+2n}$, so
$t^{p-1}e_2\in\ker d_P^{d+n}\setminus\operatorname{im} d_P^d$,
forcing $a_2=\dim_K H^{d+n}(M_K,m_y)\ge1$; also
$a_2\le b_{d+n}=2$ by Theorem~\ref{der:upper}. Construct a
global locally free $\mathcal A$-resolution $\mathcal P$ on
$\Omega_0$ as in Proposition~\ref{glob:shift} with
$\mathcal P^{<d}=0$, $\operatorname{rank}_{\mathcal A}\mathcal P^d=1$,
$\operatorname{rank}_{\mathcal A}\mathcal P^{d+n}=2$, and
$d_0(\mathcal P^d)\subseteq t\mathcal P^{d+n}$,
$d_1(\mathcal P^{d+n})\subseteq t\mathcal P^{d+2n}$ (valid
since $\beta_d=1$ and $\beta_{d+n}=2$ are constant on
$\Omega_0$). Set $\mathcal B_j=\mathcal P^{d+jn}/t\mathcal P^{d+jn}$;
then $t^{p-1}\mathcal P^d\cong H^d\otimes\mathcal O_{\Omega_0}\cong\mathcal O_{\Omega_0}$
gives $\mathcal B_0\cong\mathcal O_{\Omega_0}(p-1)$, and
$d_0$ has invariant factor $t$ everywhere, so
$\operatorname{im}(d_0)=t\mathcal L_1$ for a rank-$1$
$\mathcal A$-subbundle $\mathcal L_1\subset\mathcal P^{d+n}$
with $\mathcal L_1/t\mathcal L_1\cong\mathcal B_0(1)\cong\mathcal O_{\Omega_0}(p)$
and $t^{p-1}\mathcal L_1\cong\mathcal O_{\Omega_0}(1)$.
Also $t^{p-1}\mathcal P^{d+n}\xrightarrow{\sim}E_1|_{\Omega_0}$
has constant rank $2$ on $\Omega_0$, with
$\det(E_1|_{\Omega_0})\cong\mathcal O_{\Omega_0}(-b')$
($0\le b'\le2(p-1)$).
\begin{itemize}
\item If $a_2=1$, then at every $u\in\Omega_0$,
$\ker(d_{1,u})=t A e_1\oplus t^{p-1}A e_2$, so the natural
map $t^{p-1}\mathcal P^{d+n}\to H^{d+n}(\mathcal P)\cong\mathcal O_{\Omega_0}$
is surjective with kernel $t^{p-1}\mathcal L_1\cong\mathcal O_{\Omega_0}(1)$,
giving $0\to\mathcal O_{\Omega_0}(1)\to E_1|_{\Omega_0}\to\mathcal O_{\Omega_0}\to0$.
Taking $\Lambda^2$ yields $\mathcal O_{\Omega_0}(1+b')\cong\mathcal O_{\Omega_0}$
in $\operatorname{Pic}(\Omega_0)=\mathbb Z/(D_n\mathbb Z)$,
forcing $D_n=p(n+1)/2\mid(1+b')\in[1,2p-1]$, impossible for
every odd $n\ge3$.
\item If $a_2=2$, let $V_2\subseteq K^h$ kill
$H^{d+n}(M_K,m_y)$ ($\operatorname{codim}V_2=s_2\le\lfloor2^2/4\rfloor=1$)
and $\Omega_2=\mathbb P(V_2)_K\setminus\{P_y|_{V_2}=0\}$.
At every $u\in\Omega_2$, $t$ kills $H^{d+n}(P_u)$ of
dimension $2$, forcing $\ker(d_{1,u})=A e_1\oplus t^{p-1}A e_2$
(the entire $t$-torsion of $P_u^{d+n}/t A e_1$). Since
every local section of $\mathcal L_1$ satisfies
$t\tilde e_1\in\operatorname{im}(d_0)$, its fibre at every
$u\in\Omega_2$ lies in $A e_1\oplus t^{p-1}A e_2=\ker(d_{1,u})$,
so reducedness of $\Omega_2$ yields $d_1(\mathcal L_1)=0$
globally. Hence $\mathcal L_1/t\mathcal L_1\cong\mathcal O_{\Omega_2}(p)$
embeds as a rank-$1$ subbundle of
$H^{d+n}(\mathcal P)\cong H^{d+n}\otimes\mathcal O_{\Omega_2}\cong\mathcal O_{\Omega_2}^{\oplus2}$,
yielding
\[
  0\longrightarrow\mathcal O_{\Omega_2}(p)
   \longrightarrow\mathcal O_{\Omega_2}^{\oplus2}
   \longrightarrow\mathcal O_{\Omega_2}(-p)\longrightarrow0.
\]
Taking $c_2$ gives $p^2 H^2=0$ in $\mathrm{CH}^2(\Omega_2)$.
Since $r-c-s_2\ge r-3\ge5$, Theorem~\ref{univ:fact}(b)
forces $D_n=p(n+1)/2\mid p^2$, i.e.\ $(n+1)/2\mid p$,
contradicting $n\ge3$ odd and $n\ne2p-1$.
\end{itemize}
If $r\ge\max(8,h-3)$ and $\operatorname{codim}_U\mathcal Z\ge2$,
then $\operatorname{codim}_U\mathcal Z\ge r$, and
Theorem~\ref{choice:main} gives $\dim_k M\ge2^h$.

\paragraph{Part (b).}
Let $c\le1$, $n\ge5$ odd ($n\ne2p-1$), and $r\ge8$, and let
$D_\alpha$ be any $kE$-equivariant direct summand of
$(M,m_z)$ (with $D_\alpha\otimes K$ carrying nonzero
homology). Writing $M$ for $D_\alpha$ to keep notation light,
Theorems~\ref{der:upper} and~\ref{det:obst}(a) give
$1\le a_1\le t_V\le b_{d+n}\le2$.
Theorem~\ref{univ:fact}(c) rules out $(a_1,t_V)=(1,1)$
($r-c\ge7\ge3$) and $(a_1,t_V)=(2,2)$ ($r-c-s\ge6\ge3$, as
$2<(n+1)/2$). Hence $a_1=1$ and $b_{d+n}=2$, with trivial
$E$-action on $H^d$.

Put $J=\{u\in\Omega_0:\beta_{d+n}(u)=2\}$ (closed in
$\Omega_0$). If $J=\Omega_0$, the exact proof of Part~(a)
rules out all $a_2\in\{0,1,2\}$. Thus $\beta_{d+n}(u)=1$
generically on $\Omega_0$, which forces
$a_2=\dim_K H^{d+n}\in\{0,1\}$.

Suppose $a_2=1$. If $J=\emptyset$, then
$\beta_{d+n}\equiv1$ on $\Omega_0$ yields
$\mathcal O_{\Omega_0}\cong H^{d+n}(\mathcal P)\cong\mathcal B_1\cong\mathcal B_0(1)\cong\mathcal O_{\Omega_0}(p)$,
forcing $D_n\mid p$, impossible for $n\ge3$. Suppose
$\emptyset\ne J\subsetneq\Omega_0$. Take a global locally
free $\mathcal A$-resolution $\mathcal P$ on $\Omega_0$
with $\mathcal P^{<d}=0$, $\operatorname{rank}_{\mathcal A}\mathcal P^d=1$,
and $d_0(\mathcal P^d)\subseteq t\mathcal P^{d+n}$. Because
$\Omega_0$ is affine and $H^{d+n}(\mathcal P)\cong\mathcal O_{\Omega_0}$,
there is a global cycle $z\in H^0(\Omega_0,\ker d_1)$ whose
class generates $H^{d+n}(\mathcal P)$ everywhere. Since
$t\cdot H^{d+n}(\mathcal P)=0$, $tz\in\operatorname{im}(d_0)(1)$;
reducing modulo $t\operatorname{im}(d_0)$ yields a global
section
$\sigma\in H^0(\Omega_0,(\operatorname{im} d_0/t\operatorname{im} d_0)(1))\cong H^0(\Omega_0,\mathcal B_0(1))=H^0(\Omega_0,\mathcal O_{\Omega_0}(p))$.
At $u\in\Omega_0\setminus J$, $\beta_{d+n}(u)=1$ and
$\mathcal P_u=P_u\oplus C'_u$ with $C'^d_u=0$ ($C'_u$
contractible), so $z_u=\lambda e_1+tw$ ($\lambda\ne0$) and
$\sigma(u)\ne0$. At $u\in J$, $\beta_{d+n}(u)=2$ and
$a_2=1$ force $z_u\in\ker d_{1,u}=t A e_1\oplus t^{p-1}A e_2\subseteq t P_u^{d+n}$,
so $t z_u\in t\operatorname{im}(d_{0,u})$ and $\sigma(u)=0$.
Thus $V(\sigma)=J$ set-theoretically, so $J$ is purely of
codimension $1$ in $\Omega_0$ with
$\sum_i m_i\deg(\overline J_i)\equiv p\pmod{D_n}$
($m_i\ge1$).

For every $u\in J$, we have $2=\beta_{d+n}(u)\le\dim X(u)^{p-1}M^{d+n}\le2$,
so $J$ is disjoint from $\{\dim X(u)^{p-1}M^{d+n}<2\}$
(giving $\det(E_1|_{J_i})\cong\mathcal O_{J_i}(-b')$ on
every component $J_i=\overline J_i\cap\Omega_0$), and
$X(u)^{p-1}M_{\kappa(u)}^{d+n}=t^{p-1}P_u^{d+n}$ is killed
by $m_y$ (by minimality of $P_u$), so the degree-$(p-1)$
matrix $m_y\circ X(u)^{p-1}|_{M^{d+n}}$ vanishes on $J$.
We claim that $m_y\circ X(u)^{p-1}|_{M^{d+n}}$ does not
vanish identically on $\Omega_0\setminus J$. Indeed, if it
did, then at every $u\in\Omega_0\setminus J$, decomposing
$(M\otimes\kappa(u),m_y)|_A=P_u\oplus C_u$ via
Lemma~\ref{rel:split} with $C_u$ acyclic gives
$t^{p-1}P_u^{d+n}=t^{p-1}A e_1=d_{0,u}(t^{p-2}A)\subseteq\operatorname{im}(m_y|_{P_u^d})$
(as $p\ge3$) and
$t^{p-1}C_u^{d+n}\subseteq\ker(m_y|_{C_u^{d+n}})=\operatorname{im}(m_y|_{C_u^d})$
(by acyclicity of $C_u$ at degree $d+n$), hence
$X(u)^{p-1}M_{\kappa(u)}^{d+n}\subseteq\operatorname{im}(m_y|_{M_{\kappa(u)}^d})$.
Because $\Omega_0\setminus J$ is Zariski dense in $\Omega_0$
and $\operatorname{im}(m_y|_{M_K^d})\subseteq M_K^{d+n}$ is
a fixed $K$-linear subspace independent of $u$, this
inclusion extends by Zariski closure to all of $\Omega_0$,
including every $u\in J$. Yet at any $u\in J\ne\emptyset$,
$t^{p-1}e_2\in t^{p-1}P_u^{d+n}\subseteq X(u)^{p-1}M_{\kappa(u)}^{d+n}$
represents a nonzero class in $H^{d+n}(M_{\kappa(u)},m_y)$
and therefore does not lie in $\operatorname{im}(m_y|_{M_{\kappa(u)}^d})$,
a contradiction. Thus $m_y\circ X(u)^{p-1}|_{M^{d+n}}\not\equiv0$
on $\Omega_0$, so every component $\overline J_i$ divides a
nonzero entry of this degree-$(p-1)$ matrix, giving
$1\le\deg(\overline J_i)\le p-1$ and $p\nmid\deg(\overline J_i)$.
Splitting $\mathcal P|_{J_i}$ on the reduced affine scheme
$J_i$ (where $\beta_{d+n}\equiv2$) yields
$0\to\mathcal O_{J_i}(1)\to E_1|_{J_i}\to\mathcal O_{J_i}\to0$,
so $\mathcal O_{J_i}(1+b')\cong\mathcal O_{J_i}$
($1\le1+b'\le2p-1$). By Chow localization on
$\overline J_i$ and proper pushforward along
$\overline J_i\hookrightarrow\mathbb P^{h-1}_K$,
$(1+b')\deg(\overline J_i)[H^2]$ lies in
$\operatorname{im}\big(\mathrm{CH}_{h-3}(\{P_y=0\})\to\mathrm{CH}^2(\mathbb P^{h-1}_K)\big)$,
so $D_n\mid(1+b')\deg(\overline J_i)$ by
Theorem~\ref{univ:fact}(b) ($r-c\ge7\ge5$). Since
$p\nmid\deg(\overline J_i)$, we get $p\mid(1+b')$, forcing
$1+b'=p$ and hence $(n+1)/2\mid\deg(\overline J_i)$ for
every $i$. Summing gives $(n+1)/2\mid p$ (and even at
$n=2p-1$, $p\mid\deg(\overline J_i)$ contradicts
$1\le\deg(\overline J_i)\le p-1$). Thus $a_2=1$ is
impossible for every odd $n\ge3$.

Therefore $a_2=0$, which forces $J=\emptyset$ (any
$u\in J$ has $t^{p-1}e_2\in\ker d_1\setminus\operatorname{im} d_0$,
giving $a_2\ge1$). Symmetrically at $D$.

Now check $D-d$: $D=d$ is impossible by
Proposition~\ref{two:adj}(a); $D=d+n$ contradicts $a_2=0$;
$D=d+2n$ is impossible by Proposition~\ref{two:adj}(b)
($m=2$ even); $D=d+3n$ forces $(n+1)/2\mid 1\cdot(3+1)/2=2$
by Theorem~\ref{univ:fact}(c), impossible for $n\ge5$. If
$D=d+4n$, then $H^{d+n}=H^{d+3n}=0$ forces $H^{d+2n}\ne0$
(else $m=4$ even) and $\beta_d=\beta_{d+n}=\beta_{d+3n}=\beta_{d+4n}=1$
everywhere on $\Omega_0$, with $\dim\operatorname{im}(d_1)=1$
and $\dim\operatorname{im}(d_2)=1$ (as $\ker(d_3)=t^{p-1}A$). At any $u\in\Omega_0$, by Theorem~\ref{der:upper} ($r-c\ge7>2$)
we have $\dim_K H^{d+2n}\le b_{d+2n}\le2$; hence
$\beta_{d+2n}(u)=2$ would give
$\dim_K H^{d+2n}=2p-2\ge4>2$, impossible, so
$\beta_{d+2n}(u)=1$ everywhere on $\Omega_0$. Then
$\dim_K H^{d+2n}=p-2$, impossible for $p\ge5$ ($p-2\ge3>2$), while for $p=3$ we obtain globally
on $\Omega_0$ that $\mathcal B_0\cong\mathcal O(2)$,
$\mathcal B_1\cong\mathcal O(3)$,
$\mathcal B_2\cong\mathcal O(5)$, and
$\mathcal O_{\Omega_0}\cong H^{d+2n}(\mathcal P)\cong t\mathcal P^{d+2n}/t^2\mathcal P^{d+2n}\cong\mathcal B_2(-1)\cong\mathcal O_{\Omega_0}(4)$,
contradicting $3\mid D_n\mid4$. Thus $D-d\ge5n$.

Finally, suppose every $U$-connected segment of $M$ has
length $\le5$ and $r\ge8$. For any irreducible component
$Z\subseteq\mathcal Z$ of codimension $c<r$, some
$U$-connected segment $D_\alpha$ of $M$ carries nonzero
homology of $(D_\alpha\otimes K,m_y)$, so $Z$ is an
irreducible component of $\mathcal Z(D_\alpha)$ as well.
Part~(a) rules out $2\le c<r$, while Part~(b) applied to
$D_\alpha$ forces $D-d\ge5n$ for $c\le1$, contradicting
$D-d\le4n$. Thus $\operatorname{codim}_U\mathcal Z\ge r\ge8$. Yet if
$\operatorname{codim}_U\mathcal Z\ge5$, then a $5$-dimensional
linear subspace $W\subseteq U$ disjoint from $\mathcal Z$
would make $M\ne0$ free over $\Lambda(W)$ (as in
Theorem~\ref{choice:main}), forcing $U^5\cdot M\ne0$, a
contradiction. Thus $\operatorname{codim}_U\mathcal Z\le4$,
giving $r\le7$.
\end{proof}

\section{Zero-intersection lemma and the unconditional width-\texorpdfstring{$4n$}{4n} bound}\label{width4:sec}

\begin{lemma}\label{zero:inter}
Let $k$ be an algebraically closed field, $r\ge2$,
$W\cong k^r$, and $m:W\to\operatorname{Hom}_k(V_0,V_1)$ a
$k$-linear map such that $m_z:V_0\hookrightarrow V_1$ is
injective for every $z\in W\setminus\{0\}$. Then for every
$k$-linear subspace $L\subseteq V_1$ of dimension $t<r$, we
have $m_z(V_0)\cap L=\{0\}$ for generic $z\in W$.
\end{lemma}

\begin{proof}
Suppose $k_1=\min_{[z]\in\mathbb P(W)}\dim(m_z(V_0)\cap L)\ge1$
($1\le k_1\le t<r$). Let $f:Y\to\mathbb P(W)=\mathbb P^{r-1}$
be the reduced closure of the graph of
$[z]\mapsto m_z^{-1}(L)\in\operatorname{Gr}(k_1,V_0)$, with
tautological rank-$k_1$ subbundle
$E\subseteq V_0\otimes\mathcal O_Y$. Because $m_z$ is
injective at every point of $\mathbb P^{r-1}$ and $Y$ is
reduced, $m$ restricts to an injective bundle map
$E\hookrightarrow L\otimes f^*\mathcal O(1)$ on $Y$.
Dualizing and twisting yields a surjection
$L^\vee\otimes\mathcal O_Y\twoheadrightarrow E^\vee(1)$,
hence a morphism (using Grothendieck's projective bundle
convention $\mathbb P(\mathcal E)=\operatorname{Proj}\operatorname{Sym}^\bullet\mathcal E$)
$\phi:\mathbb P(E^\vee(1))\to\mathbb P(L^\vee)=\mathbb P^{t-1}$
with $\mathcal O_{\mathbb P(E^\vee(1))}(1)=\phi^*\mathcal O_{\mathbb P^{t-1}}(1)$.

Set $N=t-k_1+1\le t\le r-1$. Restrict $Y$ to the strict
transform $Y_N\to\mathbb P^N$ over a general $N$-plane
$\mathbb P^N\subset\mathbb P^{r-1}$ meeting the isomorphism
locus of $f$, and set $P_N=\mathbb P(E^\vee|_{Y_N})$
($\dim P_N=N+k_1-1=t$). On $P_N$, let $\xi=c_1(\mathcal O_{\mathbb P(E^\vee(1))}(1))=c_1(\mathcal O_{\mathbb P(E^\vee)}(1))+f^*H_1$.
On one hand, $\xi^t=\phi^*(H_{\mathbb P^{t-1}}^t)=0$ in
$\mathrm{CH}_0(P_N)$. On the other hand,
$V_0^\vee\otimes\mathcal O_{Y_N}\twoheadrightarrow E^\vee|_{Y_N}$
embeds $P_N\hookrightarrow Y_N\times\mathbb P(V_0^\vee)$
and maps $P_N$ birationally onto an integral
$t$-dimensional subvariety
$Z\subseteq\mathbb P^N\times\mathbb P(V_0^\vee)$ whose
general fibre over $\mathbb P^N$ is a linear
$\mathbb P^{k_1-1}\subset\mathbb P(V_0^\vee)$. With
hyperplane classes $H_1,H_2$ on the two factors,
$\xi=H_1+H_2$ on $Z$, and every monomial
$\deg(H_1^j H_2^{t-j}\cap[Z])\ge0$, while for $j=N$ a
general point of $\mathbb P^N$ meets a general
$(k_1-1)$-codimensional plane in $\mathbb P(V_0^\vee)$ in
one point of its linear $\mathbb P^{k_1-1}$ fibre, giving
$\deg(H_1^N H_2^{k_1-1}\cap[Z])=1$. Thus
\[
  0=\deg(\xi^t\cap[P_N])
   =\sum_{j=0}^N\binom{t}{j}\deg(H_1^j H_2^{t-j}\cap[Z])
   \ge\binom{t}{N}\cdot1\ge1,
\]
a contradiction.
\end{proof}

\begin{theorem}\label{width:4n}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ ($n>0$
odd).
\begin{enumerate}
\item[(a)] \emph{(Second-from-end monotonicity.)}
Suppose $U\cdot M^{d-2n}=0$ and $b_{d-n}=0$. Put $q=b_d>0$,
$t=b_{d+n}$, and for general $u\in k^h$ put
$L=X(u)^{p-1}M^d$, $j=\dim_k IL$, $k_0=\dim_k L^E$. If
\[
  r\ >\ (q-j)t+\max\{q,\,(q-j)j+k_0\}
\]
(in particular whenever $1\le q\le b$ and $r>b^2$), then
$b_{d+n}\ge b_d$. Symmetrically, when $U\cdot M^{d+n}=0$
and $b_{d+n}=0$, the reversed inequality $b_{d-n}\ge b_d$
holds whenever
\[
  r\ >\ k_0\,b_{d-n}+\max\{q,\,k_0(q-k_0)+(q-j)\}
\]
(in particular whenever $1\le q\le b$ and $r>b^2$).
\item[(b)] \emph{(Individual length-$\le3$ segment
annihilation.)}
If $D_\alpha$ is any individual $U$-connected segment of
$M$ of length $\le3$ (in a space $X$ of arbitrary
dimension) and $r>b^2+b+1$ where $b=\max_{j\in D_\alpha}b_j$,
then $I^{p-1}D_\alpha=0$.
\item[(c)] \emph{(Length-$4$ structure and unconditional
width-$4n$ bound.)}
If $D_\alpha$ is any individual $U$-connected segment of
length $4$ ($d_0,d_0+n,d_0+2n,d_0+3n$) and $r>b^2+b+1$
($b=\max_{j\in D_\alpha}b_j\ge1$), then
$b_{d_0}=b_{d_0+3n}=0$ and $b_{d_0+n}=b_{d_0+2n}=:q$;
moreover, if $q>0$, then $q\ge(n+1)/2$. Consequently,
whenever $n\ge2b+1$ and $r>b^2+b+1$, every individual
length-$\le4$ segment with $\max_{j\in D_\alpha}b_j\le b$
satisfies $I^{p-1}D_\alpha=0$ (trivially if $b=0$); and
putting $b=\max_j b_j$, if every $U$-connected segment of
$M$ has length $\le4$ (in particular whenever $\dim X<4n$)
and $n\ge2b+1$, then $r\le b^2+b+1$ when $b\ge1$, and
$r\le3$ when $b=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
Because $U\cdot M^{d-2n}=0$, $D=(M,m_z)$ splits as
$D_{<d-n}\oplus D_{\ge d-n}$. For every $z\in U$ with
$P_z\not\equiv0$, choosing $u\in k^h$ with $P_z(u)\ne0$
makes $D_{\ge d-n}|_{k[X(u)]}$ perfect over $k[t]/(t^p)$
with $\beta_{d-n}\le b_{d-n}=0$; hence
$H^{d-n}(D_{\ge d-n},m_z)=0$, so $m_z:M^{d-n}\hookrightarrow M^d$
is injective for every $z\in U\setminus\ker(\pi\circ d_{n+1})$.

Suppose for contradiction that $t<q$. Fix a general
$u_0\in k^h$ of maximal norm ranks (and generic $j,k_0$),
and put $L=X(u_0)^{p-1}M^d$ ($\dim L=q$),
$W=\{z\in U:m_z L=0\}$, and $V=\{u\in k^h:X(u)L=0\}$. As in
the proof of Theorem~\ref{first:unif},
$c:=\operatorname{codim}_U W\le(q-j)t$ and
$s:=\operatorname{codim}_{k^h}V\le(q-j)j$. Because $\operatorname{codim}_U\ker(\pi\circ d_{n+1})\ge r$
(by Krull's height theorem), we have
$\dim W-\dim(W\cap\ker(\pi\circ d_{n+1}))\ge(\dim U-c)-(\dim U-r)=r-c$,
so $W$ contains a linear subspace $W'\subseteq W$ of
dimension $r'=r-c>q$ meeting $\ker(\pi\circ d_{n+1})$ only
at zero.
Applying Lemma~\ref{zero:inter} to
$m_z:M^{d-n}\hookrightarrow M^d$ on $W'$ and $L\subseteq M^d$
yields $m_z(M^{d-n})\cap L=\{0\}$ generically on $W'$,
hence at the generic letter $y\in W(K)$ ($K=k(W)$). Thus
$L_K\subseteq H^d(D_{\ge d-n}\otimes K,m_y)$. Since
$r>c+s+k_0$, the refined homology bound in
the proof of Theorem~\ref{first:unif} forces
$H^d(D_{\ge d-n}\otimes K,m_y)=L_K$. Choosing $u\in V_K$
with $P_y(u)\ne0$ (possible as $r-c>s$), the minimal
$A$-model $P$ of $(D_{\ge d-n}\otimes K,m_y)|_A$ has
$P^{<d}=0$ (as $b_{d-n}=0$), $\beta_d=q$, and
$\ker(d_P^d)=t^{p-1}P^d$ of dimension $q<pq$, forcing
$t=b_{d+n}\ge\beta_{d+n}\ge q$, a contradiction. When
$1\le q\le b$ and $0\le t\le q-1\le b-1$, we have
$0\le j\le b-1$ and $j(j-1)\ge0$, so
$(q-j)(t+j)+k_0\le(b-j)(b-1+j)+b=b^2-j(j-1)\le b^2$ and
$(q-j)t+q\le b(b-1)+b=b^2$. The reversed statement follows by applying the forward
proof to $(D_{\le d+n})^*$ via Remark~\ref{der:dual}, which
replaces $t=b_{d+n}$ by $b_{d-n}$ and $L$ by
$L^*=X(u)^{p-1}(M^d)^*$ with $j^*=\dim_k IL^*=q-k_0$ and
$k_0^*=\dim_k(L^*)^E=q-j$ (while $r>b^2$ is symmetric).

\paragraph{Part (b).}
For a length-$1$ or length-$2$ segment,
Theorem~\ref{first:unif} directly forces every $b_j=0$ when
$r>b^2+b+1$. For a length-$3$ segment $d_0,d_0+n,d_0+2n$,
Theorem~\ref{first:unif} forces $b_{d_0}=b_{d_0+2n}=0$, and
Part~(a) ($r>b^2+b+1>b^2$) then forces
$0=b_{d_0+2n}\ge b_{d_0+n}$, so $I^{p-1}D_\alpha=0$.

\paragraph{Part (c).}
On a length-$4$ segment $d_0,d_0+n,d_0+2n,d_0+3n$ with
$r>b^2+b+1$, Theorem~\ref{first:unif} forces
$b_{d_0}=b_{d_0+3n}=0$, and Part~(a) in both directions
forces $b_{d_0+n}=b_{d_0+2n}=:q$. Suppose $q>0$. Define
$L=X(u_0)^{p-1}M^{d_0+n}$, $W=\{z\in U:m_z L=0\}$
($c\le(q-j)q$), and $V=\{u\in k^h:X(u)L=0\}$
($s\le(q-j)j$). Because $c+s+k_0\le(q-j)(q+j)+q\le b^2+b<r$
and $c+q\le b^2+b<r$, Lemma~\ref{zero:inter} and the
refined homology bound give
$H^{d_0+n}(D_\alpha\otimes K,m_y)=L_K$ ($K=k(W)$), where
$D_\alpha$ is a $kE$-equivariant direct summand of $(M,m_z)$
(since $U=(M^n)^E$) with least nonzero homology degree
$d_0+n$. Thus $a=\dim_K H^{d_0+n}=q$, forcing
$q=a\le t_V\le b_{d_0+2n}=q$, i.e.\ $t_V=a=q$. Moreover
$c+s\le q^2-j^2\le b^2$, so
$r-c-s\ge(b^2+b+2)-b^2=b+2\ge3$. By
Theorem~\ref{univ:fact}(c), $q\ge(n+1)/2$.

If $n\ge2b+1$, then $(n+1)/2\ge b+1>q$, forcing $q=0$ and
hence $I^{p-1}D_\alpha=0$. If every $U$-connected segment of $M$ has length $\le4$ and
$n\ge2b+1$ (with $b=\max_j b_j$), then either $b=0$ (so
$I^{p-1}M=0$ automatically) or $b\ge1$ and $r>b^2+b+1$
forces $I^{p-1}M=0$. In either case, Theorem~\ref{der:family}(c)
gives $\operatorname{codim}_U\mathcal Z\ge r$ (since
$\mathcal Z\subseteq\ker(\pi\circ d_{n+1})$), yet
$U^4\cdot M=0$ implies $\operatorname{codim}_U\mathcal Z\le3$
(since a $4$-dimensional subspace disjoint from $\mathcal Z$
would make $M\ne0$ free over its exterior algebra), yielding
$r\le b^2+b+1$ when $b\ge1$ and $r\le3$ when $b=0$.
\end{proof}

\section{The \texorpdfstring{$k$}{k}-step exactness obstruction and sharp depth-\texorpdfstring{$k$}{k} single-block jump}\label{depthk:sec}

\begin{proposition}\label{kstep:obst}
Let $k_0$ be an algebraically closed field, $r'\ge2$, and
$1\le k\le r'-1$. Suppose
\[
  0\longrightarrow V_0\otimes\mathcal O(-k+1)
   \xrightarrow{m_z}V_1\otimes\mathcal O(-k+2)
   \xrightarrow{m_z}\cdots
   \xrightarrow{m_z}V_{k-1}\otimes\mathcal O
   \xrightarrow{m_z}V_k\otimes\mathcal O(1)
\]
is an exact sequence of linear maps on $\mathbb P^{r'-1}$
such that
$Q=\operatorname{coker}(V_{k-2}\otimes\mathcal O(-1)\to V_{k-1}\otimes\mathcal O)$
(or $Q=V_0\otimes\mathcal O$ when $k=1$) is a vector
subbundle of $V_k\otimes\mathcal O(1)$ (injective on every
fibre of $\mathbb P^{r'-1}$). Then no nonzero constant
vector $v_0\in V_k\setminus\{0\}$ lies in $m_z(V_{k-1})$
for generic $z\in\mathbb P^{r'-1}$.
\end{proposition}

\begin{proof}
Suppose $v_0\in V_k\setminus\{0\}$ lies in $m_z(V_{k-1})$
for generic $z\in\mathbb P^{r'-1}$. Let
$\mathcal K=\ker\big(Q\to(V_k/k_0 v_0)\otimes\mathcal O(1)\big)$.
Then $\mathcal K$ is a nonzero saturated subsheaf of $Q$
injecting into $(k_0 v_0)\otimes\mathcal O(1)\cong\mathcal O(1)$,
hence a reflexive sheaf of rank $1$ on smooth
$\mathbb P^{r'-1}$, so $\mathcal K\cong\mathcal O(a)$ for
some integer $a\le1$.

If $a=1$, then $\mathcal O(1)=\mathcal K\hookrightarrow Q$
gives $H^0(\mathbb P^{r'-1},Q(-1))\ne0$. Twisting the exact
sequence by $-1$ gives
$0\to V_0\otimes\mathcal O(-k)\to\cdots\to V_{k-1}\otimes\mathcal O(-1)\to Q(-1)\to0$.
Splitting into $k-1$ short exact sequences and using
$H^0(\mathbb P^{r'-1},\mathcal O(-1))=0$ together with
$H^i(\mathbb P^{r'-1},\mathcal O(m))=0$ for all
$1\le i\le r'-2$ and all $m\in\mathbb Z$ yields
$H^0(\mathbb P^{r'-1},Q(-1))\hookrightarrow V_0\otimes H^{k-1}(\mathbb P^{r'-1},\mathcal O(-k))=0$
(since $k-1\le r'-2$), a contradiction.

If $a\le0$, then $\mathcal O(a)\hookrightarrow\mathcal O(1)$
vanishes along a nonempty hypersurface $H\subset\mathbb P^{r'-1}$
of codimension $1$. Because $Q/\mathcal K$ is torsion-free
on smooth $\mathbb P^{r'-1}$, it is locally free outside
codimension $\ge2$, so $\mathcal K\hookrightarrow Q$ is a
bundle injection at the generic point of $H$. Since
$Q\hookrightarrow V_k\otimes\mathcal O(1)$ is injective on
every fibre, the composite
$\mathcal K\hookrightarrow V_k\otimes\mathcal O(1)$ is
nonzero on the fibre at the generic point of $H$,
contradicting its vanishing on $H$.
\end{proof}

\begin{theorem}\label{depth:k}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ ($n\ge1$
odd). Suppose $U\cdot M^{d_0-n}=0$,
$b_{d_0}=b_{d_0+n}=\cdots=b_{d_0+(k-1)n}=0$, and
$b_{d_0+kn}=1$ ($k\ge1$).
\begin{enumerate}
\item[(a)] If $r>k$, then $b_{d_0+(k+1)n}\ge1$ (for every
odd $n\ge1$).
\item[(b)] If $n\ge3$ is odd and $r>k+1$, then
$b_{d_0+(k+1)n}\ge2$.
\item[(c)] Consequently, if $n\ge3$ is odd, $r\ge3$, and
$D_\alpha$ is any individual $U$-connected segment of $M$
of length $\le2r-1$ with $b_j\le1$ for all $j\in D_\alpha$,
then $I^{p-1}D_\alpha=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $U\cdot M^{d_0-n}=0$, $D$ splits as
$D_{<d_0}\oplus D_{\ge d_0}$. For every $z\in U$ with
$P_z\not\equiv0$, choosing $u\in k^h$ with $P_z(u)\ne0$
makes $D_{\ge d_0}|_{k[X(u)]}$ perfect with
$\beta_{d_0}=\cdots=\beta_{d_0+(k-1)n}=0$, so the sequence
$0\to M^{d_0}\xrightarrow{m_z}\cdots\xrightarrow{m_z}M^{d_0+kn}$
is exact at every $z\in U\setminus\ker(\pi\circ d_{n+1})$.
By induction on the degree, every differential $m_z$ up to
degree $d_0+(k-1)n$ has constant rank on
$U\setminus\ker(\pi\circ d_{n+1})$, so the cokernel $Q$
injects as a vector subbundle into $M^{d_0+kn}\otimes\mathcal O(1)$
on $\mathbb P(W')$ for any linear subspace $W'\subseteq U$
meeting $\ker(\pi\circ d_{n+1})$ only at zero. Fix a
general $u_0\in k^h$ with
$X(u_0)^{p-1}M^{d_0+kn}=k v_0$ ($v_0\ne0$).

\paragraph{Part (a).}
Suppose $b_{d_0+(k+1)n}=0$ and $r>k$. Since $m_z$ commutes
with $X(u_0)^{p-1}$ ($z\in U=(M^n)^E$), we have
$m_z(v_0)\in X(u_0)^{p-1}M^{d_0+(k+1)n}=0$ for all $z\in U$.
Choose $W'\subseteq U$ of dimension
$r'=r\ge k+1$ meeting $\ker(\pi\circ d_{n+1})$ only at
zero. By Proposition~\ref{kstep:obst},
$v_0\notin m_z(M^{d_0+(k-1)n})$ generically on $W'$, hence
at the generic letter $y\in U(k(U))$, giving
$H^{d_0+kn}(D_{\ge d_0}\otimes k(U),m_y)\ne0$. Since
$r\ge k+1\ge2>1=\lfloor(1+1)^2/4\rfloor$,
Theorem~\ref{der:upper} gives
$1\le\dim H^{d_0+kn}\le\min\{1,0\}=0$, a contradiction.

\paragraph{Part (b).}
By Part~(a), $b_{d_0+(k+1)n}\ge1$. Suppose
$b_{d_0+(k+1)n}=1$, $n\ge3$ odd, and $r>k+1$. Then
$W=\{z\in U:m_z(v_0)=0\}$ is a linear subspace of
codimension $c\le1$ in $U$, containing a subspace
$W'\subseteq W$ of dimension $r'=r-c\ge k+1$ meeting
$\ker(\pi\circ d_{n+1})$ only at zero. By
Proposition~\ref{kstep:obst}, $v_0$ represents a nonzero
class in $H^{d_0+kn}(D_{\ge d_0}\otimes K,m_y)$
($K=k(W)$), where $d_0+kn$ is the least nonzero homology
degree. Since $r-c\ge k+1\ge2$, Theorem~\ref{der:upper} gives
$a=\dim_K H^{d_0+kn}=1=t_V=b_{d_0+(k+1)n}$, with trivial
$E$-action on $H^{d_0+kn}$ ($s=0$) and linear $W$, so
Theorem~\ref{det:obst}(a) gives $1=t_V\ge(n+1)/2\ge2$, a
contradiction.

\paragraph{Part (c).}
Suppose $D_\alpha$ has length $L\le2r-1$ with $b_j\le1$ for
all $j\in D_\alpha$ ($n\ge3$ odd, $r\ge3$), and suppose
some $b_j=1$. Let $k_L,k_R\ge0$ be the least indices from
the left and right of $D_\alpha$ with $b=1$. For $k_L=0$, letting $b_{d_0+n}$ denote the norm rank inside
$D_\alpha$ (which is $0$ when $L=1$), if $b_{d_0+n}=0$ then
Theorem~\ref{first:unif} gives $r\le1$,
while if $b_{d_0+n}=1$ then $W=\{z:m_z v_0=0\}$ ($c\le1$,
$r-c\ge2$) gives $a=t=1$ and $1\ge(n+1)/2\ge2$, impossible.
For $1\le k_L\le r-2$, Part~(b) forces
$b_{d_0+(k_L+1)n}\ge2$, impossible. Thus $k_L\ge r-1$, and
symmetrically $k_R\ge r-1$ by Remark~\ref{der:dual}. Since
$k_L+k_R+1\le L\le2r-1$, we must have $k_L=k_R=r-1$ and
$L=2r-1$, meaning $d_0+(r-1)n$ is the unique degree with
$b_j=1$ and $b_{d_0+rn}=0$; yet Part~(a) with $k=r-1$
($r>r-1$) forces $b_{d_0+rn}\ge1$, a contradiction.
\end{proof}

\begin{remark}
In Section~\ref{sharp:sec}, the spliced Koszul complex
$D_{\mathrm{Kos}}(r)$ has length $2r+1$ with $b_r=1$ and
$b_j=0$ for all $j\ne r$, showing that $r>k$ in
Theorem~\ref{depth:k}(a) is sharp to the exact integer
$k=r$.
\end{remark}

\section{Steenrod--Kudo transgression persistence and Serre's height formula}\label{steenrod:sec}

We next record two short, unconditional results valid
without Borel vanishing, trivial action, or dimension
bounds. In the mod-$p$ Serre spectral sequence of the Borel
fibration $X\hookrightarrow X_E\xrightarrow{p}BE$, write
$U_i\subseteq H^{2i-1}(X;\mathbb F_p)^E$ for the space of
transgressive classes in degree $2i-1$ and
$K_{2i}=\ker\big(H^{2i}(BE;\mathbb F_p)\to E_{2i}^{2i,0}\big)$
for the subgroup hit by differentials $d_2,\ldots,d_{2i-1}$.

\begin{theorem}\label{steenrod:serre}
Let $p$ be an odd prime and $X$ any connected nonempty
finite free $E$-CW complex ($E=(\mathbb Z/p)^h$).
\begin{enumerate}
\item[(a)] \emph{(Steenrod--Kudo transgression persistence.)}
For every $i\ge1$, $k\ge0$, and $y\in U_i$ whose
transgression
$d_{2i}(y)\in E_{2i}^{2i,0}=H^{2i}(BE;\mathbb F_p)/K_{2i}$
is represented by $F_y\in H^{2i}(BE;\mathbb F_p)$, the class
$\mathcal P^k(y)$ lies in $U_{i+k(p-1)}$ with
\[
  d_{2i+2k(p-1)}\big(\mathcal P^k(y)\big)
    \ \equiv\ \mathcal P^k(F_y)
    \pmod{K_{2i+2k(p-1)}}.
\]
In particular, whenever $\mathcal P^k(F_y)\notin K_{2i+2k(p-1)}$,
one has $\mathcal P^k(y)\ne0$ in
$H^{2i-1+2k(p-1)}(X;\mathbb F_p)^E$.
\item[(b)] \emph{(Elementary Serre height formula.)}
For any proper homogeneous $\mathcal A_p$-invariant ideal
$I\subsetneq\mathbb F_p[t_1,\ldots,t_h]$ (with
$\mathcal P^1(t_i)=t_i^p$ and $\mathcal P^k(t_i)=0$ for
$k\ge2$),
\[
  \operatorname{ht}(I)
    =h-\max\big\{\dim_{\mathbb F_p}(L):
      L\subseteq\mathbb F_p^h\text{ linear},\
      f|_{L\otimes_{\mathbb F_p}\overline{\mathbb F}_p}\equiv0\ \forall f\in I\big\}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
Consider the Borel fibration $X\hookrightarrow X_E\xrightarrow{p}BE$
with basepoint $*\in BE$ ($p^{-1}(*)=X$), inducing
$p^*:H^{2i}(BE,*;\mathbb F_p)\to H^{2i}(X_E,X;\mathbb F_p)$
and connecting homomorphism
$\delta:H^{2i-1}(X;\mathbb F_p)\to H^{2i}(X_E,X;\mathbb F_p)$.
By Serre's characterization of the transgression,
$y\in H^{2i-1}(X;\mathbb F_p)$ is transgressive with
transgression represented by $F_y\in H^{2i}(BE,*;\mathbb F_p)$
precisely when $\delta(y)=p^*(F_y)$ in
$H^{2i}(X_E,X;\mathbb F_p)$. Because the reduced Steenrod
power $\mathcal P^k$ commutes with $\delta$, $p^*$, and
the $E$-action, $\mathcal P^k(y)$ is $E$-invariant and
satisfies
$\delta(\mathcal P^k y)=\mathcal P^k(\delta y)=\mathcal P^k(p^* F_y)=p^*(\mathcal P^k F_y)$,
hence is transgressive with transgression represented by
$\mathcal P^k(F_y)$ modulo $K_{2i+2k(p-1)}$.

\paragraph{Part (b).}
Let $d_{\max}$ be the maximum on the right-hand side. Every
linear $L\subseteq\mathbb F_p^h$ on which $I$ vanishes
gives a $d_{\max}$-dimensional linear subspace of
$V(I)\subseteq\overline{\mathbb F}_p^h$, so
$\operatorname{ht}(I)\le h-d_{\max}$. Conversely, let $\mathfrak p$ be a minimal prime of
$I\cdot\overline{\mathbb F}_p[t_1,\ldots,t_h]$ with
$\operatorname{ht}(\mathfrak p)=\operatorname{ht}(I)$. The
$\overline{\mathbb F}_p$-linearly extended total Steenrod
power $\mathcal P_u=\sum_{k\ge0}u^k\mathcal P^k$
is a ring homomorphism
$\overline{\mathbb F}_p[t_1,\ldots,t_h]\to\overline{\mathbb F}_p[t_1,\ldots,t_h][u]$
sending $t_i\mapsto t_i+u t_i^p$ that carries $I$ into
$I\cdot\overline{\mathbb F}_p[t_1,\ldots,t_h][u]\subseteq\mathfrak p[u]$.
Evaluating at $u=0$ shows
$I\cdot\overline{\mathbb F}_p[t_1,\ldots,t_h]\subseteq\mathcal P_u^{-1}(\mathfrak p[u])\subseteq\mathfrak p$;
by minimality of $\mathfrak p$, we obtain
$\mathcal P_u(\mathfrak p)\subseteq\mathfrak p[u]$. Thus
for every $y\in V(\mathfrak p)\subseteq\overline{\mathbb F}_p^h$
and every $u\in\overline{\mathbb F}_p$, we have
$y+u y^{(p)}\in V(\mathfrak p)$, where
$y^{(p)}=(y_1^p,\ldots,y_h^p)$. Given any $x\in V(\mathfrak p)$,
any $m\ge1$, and any $c_1,\ldots,c_m\in\overline{\mathbb F}_p$
with $c_m\ne0$, the separable additive polynomial
$P(T)=T+c_1 T^p+\cdots+c_m T^{p^m}$ has a nonzero root
$\alpha_1\in\overline{\mathbb F}_p$; setting
$u_1=-\alpha_1^{1-p}$ factors $P(T)=Q(T+u_1 T^p)$, and by
induction on $m$ we write
$P(T)=(1+u_m F)\cdots(1+u_1 F)(T)$ with $F(S)=S^p$.
Iterating $y\mapsto y+u_j y^{(p)}$ ($j=1,\ldots,m$) from
$x$ gives $x+\sum_{k=1}^m c_k x^{(p^k)}\in V(\mathfrak p)$;
since $V(\mathfrak p)$ is a Zariski-closed cone, scaling
and taking Zariski closures (with $m=\dim W_x-1$ when
$\dim W_x\ge2$, and directly by the cone property when
$\dim W_x\le1$) show that $V(\mathfrak p)$ contains
$W_x=\operatorname{span}_{\overline{\mathbb F}_p}\{x,x^{(p)},x^{(p^2)},\ldots\}$.
Because $W_x$ is Frobenius-invariant, it is defined over
$\mathbb F_p$, so
$W_x=L_x\otimes_{\mathbb F_p}\overline{\mathbb F}_p$ for an
$\mathbb F_p$-linear subspace $L_x\subseteq\mathbb F_p^h$
on which $I$ vanishes. Since $V(\mathfrak p)=\bigcup_{x\in V(\mathfrak p)}W_x$
is a finite union of linear subspaces (as $\mathbb F_p^h$
has only finitely many subspaces) and $V(\mathfrak p)$ is
irreducible, $V(\mathfrak p)=L\otimes\overline{\mathbb F}_p$
for a single $L\subseteq\mathbb F_p^h$, giving
$h-\operatorname{ht}(I)=\dim V(\mathfrak p)=\dim_{\mathbb F_p}(L)\le d_{\max}$.
\end{proof}

\section{Projective-subvariety span-height and high-codimension smoothness}\label{smooth:sec}

We next extend \cite[Lemma~10.1]{Goel26OddP} from projective
space to arbitrary irreducible projective subvarieties.

\begin{lemma}\label{proj:span}
Let $k_0$ be any field, $W\subseteq\mathbb P^{h-1}_{k_0}$ a
nonempty irreducible closed subvariety with affine cone
$\widehat W\subseteq\mathbb A^h_{k_0}$, and
$F=(F_1,\ldots,F_N)$ a row of homogeneous forms of common
positive degree $D$ in $k_0[u_1,\ldots,u_h]$. Suppose that
the restriction $F|_{\widehat W}$ lies in the
$k_0(\widehat W)$-span of $m\ge0$ rows $A_1,\ldots,A_m$ of
polynomials in $k_0[u_1,\ldots,u_h]$ of degrees strictly
less than $D$. If $\dim W\ge m$, then
$W\cap V(F_1,\ldots,F_N)$ is nonempty and satisfies
\[
  \dim\big(W\cap V(F_1,\ldots,F_N)\big)\ge\dim W-m.
\]
\end{lemma}

\begin{proof}
If $m=0$, then $F|_{\widehat W}=0$, so
$W\subseteq V(F_1,\ldots,F_N)$ and the conclusion is
immediate. Assume $m\ge1$ and $\dim W\ge m$. Write
$F_j(u)=\sum_{\alpha=1}^m a_\alpha(u) A_{\alpha,j}(u)$ in
$k_0(\widehat W)$ ($1\le j\le N$) with
$a_\alpha(u)\in k_0(\widehat W)$ and
$\deg(A_{\alpha,j})<D$. Set
$L=k_0(a_1(u),\ldots,a_m(u))\subseteq k_0(\widehat W)$.
Since $\operatorname{trdeg}_{k_0}k_0(\widehat W)=\dim\widehat W=\dim W+1$
and $\operatorname{trdeg}_{k_0}L\le m$, we have
\[
  d':=\operatorname{trdeg}_L k_0(\widehat W)\ge\dim W+1-m\ge1.
\]
Let $\widehat W_L=\widehat W\times_{k_0}L\subseteq\mathbb A^h_L$
in coordinates $v=(v_1,\ldots,v_h)$, and let
$T\subseteq\widehat W_L$ be the Zariski closure over $L$ of
the $k_0(\widehat W)$-point $v=u\in\widehat W_L(k_0(\widehat W))$.
Then $T$ is an integral closed subscheme of $\widehat W_L$
of dimension $\dim_L T=d'\ge1$, and each polynomial
$G_j(v):=F_j(v)-\sum_{\alpha=1}^m a_\alpha(u)A_{\alpha,j}(v)\in L[v_1,\ldots,v_h]$
vanishes at $v=u$, hence identically on $T$.

Embed $\mathbb A^h_L\hookrightarrow\mathbb P^h_L$ with
homogeneous coordinates $[v_0:v_1:\cdots:v_h]$ and
hyperplane at infinity $H_\infty=\{v_0=0\}\cong\mathbb P^{h-1}_L$,
and let $\overline T\subseteq\mathbb P^h_L$ be the
projective closure of $T$. Because $T\subseteq\mathbb A^h_L$
is affine of dimension $d'\ge1$, $\overline T\cap H_\infty$
is nonempty and every irreducible component has dimension
$d'-1\ge\dim W-m$. Every homogeneous defining equation of
$W$ in $k_0[v_1,\ldots,v_h]$ vanishes on $\widehat W_L$,
hence on $\overline T$, so
$\overline T\cap H_\infty\subseteq W_L$. Moreover, since
$a_\alpha(u)\in L$ are scalars and $\deg(A_{\alpha,j})<D$,
the degree-$D$ homogenization of $G_j(v)$ restricts on
$H_\infty=\{v_0=0\}$ to $F_j(v_1,\ldots,v_h)$. Therefore
$\overline T\cap H_\infty\subseteq W_L\cap V(F_1,\ldots,F_N)_L$,
giving $\dim_L(W_L\cap V(F_1,\ldots,F_N)_L)\ge\dim W-m$.
Since dimension is invariant under the field extension
$k_0\hookrightarrow L$, the lemma follows.
\end{proof}

Now return to $k=\overline{\mathbb F}_p$ ($p$ odd). Let
$F_1,\ldots,F_N\in k[u_1,\ldots,u_h]_{d_0}$ ($d_0\ge1$) be
homogeneous forms generating an ideal of height $r\ge1$ in
$k[u_1,\ldots,u_h]$. For any reduced irreducible closed
subvariety $Z\subseteq\mathbb A^N_k$ of codimension $c$
with coordinate functions $t_1,\ldots,t_N\in k[Z]$,
function field $K=k(Z)$, and $L_0=K^{1/p}$, put
\[
  Q_y(u)=\sum_{i=1}^N t_i^{1/p} F_i(u)\in L_0[u_1,\ldots,u_h]_{d_0},
  \qquad
  P_y(u)=Q_y(u)^p=\sum_{i=1}^N t_i F_i(u)^p\in K[u_1,\ldots,u_h]_{pd_0}.
\]

\begin{theorem}\label{sing:codim}
Assume $p\nmid d_0$ and $r-c\ge1$. Then $Q_y\not\equiv0$,
and the singular locus of the projective hypersurface
$X_0=\{Q_y=0\}\subset\mathbb P^{h-1}_{\overline{L}_0}$
satisfies
\[
  \operatorname{codim}_{\mathbb P^{h-1}_{\overline{L}_0}}\!\big(\operatorname{Sing}(X_0)\big)\ge r-c
\]
(meaning $\operatorname{Sing}(X_0)=\emptyset$ when
$r-c=h$). More generally, for any $k$-linear subspace
$V_0\subseteq k^h$ of codimension $s$ with $r-c-s\ge1$,
\[
  \operatorname{codim}_{\mathbb P(V_0)_{\overline{L}_0}}\!\big(\operatorname{Sing}(\{Q_y|_{V_0}=0\})\big)\ge r-c-s.
\]
\end{theorem}

\begin{proof}
The second statement follows from the first by restricting
$F_1,\ldots,F_N$ to $V_0$, where Krull's height theorem and
catenarity give $\operatorname{ht}(F_1|_{V_0},\ldots,F_N|_{V_0})\ge r-s$.
We therefore prove the first statement.

Let $J_F(u)=\big(\partial F_i/\partial u_\ell\big)_{1\le i\le N,\,1\le\ell\le h}$
be the $N\times h$ Jacobian matrix over $k[u_1,\ldots,u_h]$.
For each integer $k_0\ge0$, set
\[
  S_{k_0}=\{u\in\mathbb P^{h-1}_k:\operatorname{rank}J_F(u)\le k_0\},
\]
a closed subscheme of $\mathbb P^{h-1}_k$ (with
$S_{-1}:=\emptyset$). We claim that
\begin{equation}\label{jac:strat}
  \dim S_{k_0}\le h-1-r+k_0\qquad\text{for every }k_0\ge0.
\end{equation}
Let $W\subseteq S_{k_0}$ be any irreducible component. On
the affine cone $\widehat W$, the matrix $J_F|_{\widehat W}$
has rank at most $k_0$ over $k(\widehat W)$. Because
$p\nmid d_0$, Euler's identity
\[
  F_i(u)=d_0^{-1}\sum_{\ell=1}^h u_\ell\,\frac{\partial F_i}{\partial u_\ell}(u)
  \qquad(1\le i\le N)
\]
shows that the row $F|_{\widehat W}$ lies in the
$k(\widehat W)$-span of at most $k_0$ columns of
$J_F|_{\widehat W}$, each of degree $d_0-1<d_0$. Note that
$\dim V(F_1,\ldots,F_N)=h-1-r$ in $\mathbb P^{h-1}_k$
(taking $\dim\emptyset=-1$ when $r=h$). If $\dim W\ge k_0$,
Lemma~\ref{proj:span} yields
$h-1-r\ge\dim(W\cap V(F_1,\ldots,F_N))\ge\dim W-k_0$, so
$\dim W\le h-1-r+k_0$. If $\dim W<k_0$, then since
$r=\operatorname{ht}(F_1,\ldots,F_N)\le h$, we already have
$\dim W\le k_0-1\le h-1-r+k_0$. This proves \eqref{jac:strat}.

Next, let $Z^{(1/p)}\subseteq\mathbb A^N_k$ be the
Frobenius-twisted subvariety defined in coordinates
$s=(s_1,\ldots,s_N)$ by the polynomials $g^{(1/p)}(s)$
obtained by taking $p$-th roots of the coefficients of
every $g\in I(Z)\subset k[t_1,\ldots,t_N]$. Because
$k=\overline{\mathbb F}_p$ is algebraically closed,
$a\mapsto a^{1/p}$, $t_i\mapsto s_i$ induces a ring
isomorphism $k[Z]\xrightarrow{\sim}k[Z^{(1/p)}]$, so
$Z^{(1/p)}$ is reduced and irreducible of dimension
$\dim Z^{(1/p)}=\dim Z=N-c$, with function field
$k(Z^{(1/p)})=L_0=K^{1/p}$ and generic point
$(t_1^{1/p},\ldots,t_N^{1/p})$. In particular, the linear
subspace $\{s\in\mathbb A^N_k:\sum_i s_i F_i\equiv0\}$ has
codimension $\dim_k\operatorname{span}_k(F_1,\ldots,F_N)\ge r>c$,
so it cannot contain $Z^{(1/p)}$, whence $Q_y\not\equiv0$.

Consider the closed incidence subscheme
\[
  \Sigma=\Big\{(u,s)\in\mathbb P^{h-1}_k\times Z^{(1/p)}:
    \sum_{i=1}^N s_i\,\frac{\partial F_i}{\partial u_\ell}(u)=0
    \text{ for all }1\le\ell\le h\Big\}.
\]
For any $(u,s)\in\mathbb P^{h-1}_k\times Z^{(1/p)}$,
Euler's identity ($p\nmid d_0$) implies that
$\nabla_u Q_s(u)=0$ forces $Q_s(u)=0$, where
$Q_s(u)=\sum_{i=1}^N s_i F_i(u)$. Hence the generic fibre
of the projection $\pi_2:\Sigma\to Z^{(1/p)}$, base-changed
to $\overline{L}_0$, is precisely $\operatorname{Sing}(X_0)$.

Decompose $\mathbb P^{h-1}_k$ into the locally closed
strata $S_{k_0}^\circ:=S_{k_0}\setminus S_{k_0-1}$ for
$0\le k_0\le\min(N,h)$. Over every point $u\in S_{k_0}^\circ$,
the fibre of $\Sigma\to\mathbb P^{h-1}_k$ is the
intersection of $Z^{(1/p)}$ with the linear subspace
$\{s\in\mathbb A^N_k:s\cdot J_F(u)=0\}$ of codimension
$k_0$ in $\mathbb A^N_k$, so its dimension is at most
$\min(N-c,N-k_0)$. Using \eqref{jac:strat}:
\begin{itemize}
\item if $k_0\ge c$, then
$\dim\big(\Sigma\cap(S_{k_0}^\circ\times Z^{(1/p)})\big)\le(h-1-r+k_0)+(N-k_0)=(N-c)+(h-1)-(r-c)$;
\item if $k_0<c$, then
$\dim\big(\Sigma\cap(S_{k_0}^\circ\times Z^{(1/p)})\big)\le(h-1-r+k_0)+(N-c)<(N-c)+(h-1)-(r-c)$.
\end{itemize}
Taking the union over all $k_0$ gives
$\dim\Sigma\le(N-c)+(h-1)-(r-c)$. Since
$\dim Z^{(1/p)}=N-c$, the fibre dimension theorem applied
to $\pi_2:\Sigma\to Z^{(1/p)}$ shows that the generic fibre
$\Sigma_\eta$ (and hence its base change
$\operatorname{Sing}(X_0)$ over $\overline{L}_0$) has
dimension at most $(h-1)-(r-c)$ (and is empty if $r-c=h$).
\end{proof}

\begin{remark}\label{pdiv:sharp}
The arithmetic hypothesis $p\nmid d_0$ in
Theorem~\ref{sing:codim} is strictly necessary. Indeed, for
$d_0=p$ and any $r\ge2$, consider the $r$ homogeneous forms
$F_i(x_1,y_1,\ldots,y_r,z_1,\ldots,z_r)=y_i^p+x_1^{p-1}z_i$
($1\le i\le r$) in $h=2r+1$ variables. On $\{x_1=0\}$ their
common zero locus is $\{x_1=y_1=\cdots=y_r=0\}$, so
$\operatorname{ht}(F_1,\ldots,F_r)=r$. Yet for $Z=\mathbb A^r_k$
($c=0$), we have
$Q_y=\big(\sum_{i=1}^r t_i^{1/p^2}y_i\big)^p+x_1^{p-1}\sum_{i=1}^r t_i^{1/p}z_i$,
whose partial derivatives over $\overline{L}_0$ all vanish
along the codimension-$2$ linear subspace
$\{x_1=\sum_{i=1}^r t_i^{1/p^2}y_i=0\}\subset X_0$,
regardless of how large $r$ is.
\end{remark}

\section{Universal mod-\texorpdfstring{$D_n$}{Dn} higher-codimension Chow isomorphism}\label{chow:sec}

We now combine Theorem~\ref{sing:codim}, $\ell$-adic Weak
Lefschetz on general smooth linear sections, and Mac Lane's
criterion to extend the codimension-two Chow isomorphism of
Theorem~\ref{univ:fact}(b) to every codimension $k\ge1$.

\begin{theorem}\label{high:chow}
Let $F_1,\ldots,F_N\in k[u_1,\ldots,u_h]_{d_0}$ ($k=\overline{\mathbb F}_p$)
generate an ideal of height $r$, let $Z\subseteq\mathbb A^N_k$
be reduced and irreducible of codimension $c$ ($K=k(Z)$),
and let $V\subseteq K^h$ be any $K$-subspace of codimension
$s$, with $\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}$
and $D_n=pd_0$. Assume $p\nmid d_0$, and let $k\ge1$ be an
integer satisfying
\[
  r-c-2s\ge 2k+1
  \qquad\text{(or }r-c-s\ge 2k+1\text{ if }V=V_0\otimes_k K\text{ is defined over }k\text{)}.
\]
Then every irreducible closed subvariety
$W\subseteq\{P_y|_V=0\}\subset\mathbb P(V)_K$ of
codimension $k$ in $\mathbb P(V)_K$ satisfies
$D_n\mid\deg(W)$, and the pullback induces an isomorphism
\[
  \mathrm{CH}^k(\mathbb P(V)_K)/D_n\xrightarrow{\;\sim\;}\mathrm{CH}^k(\Omega_0)/D_n.
\]
\end{theorem}

\begin{proof}
If $V=V_0\otimes_k K$ is defined over $k$, restrict
$F_1,\ldots,F_N$ to $V_0$ at the outset (replacing $h$ by
$h-s$, $r$ by $r-s$, and $s$ by $0$); hence it suffices to
treat the general case $r-c-2s\ge 2k+1$. Note that this
implies $r-c-s\ge 2k+1+s>k$, and by Theorem~\ref{univ:fact}
we have $e:=\dim_K V\ge r-c-s\ge 2k+1$, so
$\dim\mathbb P(V)_K=e-1\ge 2k\ge k$.

Let $W\subseteq\{P_y|_V=0\}\subset\mathbb P(V)_K$ be an
irreducible closed subvariety of codimension $k$ in
$\mathbb P(V)_K$, with homogeneous prime ideal
$\mathfrak P\subset K[\xi_1,\ldots,\xi_e]$ of height $k$
containing $P_y|_V=(Q_y|_V)^p$. Put
$R_0=L_0[\xi_1,\ldots,\xi_e]$ ($L_0=K^{1/p}$) and let
$\mathfrak Q=\sqrt{\mathfrak P R_0}$, the unique prime
ideal of $R_0$ lying over $\mathfrak P$; it is homogeneous
of height $k$ and contains $Q_y|_V$. Set
$\ell=\operatorname{length}_{R_{0,\mathfrak Q}}(R_{0,\mathfrak Q}/\mathfrak P R_{0,\mathfrak Q})$.
As in the proof of Theorem~\ref{univ:fact}(b), flat base
change $K\to L_0$ and a graded prime filtration of
$R_0/\mathfrak P R_0$ give
\begin{equation}\label{deg:factor}
  \deg(W)=\ell\cdot\deg(V(\mathfrak Q)),
\end{equation}
while $R_{0,\mathfrak Q}=L_0\otimes_K K[\xi]_{\mathfrak P}$
yields $p^{\dim Z}=\ell\cdot[\kappa(\mathfrak Q):\kappa(\mathfrak P)]$,
so $\ell=p^a$ for some integer $a\ge0$. We claim $a\ge1$,
i.e.\ $p\mid\ell$. Indeed, if $\ell=1$, then
$L_0\otimes_K K(W)\hookrightarrow L_0\otimes_K\kappa(\mathfrak P)=\kappa(\mathfrak Q)$
is a field (in particular reduced), so by Mac Lane's
criterion \cite[Tag~030W]{Stacks}, $K(W)$ is separably
generated over $K$, $W$ is geometrically reduced, and
$W(K^{\mathrm{sep}})$ is Zariski dense in $W$. Choosing a
separating transcendence basis $x_1,\ldots,x_m$ of $K/k$
($m=N-c\ge r-c\ge1$) and extending each derivation
$\partial/\partial x_j:K\to K$ uniquely to $K^{\mathrm{sep}}$
(where it vanishes on $(K^{\mathrm{sep}})^p$) forces every
point $u\in W(K^{\mathrm{sep}})\subseteq\{P_y|_V=0\}(K^{\mathrm{sep}})$
to vanish on $G_j|_V=(H_j|_V)^p$ ($1\le j\le m$) in the
notation of Theorem~\ref{univ:fact}. Thus
$W\subseteq\Sigma_G=V(G_1|_V,\ldots,G_m|_V)$, whose
codimension in $\mathbb P(V)_K$ is
$\operatorname{ht}(H_1|_V,\ldots,H_m|_V)\ge r-c-s>k$, a
contradiction. Hence $p\mid\ell$.

Next we prove $d_0\mid\deg(V(\mathfrak Q))$. If $d_0=1$
this is trivial, so assume $d_0\ge2$. Via the linear
embedding $\mathbb P(V)_{L_0}\hookrightarrow\mathbb P^{h-1}_{L_0}$,
regard $V(\mathfrak Q)$ as an integral closed subscheme of
$\mathbb P^{h-1}_{L_0}$ of codimension $k+s$ contained in
$\{Q_y=0\}\subset\mathbb P^{h-1}_{L_0}$ (preserving its
projective degree $\deg(V(\mathfrak Q))$). Base-changing to
$\overline{L}_0$, the scheme $V(\mathfrak Q)_{\overline{L}_0}$
has pure codimension $k+s$ in $\mathbb P^{h-1}_{\overline{L}_0}$
and is supported on $X_0=\{Q_y=0\}\subset\mathbb P^{h-1}_{\overline{L}_0}$;
writing its fundamental cycle as
$[V(\mathfrak Q)_{\overline{L}_0}]=\sum_\alpha n_\alpha[W_\alpha]$
where each $W_\alpha\subseteq X_0$ is an irreducible closed
subvariety of codimension $k+s$ in $\mathbb P^{h-1}_{\overline{L}_0}$,
we have $\deg(V(\mathfrak Q))=\sum_\alpha n_\alpha\deg(W_\alpha)$.
It therefore suffices to prove $d_0\mid\deg(W_\alpha)$ for
each $\alpha$.

Set $N_0:=r-c-1$. Because $r\le h$ and $c\ge0$, we have
$N_0\le h-1$, and our hypothesis gives $N_0\ge 2(k+s)\ge2$. By
Theorem~\ref{sing:codim},
$\dim(\operatorname{Sing}(X_0))\le (h-1)-(r-c)=(h-1)-N_0-1$.
We construct a general $N_0$-plane
$L\cong\mathbb P^{N_0}_{\overline{L}_0}\subseteq\mathbb P^{h-1}_{\overline{L}_0}$
inductively by intersecting $h-1-N_0$ general hyperplanes
$H_1,\ldots,H_{h-1-N_0}\subset\mathbb P^{h-1}_{\overline{L}_0}$:
at step $i$, for a hypersurface $Y_{i-1}\subset\mathbb P^{h-i}$
with smooth locus $Y_{i-1}^{\mathrm{sm}}$, the Gauss map
$Y_{i-1}^{\mathrm{sm}}\to(\mathbb P^{h-i})^\vee$ sending
$x$ to its unique tangent hyperplane $T_x Y_{i-1}$ has
image of dimension at most $\dim Y_{i-1}^{\mathrm{sm}}=h-i-1<h-i=\dim(\mathbb P^{h-i})^\vee$
(valid in every characteristic). Hence a general hyperplane
$H_i$ is transverse to $Y_{i-1}^{\mathrm{sm}}$ everywhere
and drops the dimension of $\operatorname{Sing}(Y_{i-1})$
by~$1$ whenever $\operatorname{Sing}(Y_{i-1})\ne\emptyset$.
After $h-1-N_0$ steps, $L\cong\mathbb P^{N_0}_{\overline{L}_0}$
is disjoint from $\operatorname{Sing}(X_0)$, meets
$X_0$ transversely in a smooth hypersurface
$Y:=X_0\cap L\subset L$ of degree $d_0$ and dimension
$D:=N_0-1=r-c-2$, and meets $W_\alpha$ properly in pure
codimension $k+s$ in $L$ (since $k+s\le N_0/2<N_0$).

In $\mathrm{CH}^{k+s}(L)$, the pullback along
$j_L:L\hookrightarrow\mathbb P^{h-1}_{\overline{L}_0}$ gives
$j_L^*[W_\alpha]=\sum_\beta m_\beta[C_\beta]$ with
degree $\deg(W_\alpha)=\sum_\beta m_\beta\deg(C_\beta)$,
where each $C_\beta\subset Y$ is an irreducible closed
subvariety of codimension $j:=k+s-1$ in the smooth
hypersurface $Y$. Note that
\[
  2j=2(k+s-1)\le(r-c-1)-2=N_0-2=D-1.
\]
Let $\ell'\ne p$ be any prime and $m\ge1$. Set
$U_L=L\setminus Y$, a smooth affine variety of dimension
$N_0$ over $\overline{L}_0$. By Artin's affine vanishing
theorem \cite[Ch.~VI, Thm.~7.2]{Milne} (also
\cite[Exp.~XIV, Cor.~3.2]{SGA4}),
$H^q_{\mathrm{\acute{e}t}}(U_L,\mathbb Z/(\ell')^m\mathbb Z)=0$
for all $q>N_0$. By Poincar\'e duality on smooth $U_L$
\cite[Ch.~VI, Cor.~11.2]{Milne},
$H^i_c(U_L,\mathbb Z/(\ell')^m\mathbb Z)\cong H^{2N_0-i}_{\mathrm{\acute{e}t}}(U_L,\mathbb Z/(\ell')^m\mathbb Z(N_0))^\vee=0$
for all $i<N_0$. Since $2j+1\le N_0-1<N_0$, the compactly
supported localization sequence
\cite[Ch.~III, Rem.~1.30]{Milne} gives an isomorphism
$H^{2j}_{\mathrm{\acute{e}t}}(L,\mathbb Z/(\ell')^m\mathbb Z(j))\xrightarrow{\sim}H^{2j}_{\mathrm{\acute{e}t}}(Y,\mathbb Z/(\ell')^m\mathbb Z(j))$
for every $m\ge1$. Taking the inverse limit over $m$ yields
\[
  H^{2j}_{\mathrm{\acute{e}t}}(Y,\mathbb Z_{\ell'}(j))
  \cong H^{2j}_{\mathrm{\acute{e}t}}(L,\mathbb Z_{\ell'}(j))
  =\mathbb Z_{\ell'}\cdot i^*h^j,
\]
where $i:Y\hookrightarrow L$ is the inclusion and $h$ is
the hyperplane class of $L$. By the cycle class map on the
smooth variety $Y$ \cite[Ch.~VI, \S9]{Milne} (also
\cite[\emph{Cycle}, \S2.2--2.3]{SGA4half}),
$\operatorname{cl}_Y(C_\beta)=a_{\ell'}\cdot i^*h^j$ for
some $a_{\ell'}\in\mathbb Z_{\ell'}$. Compatibility with
proper pushforward along $i$ gives
\[
  \deg(C_\beta)\,h^{j+1}
  =\operatorname{cl}_L(C_\beta)
  =i_*(\operatorname{cl}_Y(C_\beta))
  =a_{\ell'}\,h^j\cup i_*(1_Y)
  =a_{\ell'}d_0\,h^{j+1}
\]
in $H^{2j+2}_{\mathrm{\acute{e}t}}(L,\mathbb Z_{\ell'}(j+1))=\mathbb Z_{\ell'}\cdot h^{j+1}$.
Hence $v_{\ell'}(\deg(C_\beta))\ge v_{\ell'}(d_0)$ for
every prime $\ell'\ne p$. Because $p\nmid d_0$, we obtain
$d_0\mid\deg(C_\beta)$ for every $\beta$, whence
$d_0\mid\deg(W_\alpha)$ and $d_0\mid\deg(V(\mathfrak Q))$.
Combining this with $p\mid\ell$ in \eqref{deg:factor} gives
$D_n=pd_0\mid\deg(W)$.

Finally, in the Chow localization exact sequence
\cite[Tag~02RX]{Chow},
\[
  \mathrm{CH}_{e-1-k}(\{P_y|_V=0\})
  \longrightarrow \mathrm{CH}^k(\mathbb P(V)_K)=\mathbb Z\cdot H^k
  \longrightarrow \mathrm{CH}^k(\Omega_0)\longrightarrow 0,
\]
every generator $[W]$ of $\mathrm{CH}_{e-1-k}(\{P_y|_V=0\})$
pushes forward to $\deg(W)\,H^k\in D_n\mathbb Z\cdot H^k$,
so $\mathrm{CH}^k(\mathbb P(V)_K)/D_n\xrightarrow{\sim}\mathrm{CH}^k(\Omega_0)/D_n$.
\end{proof}

When $p\mid d_0$ and all forms $F_i$ are pure Frobenius
powers, iterated Mac Lane descent restores the full
mod-$D_n$ isomorphism.

\begin{proposition}\label{frob:pow}
In the setting of Theorem~\ref{high:chow}, suppose
$d_0=p^\nu d_1$ ($\nu\ge1$, $p\nmid d_1$) and
$F_i(u)=G_i(u)^{p^\nu}$ for homogeneous forms
$G_1,\ldots,G_N\in k[u_1,\ldots,u_h]_{d_1}$. If $k\ge1$
satisfies $r-c-2s\ge 2k+1$ (or $r-c-s\ge 2k+1$ when $V$ is
defined over $k$), then every irreducible codimension-$k$
subvariety $W\subseteq\{P_y|_V=0\}\subset\mathbb P(V)_K$
satisfies $D_n=p^{\nu+1}d_1\mid\deg(W)$, and
$\mathrm{CH}^k(\mathbb P(V)_K)/D_n\xrightarrow{\sim}\mathrm{CH}^k(\Omega_0)/D_n$.
\end{proposition}

\begin{proof}
Note that $\operatorname{ht}(G_1,\ldots,G_N)=\operatorname{ht}(F_1,\ldots,F_N)=r$.
Put $L_a=K^{1/p^a}$ and $R_a=L_a[\xi_1,\ldots,\xi_e]$ for
$0\le a\le\nu+1$, with
$Q^{(a)}(\xi)=\sum_{i=1}^N t_i^{1/p^a}\widetilde G_i(\xi)^{p^{\nu+1-a}}\in R_a$,
so $(Q^{(a+1)})^p=Q^{(a)}$, $Q^{(0)}=P_y|_V$, and
$Q^{(\nu+1)}=\sum_{i=1}^N t_i^{1/p^{\nu+1}}\widetilde G_i(\xi)$
has degree $d_1$ with $p\nmid d_1$. Starting from the
homogeneous prime $\mathfrak P_0=\mathfrak P\subset R_0$ of
$W$, define inductively
$\mathfrak P_a=\sqrt{\mathfrak P_{a-1}R_a}\subset R_a$ and
$\ell_a=\operatorname{length}_{R_{a,\mathfrak P_a}}(R_{a,\mathfrak P_a}/\mathfrak P_{a-1}R_{a,\mathfrak P_a})$
for $1\le a\le\nu+1$. By Hilbert polynomial comparison at
each step,
$\deg(W)=(\prod_{a=1}^{\nu+1}\ell_a)\deg(V(\mathfrak P_{\nu+1}))$,
with each $\ell_a$ a power of~$p$. Transporting a
separating transcendence basis $x_1,\ldots,x_m$ of $K/k$
via $\varphi^{-(a-1)}:K\xrightarrow{\sim}L_{a-1}$ gives
derivations $\partial_j^{(a-1)}:L_{a-1}\to L_{a-1}$ killing
$L_{a-1}^p$. Applying Mac Lane's criterion
\cite[Tag~030W]{Stacks} to $L_{a-1}\subset L_a=L_{a-1}^{1/p}$
on $V(\mathfrak P_{a-1})$ and extending
$\partial_j^{(a-1)}$ uniquely to $L_{a-1}^{\mathrm{sep}}$
(where it kills $(\widetilde G_i(u)^{p^{\nu+1-a}})^p$, as
$\nu+1-a\ge0$) shows that $\ell_a=1$ would force
$V(\mathfrak P_{a-1})$ into the vanishing locus of
$\sum_i(\partial t_i/\partial x_j)^{1/p^{a-1}}\widetilde G_i^{p^{\nu+2-a}}$,
which in $R_{\nu+1}$ has the same radical as the ideal
generated by $\sum_i(\partial t_i/\partial x_j)^{1/p^{\nu+1}}\widetilde G_i$
of height $\ge r-c-s>k$, a contradiction. Thus $p\mid\ell_a$
for every $1\le a\le\nu+1$, so
$p^{\nu+1}\mid\prod_{a=1}^{\nu+1}\ell_a$. Applying
Theorem~\ref{sing:codim} and the Weak Lefschetz argument of
Theorem~\ref{high:chow} to $Q^{(\nu+1)}$ (degree $d_1$,
$p\nmid d_1$, over $Z^{(1/p^{\nu+1})}$) gives
$d_1\mid\deg(V(\mathfrak P_{\nu+1}))$, whence
$D_n=p^{\nu+1}d_1\mid\deg(W)$. Chow localization
\cite[Tag~02RX]{Chow} concludes the proof.
\end{proof}

\begin{remark}\label{quadric:sharp}
For $d_0=2$ ($n=3$, $p\ge3$), a smooth quadric in
$\mathbb P^{2k-1}_{\overline K}$ contains linear
$(k-1)$-planes of codimension $k$ and degree $1$, showing
that the geometric Weak Lefschetz threshold $r-c\ge 2k+1$
over $\overline{L}_0$ in Theorem~\ref{high:chow} is sharp
up to an additive constant of~$1$.
\end{remark}

\section{Universal higher Chern class bounds via flat perturbation}\label{chern:sec}

We now establish exact lower and upper bounds on
$m_k=\deg(f_*(c_k(E_1^\vee(1))\cap[Y]))$ for every
$1\le k\le t$, replacing the codimension-$2$ saturation
argument of Lemma~\ref{chern:bound} by a flat determinantal
perturbation on a general $j$-plane.

\begin{theorem}\label{high:chern}
Let $K$ be a field of characteristic $p\ge3$, $V\subseteq K^h$
a $K$-subspace of dimension $e$, $W$ a finite-dimensional
$K$-vector space (for example $W=D_\alpha^{d+n}\otimes K$
for a graded $kE$-equivariant direct summand $D_\alpha$ of
$(M,m_z)$), and $\Phi(u):W\to W$ a $K[V]_{p-1}$-linear
family (in particular $X(u)^{p-1}|_W$) of generic rank
$t\ge1$ on $X_V=\mathbb P(V)_K$. Let
$U_{\mathrm{rk}}\subseteq X_V$ be the rank-$t$ open locus,
$f:Y\to X_V$ the reduced graph closure of
$U_{\mathrm{rk}}\to\operatorname{Gr}(t,W)$ in
$X_V\times\operatorname{Gr}(t,W)$, and
$E_1\subset W\otimes\mathcal O_Y$ the tautological rank-$t$
subbundle. For every integer $1\le k\le t$ with $k\le e-1$,
put $m_k:=\deg\big(f_*(c_k(E_1^\vee(1))\cap[Y])\big)\in\mathbb Z$,
where $E_1^\vee(1)=E_1^\vee\otimes f^*\mathcal O_{X_V}(1)$.
Then
\[
  \binom{t}{k}\le m_k\le\binom{t}{k}p^k.
\]
\end{theorem}

\begin{proof}
Base-change to $\overline K$; since $U_{\mathrm{rk}}\subseteq\mathbb P(V)_K$
is geometrically integral, $Y_{\overline K}$ remains
integral and the degree $m_k$ is unchanged. Write
$X_V=\mathbb P(V)_{\overline K}$, replace $W$ by
$W\otimes_K\overline K$, and put
$H=c_1(\mathcal O_{X_V}(1))$. By the splitting
principle,
\[
  c_k(E_1^\vee(1))=\sum_{j=0}^k\binom{t-j}{k-j}c_j(E_1^\vee)\cdot(f^*H)^{k-j}.
\]
Setting $N_j:=\deg\big(f_*(c_j(E_1^\vee)\cap[Y])\big)\in\mathbb Z$
for $0\le j\le k$ (so $N_0=1$ since $f$ is birational),
the projection formula gives
\[
  m_k=\sum_{j=0}^k\binom{t-j}{k-j}N_j.
\]
It therefore suffices to prove that
\begin{equation}\label{nj:bound}
  0\le N_j\le\binom{t}{j}(p-1)^j\qquad\text{for every }1\le j\le k,
\end{equation}
because summing over $0\le j\le k$ immediately yields
$m_k\ge\binom{t}{k}N_0=\binom{t}{k}$ and
\[
  m_k\le\sum_{j=0}^k\binom{t-j}{k-j}\binom{t}{j}(p-1)^j
      =\binom{t}{k}\sum_{j=0}^k\binom{k}{j}(p-1)^j
      =\binom{t}{k}p^k.
\]

Fix $1\le j\le k$ (so $1\le j\le\min(t,e-1)$). Choose $t$
rows and $t$ columns of $\Phi(u)$ forming a $t\times t$
minor $B(u)$ that is not identically zero on $X_V$, let
$b_1(u),\ldots,b_t(u)\in W\otimes\overline K[V]_{p-1}$ be
those $t$ columns, and put
$U_B=\{u\in X_V:\det B(u)\ne0\}\subseteq U_{\mathrm{rk}}$.
Then $f$ is an isomorphism over $U_B$, and the columns
$b_1,\ldots,b_t$ give a bundle isomorphism
$\mathcal O_{U_B}(-(p-1))^{\oplus t}\xrightarrow{\sim}E_1|_{U_B}$
whose dual is
$B^\vee:E_1^\vee|_{U_B}\xrightarrow{\sim}\mathcal O_{U_B}(p-1)^{\oplus t}$.
Set $S_0:=Y\setminus f^{-1}(U_B)$, a proper closed subset
of $Y$ ($\dim S_0\le e-2$).

For any tuple
$\underline{\lambda}=(\lambda_1,\ldots,\lambda_{t-j+1})\in(W^\vee)^{t-j+1}$,
consider the bundle map
$\underline{\lambda}|_{E_1}:\mathcal O_Y^{\oplus(t-j+1)}\to E_1^\vee$
and its degeneracy locus
$D_j(\underline{\lambda})=\{x\in Y:\operatorname{rank}(\underline{\lambda}|_{E_{1,x}})\le t-j\}$.
At every $x\in Y$, the evaluation $W^\vee\twoheadrightarrow E_{1,x}^\vee\cong\overline K^t$
is surjective, and matrices in
$\operatorname{Mat}_{t\times(t-j+1)}(\overline K)$ of rank
$\le t-j$ form a cone of codimension $t-(t-j)=j$. By
incidence dimension counting over $(W^\vee)^{t-j+1}$ (valid
in every characteristic), a general $\underline{\lambda}$
satisfies
\[
  \dim D_j(\underline{\lambda})\le e-1-j
  \qquad\text{and}\qquad
  \dim\big(D_j(\underline{\lambda})\cap S_0\big)\le e-2-j.
\]
By Fulton's localized Porteous theorem
\cite[Theorem~14.4]{Fulton}, $c_j(E_1^\vee)\cap[Y]$ is
represented by a class in
$\mathrm{CH}_{e-1-j}(D_j(\underline{\lambda}))$. Because
$\dim(D_j(\underline{\lambda})\cap S_0)\le e-2-j$, Chow
localization \cite[Tag~02RX]{Chow} yields an isomorphism
$\mathrm{CH}_{e-1-j}(D_j(\underline{\lambda}))\xrightarrow{\sim}\mathrm{CH}_{e-1-j}(D_j(\underline{\lambda})\cap f^{-1}(U_B))$.
On the smooth (hence Cohen--Macaulay) open subset
$f^{-1}(U_B)\cong U_B$, the degeneracy scheme
$D_j(\underline{\lambda})\cap U_B$ either is empty or has
pure expected codimension~$j$, so
\cite[Theorem~14.4(c)]{Fulton} identifies the restricted
class with the fundamental cycle
$[D_j(\underline{\lambda})\cap U_B]$. Pushing forward along
$f$ gives
$f_*(c_j(E_1^\vee)\cap[Y])=[\overline{D_j(\underline{\lambda})\cap U_B}]$,
which is effective; hence $N_j\ge0$.

If $N_j=0$, then \eqref{nj:bound} holds trivially. Assume
$N_j>0$. Since $f$ is proper,
$\overline{D_j(\underline{\lambda})\cap U_B}\setminus U_B\subseteq f(D_j(\underline{\lambda})\cap S_0)$,
a closed set of dimension $\le e-2-j$. Choose a general
$j$-plane $L\cong\mathbb P^j_{\overline K}\subseteq X_V$
disjoint from $f(D_j(\underline{\lambda})\cap S_0)$ and
meeting $\overline{D_j(\underline{\lambda})\cap U_B}$
properly in a finite set of points
$Z_0:=D_j(\underline{\lambda})\cap U_B\cap L$ contained in
the open subset $U':=L\cap U_B\subseteq L$. Because
$D_j(\underline{\lambda})\cap U_B$ is a Cohen--Macaulay
subscheme of expected codimension~$j$ in smooth $U_B$
\cite[Theorem~2]{EagonNorthcott}, the intersection
multiplicity equals the scheme-theoretic length at every
point of $Z_0$ \cite[Proposition~7.1]{Fulton}, giving
$N_j=\operatorname{length}(Z_0)$.

On $L\cong\mathbb P^j_{\overline K}$, define
$\sigma_0:\mathcal O_L^{\oplus(t-j+1)}\to\mathcal O_L(p-1)^{\oplus t}$
by the $t\times(t-j+1)$ matrix
$M^T(u)=(\lambda_\beta(b_\alpha(u)))_{1\le\alpha\le t,\,1\le\beta\le t-j+1}$
of degree-$(p-1)$ homogeneous forms. Under
$B^\vee:E_1^\vee|_{U'}\xrightarrow{\sim}\mathcal O_{U'}(p-1)^{\oplus t}$,
$\sigma_0|_{U'}$ is identified with $\underline{\lambda}|_{E_1}$,
so the degeneracy scheme $D(\sigma_0)\subset L$ cut out by
the $(t-j+1)\times(t-j+1)$ minors of $\sigma_0$ satisfies
$D(\sigma_0)\cap U'=Z_0$ scheme-theoretically.

Now choose a general morphism
$\sigma_1\in\operatorname{Hom}(\mathcal O_L^{\oplus(t-j+1)},\mathcal O_L(p-1)^{\oplus t})=H^0(L,\mathcal O_L(p-1))^{\oplus t(t-j+1)}$.
Because $\mathcal O_L(p-1)$ is globally generated ($p-1\ge2$),
evaluation at every point of $L$ is surjective onto
$\operatorname{Mat}_{t\times(t-j+1)}(\overline K)$, so an
incidence count gives $\dim D(\sigma_1)\le0$ (expected
codimension~$j$). Consider the projective pencil
$\sigma_{(\tau_0,\tau_1)}=\tau_0\sigma_0+\tau_1\sigma_1$
over $L\times\mathbb P^1_{[\tau_0:\tau_1]}$ with
degeneracy scheme $\overline{\mathcal D}\subset L\times\mathbb P^1$,
and let $\mathcal D=\overline{\mathcal D}\cap(L\times\mathbb A^1_\tau)$
($\tau=\tau_1/\tau_0$, so $\sigma_\tau=\sigma_0+\tau\sigma_1$).
Since the fibre of $\overline{\mathcal D}\to\mathbb P^1$ at
$\tau=\infty$ is $D(\sigma_1)$ of dimension $\le0$, upper
semicontinuity of fibre dimension for the proper morphism
$\overline{\mathcal D}\to\mathbb P^1$ yields a nonempty
open subset $T^\circ\subseteq\mathbb A^1_\tau\setminus\{0\}$
such that for every $\tau\in T^\circ$, the fibre
$\mathcal D_\tau=D(\sigma_\tau)\subset L$ is
zero-dimensional of expected codimension~$j$. For every
$\tau\in T^\circ$, \cite[Theorem~14.4(c)]{Fulton} gives
\[
  \operatorname{length}(\mathcal D_\tau)
  =\int_{\mathbb P^j}c_j\big(\mathcal O_{\mathbb P^j}(p-1)^{\oplus t}-\mathcal O_{\mathbb P^j}^{\oplus(t-j+1)}\big)
  =\binom{t}{j}(p-1)^j.
\]

Define $\mathcal D^{\mathrm{hor}}\subseteq\mathcal D$ by
saturating the defining ideal of $\mathcal D$ in
$L\times\mathbb A^1_\tau$ with respect to
$\overline K[\tau]\setminus\{0\}$ (equivalently, the
scheme-theoretic closure of the generic fibre
$\mathcal D_\eta$). Since $\mathcal D|_{T^\circ}\subset L\times T^\circ$
is cut out by the maximal minors of a $t\times(t-j+1)$
matrix in the smooth $(j+1)$-fold $L\times T^\circ$ and has
zero-dimensional fibres over $T^\circ$ (hence expected
codimension~$j$), Eagon--Northcott's theorem
\cite[Theorem~2]{EagonNorthcott} implies that
$\mathcal D|_{T^\circ}$ is Cohen--Macaulay of pure
dimension~$1$ with no embedded components and no vertical
components, hence $\overline K[\tau]$-torsion-free; thus
$\mathcal D^{\mathrm{hor}}|_{T^\circ}=\mathcal D|_{T^\circ}$
as schemes (in particular
$\mathcal D^{\mathrm{hor}}_\tau=\mathcal D_\tau$ for every
$\tau\in T^\circ$). Because $\mathcal O_{\mathcal D^{\mathrm{hor}}}$
has no $\overline K[\tau]$-torsion over the smooth curve
$\mathbb A^1_\tau$, $\mathcal D^{\mathrm{hor}}$ is
projective and flat over $\mathbb A^1_\tau$
\cite[Proposition~III.9.7]{Hartshorne}. Every irreducible
component of $\mathcal D^{\mathrm{hor}}$ dominates
$\mathbb A^1_\tau$ and has zero-dimensional generic fibre,
hence has dimension~$1$; by flatness over $\mathbb A^1_\tau$,
every fibre $\mathcal D^{\mathrm{hor}}_\tau$ is
zero-dimensional and has constant Hilbert polynomial
$\chi(\mathcal O_{\mathcal D^{\mathrm{hor}}_\tau})=\operatorname{length}(\mathcal D^{\mathrm{hor}}_\tau)$
\cite[Corollary~III.9.6, Theorem~III.9.9]{Hartshorne}, giving
\[
  \operatorname{length}(\mathcal D^{\mathrm{hor}}_0)
  =\operatorname{length}(\mathcal D_\tau)
  =\binom{t}{j}(p-1)^j.
\]
Finally, let $z\in Z_0\times\{0\}\subset U'\times\mathbb A^1_\tau$.
Since $\mathcal D_0\cap U'=Z_0$ is zero-dimensional, upper
semicontinuity of fibre dimension gives an open
neighborhood $W_0\subseteq U'\times\mathbb A^1_\tau$ of
$Z_0\times\{0\}$ on which every fibre of
$\mathcal D\cap W_0\to\mathbb A^1_\tau$ has dimension
$\le0$, hence $\dim(\mathcal D\cap W_0)\le1$, i.e.\
$\operatorname{codim}_{W_0}(\mathcal D\cap W_0)\ge j$.
Because $\mathcal D\cap W_0$ is cut out by the maximal
minors of a $t\times(t-j+1)$ matrix in the smooth
$(j+1)$-fold $W_0$, Eagon--Northcott's theorem
\cite[Theorem~2]{EagonNorthcott} implies that
$\mathcal D\cap W_0$ has pure expected codimension~$j$
(dimension~$1$) and is Cohen--Macaulay. Since $\tau=0$
cuts out the $0$-dimensional subscheme $Z_0\times\{0\}$ of
strictly smaller dimension $0<1=\dim_z(\mathcal D\cap W_0)$,
$\tau$ lies in no minimal prime of $\mathcal O_{\mathcal D,z}$,
hence (by Cohen--Macaulayness, which excludes embedded
primes) $\tau$ is a nonzerodivisor on $\mathcal O_{\mathcal D,z}$.
Every $f(\tau)\in\overline K[\tau]$ with $f(0)\ne0$ is a
unit in $\mathcal O_{\mathcal D,z}$, so
$\mathcal O_{\mathcal D,z}$ is $\overline K[\tau]$-torsion-free.
Thus $\mathcal D^{\mathrm{hor}}$ agrees scheme-theoretically
with $\mathcal D$ in a neighborhood of $Z_0\times\{0\}$.
Restricting to $\tau=0$ yields
$\mathcal D^{\mathrm{hor}}_0\cap U'=Z_0$ as schemes, whence
\[
  N_j=\operatorname{length}(Z_0)
     \le\operatorname{length}(\mathcal D^{\mathrm{hor}}_0)
     =\binom{t}{j}(p-1)^j.
\]
This establishes \eqref{nj:bound} and completes the proof.
\end{proof}

\section{Arbitrary-\texorpdfstring{$B$}{B}-block Carlsson rank theorem and norm-rank growth}\label{bblock:sec}

We now apply Theorems~\ref{high:chow} and~\ref{high:chern}
to the global derived norm-shift bundle of Proposition~\ref{glob:shift}.
For every integer $B\ge1$, define
\[
  M(B,p):=2\max_{1\le k\le B}\binom{B}{k}p^{k-1},
\]
and for $B\ge3$, define
\[
  R(B):=B+7+2\left\lfloor\frac{(B-2)^2}{4}\right\rfloor.
\]
Observe that for $1\le k\le B-1$, the ratio of consecutive
terms in $\binom{B}{k}p^{k-1}$ is $\frac{B-k}{k+1}p\ge\frac{p}{B}$,
so whenever $p\ge B$ (in particular for $B=3$ and every odd
prime $p\ge3$), the maximum is attained at $k=B$ and
$M(B,p)=2p^{B-1}$ (so $M(3,p)=2p^2$ and $R(3)=10$).
Moreover, for every $B\ge3$ the following elementary
inequalities hold (using $2\lfloor m^2/4\rfloor\ge(m^2-1)/2$):
\begin{align}
  R(B)&\ge B+1+\left\lfloor\frac{(B+1)^2}{4}\right\rfloor, \label{rb:upper}\\
  R(B)&\ge B+3+\left\lfloor\frac{B^2}{4}\right\rfloor, \label{rb:k1}\\
  R(B)&\ge B+5+\left\lfloor\frac{(B-1)^2}{4}\right\rfloor, \label{rb:k2}
\end{align}
since $R(B)-(B+1+\lfloor(B+1)^2/4\rfloor)\ge\frac{(B-5)^2+4}{4}>0$,
$R(B)-(B+3+\lfloor B^2/4\rfloor)\ge\frac{(B-4)^2+6}{4}>0$, and
$R(B)-(B+5+\lfloor(B-1)^2/4\rfloor)\ge\frac{(B-3)^2+4}{4}>0$.

\begin{theorem}\label{arb:block}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ ($n>0$ odd).
\begin{enumerate}
\item[(a)] \textup{(General $k$-jump and logarithmic norm-rank growth.)}
Let $D_\alpha$ be any graded $kE$-equivariant direct
summand of $(M,m_z)$, let $Z\subseteq U$ be a reduced
irreducible subvariety of codimension $c$ ($K=k(Z)$) such
that $D_\alpha\otimes K$ has least nonzero homology degree
$d$ in its residue class modulo~$n$ with
$a=\dim_K H^d(D_\alpha\otimes K,m_y)\ge1$, let
$V=\{u\in K^h:X(u)H^d(D_\alpha\otimes K,m_y)=0\}$ of
codimension $s$, and let
$t_V=\max_{u\in V}\operatorname{rank}_K(X(u)^{p-1}|_{D_\alpha^{d+n}\otimes K})$.
Assume $r-c-s\ge1$ (so $\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}\ne\emptyset$
and $a\le t_V\le b_{d+n}(D_\alpha)$), put
$k:=t_V-a+1\ge1$, and assume $p\nmid(n+1)/2$ and
$r-c-2s\ge 2k+1$ (or $r-c-s\ge 2k+1$ when $V$ is defined
over $k$). Then
\[
  n+1\le 2\binom{t_V}{k}p^{k-1}=2\binom{t_V}{a-1}p^{t_V-a}.
\]
In particular,
$b_{d+n}(D_\alpha)\ge t_V>\log_{p+1}\!\big(p(n+1)/2\big)$;
and if $a=1$ (so $s=0$) and $r-c\ge 2t_V+1$, then
$b_{d+n}(D_\alpha)\ge t_V\ge 1+\lceil\log_p((n+1)/2)\rceil$.
\item[(b)] \textup{(Arbitrary-$B$-block Carlsson rank theorem.)}
Let $B\ge3$ be an integer. Assume $b_j\le B$ for all $j$,
$n>M(B,p)$ is odd with $p\nmid(n+1)/2$, and $r\ge R(B)$.
Then $\operatorname{codim}_U\mathcal Z\ge r$. Consequently,
if $r\ge\max(R(B),h-3)$, then $\dim_k M\ge2^h$.
\item[(c)] \textup{(Three-block Carlsson rank theorem.)}
If $b_j\le3$ for all $j$, $n\ge2p^2+1$ is odd with
$p\nmid(n+1)/2$, and $r\ge\max(10,h-3)$, then
$\operatorname{codim}_U\mathcal Z\ge r$ and
$\dim_k M\ge2^h$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
By Theorem~\ref{univ:fact}, $e=\dim_K V\ge r-c-s\ge 2k+1>k+1$,
so $k\le e-1$ and $\Omega_0=\mathbb P(V)_K\setminus\{P_y|_V=0\}$
is nonempty. Let $f:Y\to\mathbb P(V)_K$ be the reduced
graph closure of $X(u)^{p-1}|_{D_\alpha^{d+n}\otimes K}$
over $U_{\mathrm{rk}}\subseteq\mathbb P(V)_K$, with
tautological rank-$t_V$ subbundle
$E_1\subset D_\alpha^{d+n}\otimes\mathcal O_Y$, and set
$\Omega_Y=f^{-1}(\Omega_0)$. Applying
Proposition~\ref{glob:shift} to the direct summand $D_\alpha$
on $\Omega_0$ produces an injection of vector bundles
$\Psi:H\otimes_K\mathcal O_{\Omega_0}(1)\hookrightarrow D_\alpha^{d+n}\otimes_K\mathcal O_{\Omega_0}$
($H=H^d(D_\alpha\otimes K,m_y)$, $\dim_K H=a$) whose image
at every $x\in\Omega_0$ lies in
$X(u)^{p-1}(D_\alpha^{d+n}\otimes\kappa(x))$. Pulling back
to $\Omega_Y$, $f^*\Psi$ lands in $E_1|_{\Omega_Y}$ on the
dense open $f^{-1}(U_{\mathrm{rk}}\cap\Omega_0)$ of reduced
$\Omega_Y$, hence everywhere on $\Omega_Y$. Dualizing and
twisting by $f^*\mathcal O(1)$ gives a short exact sequence
of vector bundles on $\Omega_Y$,
\[
  0\longrightarrow Q\longrightarrow E_1^\vee(1)|_{\Omega_Y}
   \longrightarrow H^\vee\otimes_K\mathcal O_{\Omega_Y}\longrightarrow 0,
\]
where $Q$ is locally free of rank $t_V-a=k-1$. By the
Whitney sum formula,
$c_k(E_1^\vee(1))|_{\Omega_Y}\cap[\Omega_Y]=c_k(Q)\cap[\Omega_Y]=0$
in $\mathrm{CH}_{e-1-k}(\Omega_Y)$. By Chow localization on
$Y$ \cite[Tag~02RX]{Chow}, $c_k(E_1^\vee(1))\cap[Y]$ lifts
to a cycle class in
$\mathrm{CH}_{e-1-k}(f^{-1}(\{P_y|_V=0\}))$. Pushing
forward along the proper morphism $f:Y\to\mathbb P(V)_K$
shows that $m_k H^k=f_*(c_k(E_1^\vee(1))\cap[Y])$ lies in
$\operatorname{im}\big(\mathrm{CH}_{e-1-k}(\{P_y|_V=0\})\to\mathrm{CH}^k(\mathbb P(V)_K)\big)$.
By Theorem~\ref{high:chow}, $D_n=p(n+1)/2$ divides $m_k$.

On the other hand, Theorem~\ref{high:chern} yields
\[
  1\le\binom{t_V}{k}\le m_k\le\binom{t_V}{k}p^k.
\]
Hence $p(n+1)/2\le m_k\le\binom{t_V}{k}p^k$, dividing by
$p/2$ gives
\[
  n+1\le 2\binom{t_V}{k}p^{k-1}=2\binom{t_V}{a-1}p^{t_V-a}.
\]
Since $k\ge1$, we have
$2\binom{t_V}{k}p^{k-1}<\frac{2}{p}\sum_{j=0}^{t_V}\binom{t_V}{j}p^j=\frac{2}{p}(p+1)^{t_V}$,
whence $t_V>\log_{p+1}(p(n+1)/2)$. At $a=1$, $k=t_V$ gives
$n+1\le 2p^{t_V-1}$, i.e.\ $t_V\ge 1+\lceil\log_p((n+1)/2)\rceil$.

\paragraph{Part (b).}
Suppose for contradiction that $\mathcal Z$ has an
irreducible component $Z$ of codimension $c<r$. By
Theorem~\ref{rel:main}, if $c\ge2$ then $c\le b_{d+n}\le B$,
so $c\le B$ in all cases. By \eqref{rb:upper},
$r-c\ge R(B)-B\ge 1+\lfloor(B+1)^2/4\rfloor$, so
Theorem~\ref{der:upper} and Theorem~\ref{det:obst}(a) give
$1\le a\le t_V\le b_{d+n}\le B$ and
$s\le\lfloor a^2/4\rfloor$. Put
$k=t_V-a+1\in\{1,\ldots,B\}$.
\begin{itemize}
\item If $k=1$ ($a=t_V\le B$), then by \eqref{rb:k1},
$c+s+3\le B+\lfloor B^2/4\rfloor+3\le R(B)\le r$, so
Theorem~\ref{univ:fact}(c) gives
$n+1\le 2t_V\le 2B\le M(B,p)$, a contradiction.
\item If $k=2$ ($a=t_V-1\le B-1$), then by \eqref{rb:k2},
$c+s+5\le B+\lfloor(B-1)^2/4\rfloor+5\le R(B)\le r$, so
Theorem~\ref{two:block:high}(a) gives
$n+1\le t_V(t_V-1)p=2\binom{t_V}{2}p\le M(B,p)$, a
contradiction.
\item If $k\ge3$ (so $1\le a\le B-2$ and $k\le B-a+1$), then
\[
  c+2s+2k+1\le B+2\left\lfloor\frac{a^2}{4}\right\rfloor+2(B-a+1)+1
           =3B+3+g(a),
\]
where $g(a):=2\lfloor a^2/4\rfloor-2a$. Writing $a=2q$ or
$a=2q+1$ ($q\ge1$) shows $g(2q)-g(2q-1)=2q-2\ge0$ and
$g(2q+1)-g(2q)=2q-2\ge0$, so $g(a)$ is non-decreasing for
all integers $a\ge1$. Its maximum on $1\le a\le B-2$ is
therefore attained at $a=B-2$, giving
\[
  c+2s+2k+1\le 3B+3+2\left\lfloor\frac{(B-2)^2}{4}\right\rfloor-2(B-2)=R(B)\le r.
\]
Hence $r-c-2s\ge 2k+1$, and Part~(a) forces
$n+1\le 2\binom{t_V}{k}p^{k-1}\le M(B,p)$, a contradiction.
\end{itemize}
Therefore $\operatorname{codim}_U\mathcal Z\ge r$. If
$r\ge\max(R(B),h-3)$, Theorem~\ref{choice:main} yields
$\dim_k M\ge2^h$.

\paragraph{Part (c).}
Set $B=3$ in Part~(b): $M(3,p)=2\max(3,3p,p^2)=2p^2$ for
every odd prime $p\ge3$, and
$R(3)=3+7+2\lfloor 1/4\rfloor=10$.
\end{proof}

\section{Arbitrary-\texorpdfstring{$B$}{B} depth-\texorpdfstring{$k$}{k} jumps and segment annihilation}\label{depthB:sec}

Combining the $k$-step exactness obstruction of
Proposition~\ref{kstep:obst} with Theorem~\ref{arb:block}(a)
pushes the single-block depth-$k$ result
(Theorem~\ref{depth:k}) to arbitrary block counts $B\ge2$
and individual $U$-connected segments. For convenience, set
$R(2):=7$ and $M(2,p):=2p$.

\begin{theorem}\label{depth:B}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$ ($n>0$ odd).
Let $D_\alpha$ be any graded $kE$-equivariant direct
summand of $(M,m_z)$ with $U\cdot D_\alpha^{d_0-n}=0$.
\begin{enumerate}
\item[(a)] \textup{(Depth-$k$ jump for arbitrary $B$.)}
Suppose $b_{d_0}(D_\alpha)=\cdots=b_{d_0+(k-1)n}(D_\alpha)=0$
and $1\le b_{d_0+kn}(D_\alpha)\le B$ for some integers
$k\ge0$ and $B\ge2$. Assume either:
\begin{itemize}
\item $B=2$, $n\ge 2p+1$ odd (with no condition on
$p\nmid(n+1)/2$), and $r\ge\max(k+3,7)$; or
\item $B\ge3$, $n>M(B,p)$ odd with $p\nmid(n+1)/2$, and
$r\ge\max(k+B+1,R(B))$.
\end{itemize}
Then $b_{d_0+(k+1)n}(D_\alpha)\ge B+1$.
\item[(b)] \textup{(Interior trapping and length-$(2(r-B)+1)$ segment annihilation.)}
Let $B\ge2$, and assume the $(B,n,r)$ hypotheses of
Part~(a) with $r\ge R(B)$ ($B=2$, $n\ge2p+1$, $r\ge7$; or
$B\ge3$, $n>M(B,p)$, $p\nmid(n+1)/2$, $r\ge R(B)$). Let
$D_\alpha$ be any individual $U$-connected segment of $M$
(supported in degrees $d_0,d_0+n,\ldots,D_0$) satisfying
$\max_j b_j(D_\alpha)\le B$. Then
\[
  b_{d_0+jn}(D_\alpha)=b_{D_0-jn}(D_\alpha)=0
  \qquad\text{for all }0\le j\le r-B-1;
\]
and if $\operatorname{length}(D_\alpha)\le 2(r-B)+1$, then
$I^{p-1}D_\alpha=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part (a).}
Splitting $D_\alpha$ by residue classes modulo~$n$ and
using $U\cdot D_\alpha^{d_0-n}=0$ to split off degrees
$\ge d_0$ in the residue class of $d_0$, we replace
$D_\alpha$ by its graded $kE$-equivariant direct summand
$D_{\alpha,\ge d_0}=\bigoplus_{j\ge0}D_\alpha^{d_0+jn}$
(which preserves $b_{d_0+jn}$ for all $j\ge0$ and satisfies
$(D_{\alpha,\ge d_0})^{<d_0}=0$). Suppose for contradiction
that $b_{d_0+(k+1)n}(D_\alpha)\le B$. Pick $u_0\in k^h$ and a
nonzero vector
$v_0\in X(u_0)^{p-1}D_\alpha^{d_0+kn}\setminus\{0\}$.
Because every $z\in U=(M^n)^E$ commutes with $X(u_0)^{p-1}$,
we have $m_z(v_0)\in X(u_0)^{p-1}D_\alpha^{d_0+(k+1)n}$, a
subspace of dimension at most $b_{d_0+(k+1)n}(D_\alpha)\le B$.
Hence $W:=\{z\in U:m_z(v_0)=0\}$ is a linear subspace of
$U$ of codimension $c\le B$. Let $K=k(W)$ and let $y\in W(K)$
be the generic point.

We claim that $v_0$ represents a nonzero class in
$H^{d_0+kn}(D_\alpha\otimes K,m_y)$. For $k=0$ this is
immediate since $U\cdot D_\alpha^{d_0-n}=0$. For $k\ge1$,
because $b_{d_0}(D_\alpha)=\cdots=b_{d_0+(k-1)n}(D_\alpha)=0$,
Theorem~\ref{der:family}(c) implies that the sequence
$0\to D_\alpha^{d_0}\xrightarrow{m_z}\cdots\xrightarrow{m_z}D_\alpha^{d_0+kn}$
is exact at $D_\alpha^{d_0},\ldots,D_\alpha^{d_0+(k-1)n}$
for every $z\in U\setminus\ker(\pi\circ d_{n+1})$. Since
$\operatorname{codim}_U\ker(\pi\circ d_{n+1})\ge r$ and
$r-c\ge r-B\ge k+1$, $W$ contains a linear subspace
$W'\subseteq W$ of dimension $r'=r-c\ge k+1$ meeting
$\ker(\pi\circ d_{n+1})$ only at zero. By
Proposition~\ref{kstep:obst} on $\mathbb P(W')$,
$v_0\notin m_z(D_\alpha^{d_0+(k-1)n})$ generically on $W'$;
since $v_0\in m_z(D_\alpha^{d_0+(k-1)n})$ is a closed
condition on $W\setminus\ker(\pi\circ d_{n+1})$, it fails
at the generic point $y\in W(K)$, proving
$[v_0]\ne0$ in $H^{d_0+kn}(D_\alpha\otimes K,m_y)$.

By Theorem~\ref{der:family}(c) and $(D_\alpha)^{<d_0}=0$,
$d_0+kn$ is the least nonzero homology degree of
$(D_\alpha\otimes K,m_y)$. Since
$r-c\ge R(B)-B\ge 1+\lfloor(B+1)^2/4\rfloor$ (using
$7-2=5>2$ for $B=2$ and \eqref{rb:upper} for $B\ge3$),
Theorem~\ref{der:upper} and Theorem~\ref{det:obst}(a) (which,
along with Theorem~\ref{two:block:high}(a), rely only on
Theorem~\ref{der:family}, Proposition~\ref{glob:shift},
Theorem~\ref{univ:fact}(b), and Lemma~\ref{chern:bound}, hence apply verbatim to
any graded $kE$-equivariant direct summand of $(M,m_z)$)
give $1\le a:=\dim_K H^{d_0+kn}(D_\alpha\otimes K,m_y)\le t_V\le b_{d_0+(k+1)n}(D_\alpha)\le B$
and $s=\operatorname{codim}_{K^h}(V)\le\lfloor a^2/4\rfloor$.
\begin{itemize}
\item For $B=2$, we have $(a,t_V)\in\{(1,1),(2,2),(1,2)\}$
and $r-c\ge5$: $(1,1)$ and $(2,2)$ contradict
Theorem~\ref{univ:fact}(c) ($r-c-s\ge4\ge3$, $n+1\ge2p+2>4$),
while $(1,2)$ ($s=0$) contradicts Theorem~\ref{two:block:high}(a)
($r-c\ge5$, $n+1>2p$).
\item For $B\ge3$, the exact three-case verification in the
proof of Theorem~\ref{arb:block}(b) (using only $c\le B$,
$r\ge R(B)$, and \eqref{rb:k1}--\eqref{rb:k2}) applies
verbatim to $Z=W$ and the direct summand $D_\alpha$, giving
$n+1\le M(B,p)$, a contradiction.
\end{itemize}
Thus $b_{d_0+(k+1)n}(D_\alpha)\ge B+1$.

\paragraph{Part (b).}
For every $0\le j\le r-B-1$, we have $j+B+1\le r$, so
$r\ge\max(j+B+1,R(B))$. Inducting on $j=0,1,\ldots,r-B-1$
using Part~(a) (since $\max_\ell b_\ell(D_\alpha)\le B$
forbids $b_{d_0+(j+1)n}(D_\alpha)\ge B+1$) yields
$b_{d_0+jn}(D_\alpha)=0$ for all $0\le j\le r-B-1$.
Applying the dualized statement via Remark~\ref{der:dual}
gives $b_{D_0-jn}(D_\alpha)=0$ for all $0\le j\le r-B-1$.

Now suppose $\operatorname{length}(D_\alpha)\le 2(r-B)+1$.
If $\operatorname{length}(D_\alpha)\le 2(r-B)$, then
$b_j(D_\alpha)=0$ for every degree $j$ of $D_\alpha$. If
$\operatorname{length}(D_\alpha)=2(r-B)+1$, the only
remaining degree is the middle degree $d_0+kn$ with
$k=r-B$, where both neighbors already satisfy
$b_{d_0+(k-1)n}(D_\alpha)=b_{d_0+(k+1)n}(D_\alpha)=0$.
Suppose for contradiction that $b_{d_0+kn}(D_\alpha)\ge1$,
and pick a nonzero
$v_0\in X(u_0)^{p-1}D_\alpha^{d_0+kn}\setminus\{0\}$.
Because $b_{d_0+(k+1)n}(D_\alpha)=0$, we have
$m_z(v_0)\in X(u_0)^{p-1}D_\alpha^{d_0+(k+1)n}=0$ for every
$z\in U$, so $W=U$ ($c=0$). Since $r\ge r-B+1=k+1$ (as
$B\ge2$) and $b_{d_0}=\cdots=b_{d_0+(k-1)n}=0$, choosing
$W'\subseteq U$ of dimension $r'=r\ge k+1$ avoiding
$\ker(\pi\circ d_{n+1})$ and applying
Proposition~\ref{kstep:obst} yields
$H^{d_0+kn}(D_\alpha\otimes k(U),m_y)\ne0$. Yet
$r\ge R(B)>\lfloor(B+1)^2/4\rfloor$, so
Theorem~\ref{der:upper} at $Z=U$ ($c=0$) gives
\[
  1\le\dim_{k(U)}H^{d_0+kn}(D_\alpha\otimes k(U),m_y)
   \le\min\big\{b_{d_0+kn}(D_\alpha),\;b_{d_0+(k-1)n}(D_\alpha)+b_{d_0+(k+1)n}(D_\alpha)\big\}
   =0,
\]
a contradiction. Thus $b_j(D_\alpha)=0$ for every degree
$j$ of $D_\alpha$. Since $k=\overline{\mathbb F}_p$ is
infinite, polarization of $X(u)^{p-1}$ yields
$I^{p-1}D_\alpha=0$.
\end{proof}

\section{Linear-in-\texorpdfstring{$B$}{B} elimination of top-codimension components}\label{topcodim:sec}

For components of $\mathcal Z$ of top possible codimension
$c=B$, Theorem~\ref{high:chow} eliminates the exponential
threshold $n>M(B,p)$ completely, replacing it by the
linear, $p$-independent condition $n\ge 2B-1$ (extending
Theorem~\ref{two:block:low}(a) from $B=2$ to every $B\ge2$).

\begin{theorem}\label{top:codim}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$. Let
$B\ge2$ be an integer, let $n\ge 2B-1$ be odd with
$p\nmid(n+1)/2$, and assume $b_j\le B$ for all $j$ and
\[
  r\ge 3B+1+2\left\lfloor\frac{B^2}{4}\right\rfloor.
\]
Then $\mathcal Z$ has no irreducible component of
codimension $c$ with $B\le c<r$ (every component of
codimension $<r$ has codimension at most $B-1$).
\end{theorem}

\begin{proof}
Suppose for contradiction that $Z\subseteq\mathcal Z$ is an
irreducible component of codimension $B\le c<r$, with
function field $K=k(Z)$, generic point $y\in Z(K)$, and
least nonzero homology degree $d$ of $(M_K,m_y)$. Passing
to the direct summand $M^{(\rho)}$ in the residue class
$\rho\equiv d\pmod n$ (for which
$p_y\in\mathcal Z(M^{(\rho)})_K\subseteq\mathcal Z_K$
remains isolated on any transverse $B$-plane below), we
assume without loss of generality that $M$ is supported in
this single residue class. Since
$c\ge B\ge2$, Theorem~\ref{rel:main} gives $c\le b_{d+n}\le B$,
so $c=B$ and $b_{d+n}=B$. Note that
\[
  r-B\ge 2B+1+2\left\lfloor\frac{B^2}{4}\right\rfloor
     >\left\lfloor\frac{(B+1)^2}{4}\right\rfloor
\]
for every $B\ge2$ (as $2\lfloor B^2/4\rfloor\ge(B^2-1)/2$).
Hence Theorem~\ref{der:upper} and Lemma~\ref{trans:slice} apply:
$B=b_{d+n}\ge a_1+(B-1)$ ($a_1=\dim_K H^d(M_K,m_y)\ge1$),
forcing $a_1=1$ and hence trivial $E$-action on $H^d(M_K,m_y)$
($V_1=K^h$, $s_1=0$, $\Omega_0=\mathbb P^{h-1}_K\setminus\{P_y=0\}$).

Choose a transverse affine $B$-plane $L_B\subset U_K$
through $p_y\in Z_K(K)$ as in Lemma~\ref{trans:slice} so that
$p_y$ is isolated in $L_B\cap\mathcal Z_K$. As in the proof
of Theorem~\ref{two:block:low}(a), for every point $u\in\Omega_0$
the base change $L_{B,\kappa(u)}$ keeps $p_{y,\kappa(u)}$
isolated in $L_{B,\kappa(u)}\cap\mathcal Z_{\kappa(u)}$;
applying Lemma~\ref{rel:split} over
$S_{\kappa(u)}=\mathcal O_{L_{B,\kappa(u)},p_{y,\kappa(u)}}$
and the Eagon--Northcott height bound to $P/tP$ yields
$B\ge\beta_{d+n}(u)\ge\beta_d(u)+B-1=B$, so
$\beta_d(u)\equiv1$ and $\beta_{d+n}(u)\equiv B$ at every
$u\in\Omega_0$.

At each $u\in\Omega_0$, the minimal free
$A_u$-model $P_u$ ($A_u=\kappa(u)[t]/(t^p)$) of
$(M_{\kappa(u)},m_y)$ has $P_u^{<d}=0$, $P_u^d=A_u e_0$,
$P_u^{d+n}=\bigoplus_{i=1}^B A_u e_i$, and $d_0(e_0)=t e_1$
(up to change of basis). Minimality gives
$d_1(P_u^{d+n})\subseteq t P_u^{d+2n}$, so
$d_1(t^{p-1}e_i)=0$ for $2\le i\le B$, yielding $B-1$
linearly independent classes $[t^{p-1}e_2],\ldots,[t^{p-1}e_B]$
in $H^{d+n}(P_u)=H^{d+n}(M_{\kappa(u)},m_y)$. Combined with
Theorem~\ref{der:upper}, this forces
$a_2:=\dim_K H^{d+n}(M_K,m_y)\in\{B-1,B\}$.

Let $\mathcal A=\bigoplus_{i=0}^{p-1}\mathcal O_{\Omega_0}(-i)t^i$
be the graded sheaf of rings on the affine reduced scheme
$\Omega_0$ (Proposition~\ref{glob:shift} and
Theorem~\ref{two:block:low}(a)). Taking a global locally free
$\mathcal A$-resolution $\mathcal P$ of
$(M_K\otimes\mathcal O_{\Omega_0},m_y)$ on $\Omega_0$ with
$\mathcal P^{<d}=0$, $\operatorname{rank}_{\mathcal A}\mathcal P^d=1$,
$\operatorname{rank}_{\mathcal A}\mathcal P^{d+n}=B$,
$d_0(\mathcal P^d)\subseteq t\mathcal P^{d+n}$, and
$d_1(\mathcal P^{d+n})\subseteq t\mathcal P^{d+2n}$, the
exact twist computation of Theorem~\ref{two:block:low}(a) gives:
$\mathcal B_0=\mathcal P^d/t\mathcal P^d\cong\mathcal O_{\Omega_0}(p-1)$;
$\operatorname{im}(d_0)=t\mathcal L_1$ for a rank-$1$
$\mathcal A$-direct summand $\mathcal L_1\subset\mathcal P^{d+n}$
with $\mathcal L_1/t\mathcal L_1\cong\mathcal O_{\Omega_0}(p)$
and $t^{p-1}\mathcal L_1\cong\mathcal O_{\Omega_0}(1)$; and
$t^{p-1}\mathcal P^{d+n}\xrightarrow{\sim}E_1|_{\Omega_0}$
(a rank-$B$ bundle on $\Omega_0$ with
$\det(E_1|_{\Omega_0})\cong\mathcal O_{\Omega_0}(-b')$,
$0\le b'\le B(p-1)$).

Let $V_2=\{u\in K^h:X(u)H^{d+n}(M_K,m_y)=0\}$ of
codimension $s_2\le\lfloor a_2^2/4\rfloor\le\lfloor B^2/4\rfloor$,
and set $\Omega_2=\mathbb P(V_2)_K\setminus\{P_y|_{V_2}=0\}$.
On $\Omega_2$, $t$ acts trivially on $H^{d+n}(\mathcal P)$,
so $H^{d+n}(\mathcal P)|_{\Omega_2}\cong H^{d+n}(M_K,m_y)\otimes_K\mathcal O_{\Omega_2}\cong\mathcal O_{\Omega_2}^{\oplus a_2}$.
In particular, at every $u\in\Omega_2$,
$t\cdot\ker(d_{1,u})\subseteq\operatorname{im}(d_{0,u})=t A_u e_1$.
Writing any $x=\sum_{i=1}^B f_i(t)e_i\in\ker(d_{1,u})$
gives $t f_i(t)=0$, hence $f_i(t)\in t^{p-1}A_u$, for every
$2\le i\le B$. Thus
\begin{equation}\label{ker:d1}
  t A_u e_1\oplus\bigoplus_{i=2}^B t^{p-1}A_u e_i
  \;\subseteq\;\ker(d_{1,u})
  \;\subseteq\;A_u e_1\oplus\bigoplus_{i=2}^B t^{p-1}A_u e_i
\end{equation}
at every $u\in\Omega_2$, with $\dim\ker(d_{1,u})=(p-1)+a_2$.

\paragraph{Case $a_2=B-1$.}
Dimension comparison in \eqref{ker:d1} gives equality on
the left at every $u\in\Omega_2$, so
$t^{p-1}\mathcal P^{d+n}|_{\Omega_2}/t^{p-1}\mathcal L_1|_{\Omega_2}\xrightarrow{\sim}H^{d+n}(\mathcal P)|_{\Omega_2}$,
yielding the short exact sequence of vector bundles on
$\Omega_2$:
\[
  0\longrightarrow\mathcal O_{\Omega_2}(1)
   \longrightarrow E_1|_{\Omega_2}
   \longrightarrow\mathcal O_{\Omega_2}^{\oplus(B-1)}
   \longrightarrow 0.
\]
Taking $\Lambda^B$ gives
$\mathcal O_{\Omega_2}(-b')\cong\mathcal O_{\Omega_2}(1)$
in $\operatorname{Pic}(\Omega_2)=\mathbb Z/(D_n\mathbb Z)$
(by Theorem~\ref{univ:fact}(a), since
$r-B-s_2\ge 2B+1+\lfloor B^2/4\rfloor\ge3$), so
$D_n=p(n+1)/2$ divides $1+b'$. Because
$1\le 1+b'\le 1+B(p-1)=Bp-(B-1)<Bp$, divisibility by $p$
forces $1+b'\le(B-1)p$, whence $(n+1)/2\le B-1$,
contradicting $n\ge 2B-1$.

\paragraph{Case $a_2=B$.}
Dimension comparison in \eqref{ker:d1} gives equality on
the right at every $u\in\Omega_2$, so the fibre of
$\mathcal L_1$ lies in $\ker(d_{1,u})$ at every
$u\in\Omega_2$. Since $\Omega_2$ is reduced,
$d_1(\mathcal L_1|_{\Omega_2})=0$ globally. Set $\mathcal Q_1:=(\mathcal P^{d+n}/\mathcal L_1)|_{\Omega_2}$,
a locally free $\mathcal A|_{\Omega_2}$-module of rank
$B-1$. Then
$\ker(d_1)|_{\Omega_2}=\mathcal L_1|_{\Omega_2}+t^{p-1}\mathcal P^{d+n}|_{\Omega_2}$
(with $\mathcal L_1|_{\Omega_2}\cap t^{p-1}\mathcal P^{d+n}|_{\Omega_2}=t^{p-1}\mathcal L_1|_{\Omega_2}\subseteq t\mathcal L_1|_{\Omega_2}=\operatorname{im}(d_0)|_{\Omega_2}$),
so the canonical projection
$\ker(d_1)|_{\Omega_2}\to t^{p-1}\mathcal Q_1$ descends to
the short exact sequence of vector bundles on $\Omega_2$:
\[
  0\longrightarrow\mathcal L_1/t\mathcal L_1|_{\Omega_2}
   \longrightarrow H^{d+n}(\mathcal P)|_{\Omega_2}
   \longrightarrow t^{p-1}\mathcal Q_1
   \longrightarrow 0,
\]
that is,
\[
  0\longrightarrow\mathcal O_{\Omega_2}(p)
   \longrightarrow\mathcal O_{\Omega_2}^{\oplus B}
   \longrightarrow t^{p-1}\mathcal Q_1
   \longrightarrow 0,
\]
where $t^{p-1}\mathcal Q_1$ is a vector bundle of rank
$B-1$ on $\Omega_2$. Computing total Chern classes in
$\mathrm{CH}^*(\Omega_2)$ gives
$c(t^{p-1}\mathcal Q_1)=(1+pH)^{-1}=\sum_{j\ge0}(-1)^j p^j H^j$.
Since $\operatorname{rank}(t^{p-1}\mathcal Q_1)=B-1$, its
$B$-th Chern class vanishes:
\[
  (-1)^B p^B H^B=c_B(t^{p-1}\mathcal Q_1)=0
  \qquad\text{in }\mathrm{CH}^B(\Omega_2).
\]
Because $p\nmid(n+1)/2$ and
$r-c-2s_2\ge r-B-2\lfloor B^2/4\rfloor\ge 2B+1$,
Theorem~\ref{high:chow} (at $k=B$) forces
$D_n=p(n+1)/2\mid p^B$, hence $(n+1)/2\mid p^{B-1}$. Since
$p\nmid(n+1)/2$, this forces $(n+1)/2=1$, contradicting
$n\ge 2B-1\ge3$.
\end{proof}

\begin{corollary}\label{top:carlsson}
Keep ordinary Borel vanishing $d_2=\cdots=d_n=0$. Let
$B\ge2$, let $n\ge 2B-1$ be odd with $p\nmid(n+1)/2$, and
assume $b_j\le B$ for all $j$,
$\operatorname{codim}_U\mathcal Z\ge B$, and
$r\ge\max\big(3B+1+2\lfloor B^2/4\rfloor,\;h-3\big)$.
Then $\operatorname{codim}_U\mathcal Z\ge r$ and
$\dim_k M\ge 2^h$.
\end{corollary}

\begin{proof}
By Theorem~\ref{top:codim}, $\mathcal Z$ has no component
of codimension $B\le c<r$. Since
$\operatorname{codim}_U\mathcal Z\ge B$, every component of
$\mathcal Z$ has codimension $\ge r$, so
$\operatorname{codim}_U\mathcal Z\ge r$. Since $r\ge h-3$,
Theorem~\ref{choice:main} gives $\dim_k M\ge 2^h$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}